\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,booktabs,array,placeins}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc,decorations.markings,shapes.geometric}
\definecolor{holdsK}{RGB}{34,158,76}
\definecolor{prevK}{RGB}{116,192,134}
\definecolor{arcCol}{RGB}{138,79,158}
\definecolor{starK}{RGB}{65,250,95}
\definecolor{unknownK}{gray}{0.80}
\definecolor{failsK}{RGB}{205,60,55}
\definecolor{phasePos}{RGB}{46,134,193}
\definecolor{phaseNeg}{RGB}{217,118,52}
\definecolor{sectorBg}{RGB}{214,234,248}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{pdftitle={Expanded Version of "The asymptotic dual Smale constant equals 1"},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{conjecture*}{Conjecture}
\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}

\title[Expanded Version of ``The asymptotic dual Smale constant equals 1'']{Expanded Version of ``The asymptotic dual Smale constant equals 1''}
\author{Dave Goel}
\gdef\fnlean{\raggedright Theorem~\ref{thm:linear} and, in Theorem~\ref{thm:asymp}, the limit and the subsequence statement of part~(b) are proved in Lean~4 from Lean's three standard axioms alone, checked with lake comparator using nanoda 0.4.32, and registered on Palomar (\url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000012&version=1}); Lean source: \url{https://github.com/david44hello/paper_dual-mean-value-conjecture/tree/v1.11/lean}\spacefactor=3000 }

\begin{document}

\maketitle\footnotetext[1]{\fnlean}

\begin{center}
\footnotesize First version: November 27, 2026. This version (1.63): December 3, 2026.
\end{center}

\begin{center}
\footnotesize \textbf{NOTE:} This is an expanded version of the more focused article~\cite{Gshort}: \url{https://hexagonmath.org/2611.01386}
\end{center}
\smallskip

\begin{abstract}
The dual Smale mean value conjecture, posed independently by T.~W.~Ng (2007) and by V.~N.~Dubinin and T.~Sugawa (2009), states that every complex polynomial $P$ of degree $d\ge 2$ has, at each regular point $a$, a critical point $c$ with $|P(c)-P(a)|\ge |c-a|\,|P'(a)|/d$. Previously it was proved in the published literature only for $d\le 7$, and general lower bounds fell short by a factor of order~$d$. The focused core of this work proves the conjecture in every sufficiently large degree, with strict inequality unless all critical points coincide (the degree threshold is not effective); shows that the asymptotic dual Smale constant equals~$1$, together with a rigidity theorem for asymptotically extremal polynomials; and proves a lower bound within a factor $5/2$ of the conjecture in every degree.

This expanded version adds three further analytic results: the sharp bound for critical points on a circle centered at~$a$ (proved independently by I.~Be\v{s}evi\'c) or, for $d\ge 8$, in a thin annulus centered at~$a$; a better all-degree bound when every critical point is highly repeated; and explicit compactness-free large-degree bounds above half the conjectured value. The value of the asymptotic constant, the subsequential concentration in the rigidity theorem, and the every-degree bound are verified in Lean.\footnotemark[1]
\end{abstract}

\section{Introduction}\label{sec:intro}

In 1981, Stephen Smale~\cite{Smale1981} introduced the \emph{mean value problem} while studying the complexity of Newton's method: for a complex polynomial $P$ of degree $d\ge 2$ and a \emph{regular point} $a\in\C$ (meaning $P'(a)\ne 0$), he asked how large $\min_{P'(c)=0}|(P(c)-P(a))/((c-a)P'(a))|$ can be, proved an upper bound of~$4$, and conjectured that~$4$ could be replaced by $1-1/d$ (or~$1$). Smale included this question as Addendum~1 (outside the main list) to the second version of his landmark list \emph{Mathematical problems for the next century}~\cite[p.~21]{Smale1998} (see also~\cite{Smale2000}), and it has inspired decades of work in complex analysis and potential theory (see~\cite{RahmanSchmeisser,SheilSmall}). In 2026 the conjectured bound~$1$ was shown to fail in high degree, with a Lean-checked proof~\cite{LeanMVP} and a preprint~\cite{AdamczewskiColbrook}; a preprint~\cite{JatarNgSmale2026} raised the lower bound for the best constant, and the present author's preprint~\cite{GoelSmale4} shows that the optimal universal constant is~$4$.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1.0cm,y=0.86cm,font=\small]
\fill[prevK,draw=black!60] (-4.6,11.60) rectangle (-4.25,11.83);
\node[anchor=west,font=\scriptsize] at (-4.20,11.715) {earlier published proof};
\fill[holdsK] (-0.75,11.60) rectangle (-0.40,11.83);
\fill[pattern=north east lines,pattern color=black!75!holdsK,draw=black!60] (-0.75,11.60) rectangle (-0.40,11.83);
\node[anchor=west,font=\scriptsize] at (-0.35,11.715) {proved in this paper};
\fill[failsK,draw=black!60] (2.85,11.60) rectangle (3.20,11.83);
\node[anchor=west,font=\scriptsize] at (3.25,11.715) {ruled out};
\fill[unknownK,draw=black!60] (4.95,11.60) rectangle (5.30,11.83);
\node[anchor=west,font=\scriptsize] at (5.35,11.715) {open / no published proof};

\node[anchor=west,font=\bfseries\small] at (-5.55,11.09) {(a) Asymptotic dual Smale constant $L^*=\lim_{d\to\infty} d\,D_{\min}(d)$};

\fill[unknownK] (0,10.29) rectangle (5.80,10.69);
\fill[failsK] (5.80,10.29) rectangle (8.70,10.69);
\draw (0,10.29) rectangle (8.70,10.69);
\node[left,inner sep=7pt,font=\footnotesize] at (0,10.49) {Before \cite{Besevic2026bounds,Dubinin2010,JatarNg2026}};
\node[font=\footnotesize] at (2.90,10.49) {$0\le\liminf\le\limsup\le 1$ (limit open)};
\node[text=white,font=\footnotesize] at (7.35,10.49) {$>1$ ruled out};

\fill[failsK] (0,9.55) rectangle (5.80,9.95);
\fill[failsK] (5.80,9.55) rectangle (8.70,9.95);
\draw (0,9.55) rectangle (8.70,9.95);
\node[left,inner sep=7pt,font=\footnotesize] at (0,9.75) {After (Thm.~\ref{thm:asymp})};
\node[text=white,font=\footnotesize] at (2.82,9.75) {$<1$ ruled out};
\node[text=white,font=\footnotesize] at (7.45,9.75) {$>1$ ruled out};

\draw[line width=1.6pt] (0,9.30) -- (0,10.77);
\draw[line width=1.6pt] (5.80,9.30) -- (5.80,10.77);
\node[star,star points=5,star point ratio=2.05,fill=white,draw=white,line width=1.8pt,minimum size=22pt,inner sep=0pt] at (5.80,9.75) {};
\node[star,star points=5,star point ratio=2.05,fill=starK,draw=black!85,line width=0.85pt,minimum size=22pt,inner sep=0pt] at (5.80,9.75) {};
\draw (0,9.30) -- (8.70,9.30);
\draw (0,9.36) -- (0,9.24) node[below] {\footnotesize $0$};
\draw (5.80,9.36) -- (5.80,9.24) node[below,align=center,font=\footnotesize\bfseries,text=holdsK!65!black] {$1$\\[-1pt]($L^*=1$, exact)};
\draw (8.70,9.36) -- (8.70,9.24) node[below] {\footnotesize $1.5$};

\node[anchor=west,font=\bfseries\small] at (-5.55,8.05) {(b) Conjecture $D(P,a)\ge 1/d$ by degree $d$};

\fill[prevK] (0,7.25) rectangle (1.35,7.65);
\fill[unknownK] (1.35,7.25) -- (8.36,7.25) -- (8.70,7.45) -- (8.36,7.65) -- (1.35,7.65) -- cycle;
\draw (0,7.25) -- (8.36,7.25) -- (8.70,7.45) -- (8.36,7.65) -- (0,7.65) -- cycle;
\node[left,inner sep=7pt,font=\footnotesize] at (0,7.45) {Tischler \cite{Tischler1989}; Dubinin--Sugawa \cite{DubininSugawa2009}};
\node[font=\footnotesize\bfseries] at (0.675,7.45) {$d\le 4$};
\node[font=\footnotesize] at (4.88,7.45) {open for all $d\ge 5$};

\fill[prevK] (0,6.60) rectangle (2.45,7.00);
\fill[unknownK] (2.45,6.60) -- (8.36,6.60) -- (8.70,6.80) -- (8.36,7.00) -- (2.45,7.00) -- cycle;
\draw (0,6.60) -- (8.36,6.60) -- (8.70,6.80) -- (8.36,7.00) -- (0,7.00) -- cycle;
\node[left,inner sep=7pt,font=\footnotesize] at (0,6.80) {Hinkkanen--Kayumov--Khammatova \cite{HKK2019,HKK2025}};
\node[font=\footnotesize\bfseries] at (1.225,6.80) {$2\le d\le 7$};
\node[font=\footnotesize] at (5.48,6.80) {no published proof for $d\ge 8$};

\fill[prevK] (0,5.95) rectangle (2.45,6.35);
\fill[unknownK] (2.45,5.95) rectangle (4.85,6.35);
\fill[holdsK] (4.85,5.95) -- (8.36,5.95) -- (8.70,6.15) -- (8.36,6.35) -- (4.85,6.35) -- cycle;
\fill[pattern=north east lines,pattern color=black!75!holdsK] (4.85,5.95) -- (8.36,5.95) -- (8.70,6.15) -- (8.36,6.35) -- (4.85,6.35) -- cycle;
\draw (0,5.95) -- (8.36,5.95) -- (8.70,6.15) -- (8.36,6.35) -- (0,6.35) -- cycle;
\node[left,inner sep=7pt,font=\footnotesize] at (0,6.15) {After (Thm.~\ref{thm:large})};
\node[font=\footnotesize\bfseries] at (1.225,6.15) {$d\le 7$};
\node[font=\footnotesize] at (3.65,6.15) {$8\le d<d_0$};
\node[text=black,font=\footnotesize\bfseries,fill=white,inner sep=1.2pt] at (6.68,6.15) {proved};

\draw[line width=1.6pt] (2.45,5.75) -- (2.45,7.08);
\draw[line width=1.6pt] (4.85,5.75) -- (4.85,6.42);
\draw (0,5.75) -- (3.52,5.75);
\draw (3.47,5.65) -- (3.57,5.85);
\draw (3.60,5.65) -- (3.70,5.85);
\draw[-{Stealth[length=2.2mm]}] (3.65,5.75) -- (8.80,5.75);
\node[below] at (0,5.72) {\footnotesize $2$};
\node[below] at (1.35,5.72) {\footnotesize $4$};
\node[below] at (2.45,5.72) {\footnotesize $7$};
\node[below] at (4.85,5.72) {\footnotesize $d_0$};
\node[below,font=\footnotesize] at (6.75,5.72) {degree $d$};

\node[anchor=west,font=\bfseries\small] at (-5.55,4.78) {(c) All-degree infimum $c^*=\inf_{d\ge 2} d\,D_{\min}(d)$};

\fill[unknownK] (0,3.98) rectangle (5.80,4.38);
\fill[failsK] (5.80,3.98) rectangle (8.70,4.38);
\draw (0,3.98) rectangle (8.70,4.38);
\node[left,inner sep=7pt,font=\footnotesize] at (0,4.18) {Before \cite{Besevic2026bounds,Dubinin2010,JatarNg2026}};
\node[font=\footnotesize] at (2.90,4.18) {$0\le c^*\le 1$ (only order $1/d^2$ known)};
\node[text=white,font=\footnotesize] at (7.35,4.18) {$>1$ ruled out};

\fill[failsK] (0,3.33) rectangle (2.32,3.73);
\fill[unknownK] (2.32,3.33) rectangle (5.80,3.73);
\fill[failsK] (5.80,3.33) rectangle (8.70,3.73);
\draw (0,3.33) rectangle (8.70,3.73);
\node[left,inner sep=7pt,font=\footnotesize] at (0,3.53) {After (Thm.~\ref{thm:linear})};
\node[text=white,font=\scriptsize] at (1.16,3.53) {$<2/5$ ruled out};
\node[font=\footnotesize] at (4.06,3.53) {$2/5\le c^*\le 1$};
\node[text=white,font=\footnotesize] at (7.35,3.53) {$>1$ ruled out};

\draw[line width=1.6pt] (0,3.13) -- (0,4.46);
\draw[line width=1.6pt] (2.32,3.13) -- (2.32,3.80);
\draw[line width=1.6pt] (5.80,3.13) -- (5.80,4.46);
\draw (0,3.13) -- (8.70,3.13);
\draw (0,3.19) -- (0,3.07) node[below] {\footnotesize $0$};
\draw (2.32,3.19) -- (2.32,3.07) node[below] {\footnotesize $2/5$};
\draw (5.80,3.19) -- (5.80,3.07) node[below] {\footnotesize $1$};
\draw (8.70,3.19) -- (8.70,3.07) node[below] {\footnotesize $1.5$};

\node[anchor=west,font=\bfseries\small] at (-5.55,2.16) {(d) Compactness-free effective lower bound for $d\,D_{\min}(d)$ (Thm.~\ref{thm:effective})};

\fill[unknownK] (0,1.36) rectangle (5.80,1.76);
\fill[failsK] (5.80,1.36) rectangle (8.70,1.76);
\draw (0,1.36) rectangle (8.70,1.76);
\node[left,inner sep=7pt,font=\footnotesize] at (0,1.56) {Before \cite{Besevic2026bounds,Dubinin2010,JatarNg2026}};
\node[font=\footnotesize] at (2.90,1.56) {no positive effective constant};
\node[text=white,font=\footnotesize] at (7.35,1.56) {$>1$ ruled out};

\fill[failsK] (0,0.71) rectangle (3.281,1.11);
\fill[unknownK] (3.281,0.71) rectangle (5.80,1.11);
\fill[failsK] (5.80,0.71) rectangle (8.70,1.11);
\draw[white,line width=0.9pt] (3.19,0.72) -- (3.19,1.10);
\draw (0,0.71) rectangle (8.70,1.11);
\node[left,inner sep=7pt,font=\footnotesize] at (0,0.91) {After (Thm.~\ref{thm:effective})};
\node[text=white,font=\footnotesize] at (1.56,0.91) {ruled out for large $d$};
\node[font=\footnotesize] at (4.54,0.91) {effective gap};
\node[text=white,font=\footnotesize] at (7.35,0.91) {$>1$ ruled out};

\draw[line width=1.6pt] (0,0.51) -- (0,1.84);
\draw[line width=1.6pt] (5.80,0.51) -- (5.80,1.84);
\draw (0,0.51) -- (8.70,0.51);
\draw (0,0.57) -- (0,0.45) node[below] {\footnotesize $0$};
\draw[thin] (3.19,0.57) -- (3.19,0.46) -- (2.15,0.31) node[below,align=center,inner sep=2.2pt] {\scriptsize $11/20$\\[-2pt]\scriptsize ($d\ge 10^{75}$)};
\draw[thin] (3.281,0.57) -- (3.281,0.46) -- (4.25,0.31) node[below,align=center,inner sep=2.2pt] {\scriptsize $2\sqrt{2}/5$\\[-2pt]\scriptsize ($d\ge 10^{300\,000}$)};
\draw (5.80,0.57) -- (5.80,0.45) node[below] {\footnotesize $1$};
\draw (8.70,0.57) -- (8.70,0.45) node[below] {\footnotesize $1.5$};
\end{tikzpicture}
\caption{The problem before and after this expanded version. In~(a) (to scale), red marks ruled-out values and gray marks uncertainty for $L^*=\lim_{d\to\infty} d\,D_{\min}(d)$: Theorem~\ref{thm:asymp} pins $L^*$ to~$1$ (green star), leaving no gray. In~(b) (not to scale, as $d_0$ is ineffective; each row shows all degrees settled up to that work), light green marks earlier published degrees ($d\le 7$), hatched dark green marks $d\ge d_0$ proved by Theorem~\ref{thm:large} (and Theorem~\ref{thm:annulus} settles centered-circle and $1.01$-annulus polynomials inside the remaining degrees), and gray marks degrees with no published proof or still open; for $d=8,9,10$, which stay gray, concurrent preprints of Be\v{s}evi\'c~\mbox{\cite{Besevic2026deg,Besevic2026degII,Besevic2026degIII,Besevic2026degIV,Besevic2026degV,Besevic2026degVI}} report computer-assisted and Lean~4 proofs. In~(c) (to scale), Theorem~\ref{thm:linear} excludes $[0,2/5)$ for $c^*=\inf_{d\ge 2} d\,D_{\min}(d)$ (and Theorem~\ref{thm:ramified} gives $D>1/(2d)$ for critical multiplicity at least~$4$). In~(d) (to scale), Theorem~\ref{thm:effective} improves $2/5$ to the effective bounds $11/20$ ($d\ge 10^{75}$, white tick) and $2\sqrt{2}/5$ ($d\ge 10^{300\,000}$, red bar).}
\label{fig:before-after}
\end{figure}

Replacing the minimum by the maximum yields the affine-invariant dual quantity
\[
D(P,a):=\max_{P'(c)=0}\left|\frac{P(c)-P(a)}{(c-a)\,P'(a)}\right|.
\]
\begin{conjecture*}[Dual mean value conjecture; Ng~\cite{Ng2007}, Dubinin--Sugawa~\cite{DubininSugawa2009}]
For every complex polynomial $P$ of degree $d\ge 2$ and every regular point $a\in\C$ with $P'(a)\ne 0$,
\begin{equation}\label{eq:conj}
D(P,a)\ge \frac{1}{d}.
\end{equation}
\end{conjecture*}
Equality holds in~\eqref{eq:conj} if all $d-1$ critical points coincide, i.e., $P(z)=A(z-c)^d+B$ ($A\ne 0$); the sharp form of the conjecture asserts that there are no other equality cases. For these polynomials the normalized representative $P(z)=((1+z)^d-1)/d$ has $c=-1$ and $|P(c)/c|=1/d$. Replacing $P(z)$ by $(P(a+z)-P(a))/P'(a)$ reduces to $P(0)=0$ and $P'(0)=1$, where we write $D(P):=D(P,0)=\max_{P'(c)=0}|P(c)/c|$. We set $D_{\min}(d):=\inf\{D(P,a):\deg P=d,\ P'(a)\ne 0\}$, write $L^*:=\lim_{d\to\infty} d\,D_{\min}(d)$ for the \emph{asymptotic dual Smale constant} (proved to exist and equal~$1$ in Theorem~\ref{thm:asymp}), and write $c^*:=\inf_{d\ge 2} d\,D_{\min}(d)$ for the all-degree infimum.

Two basic barriers remained for the dual conjecture~\eqref{eq:conj}. First, for arbitrary degree $d$, every known lower bound decayed strictly faster than $1/d$. Dubinin and Sugawa~\cite{DubininSugawa2009} proved $D(P)\ge 1/(d\,4^d)$ (improved to $>4^{-d}$ by Ng and Zhang~\cite{NgZhang2016}), and Dubinin~\cite{Dubinin2010} achieved the first polynomial bound $D(P)\ge 1/d^2$ (see also~\cite{Dubinin2019} for the outermost lemniscate). Jatar and Ng~\cite{JatarNg2026} (version~1) refined this to $(d-1/2)^{1/d}/d^2$, which their later version~2 strengthens to $3.54/(d+1)^2$; concurrent work of Be\v{s}evi\'c~\cite{Besevic2026bounds} gives $1/(d^2\cos^2(\pi/(2d)))$. None was better than order $1/d^2$, so all missed the conjectured $1/d$ scaling by at least a factor of order~$d$. Second, for general polynomials the sharp bound~\eqref{eq:conj} was proved only degree by degree. In the published literature, the cases $d\le 4$ followed from Tischler's strong inequality~\cite{Tischler1989} (the case $d=4$ is attributed there to J.-C.~Sikorav), and conservative polynomials are covered by a corollary in the same paper, whose parent theorem Tischler attributes to Yoccoz (both as reported in~\cite{DubininSugawa2009}); Tischler's strong form fails for $d\ge 5$~\cite{Tyson2005}. Hinkkanen, Kayumov, and Khammatova proved $d=5,6$~\cite{HKK2019} and $d=7$~\cite{HKK2025}. Special classes are also known, such as odd polynomials (Tang's preprint~\cite{Tang2025}), single-ray critical points~\cite{KayumovKhammatova2026}, and supporting-half-plane critical configurations in a concurrent preprint of Be\v{s}evi\'c~\cite{Besevic2026struct}. In concurrent preprints, Be\v{s}evi\'c~\cite{Besevic2026deg,Besevic2026degII,Besevic2026degIII,Besevic2026degIV,Besevic2026degV,Besevic2026degVI} reports computer-assisted and Lean~4 proofs for $d=8,9,10$, leaving every degree $d\ge 11$ open.

By contrast with the failure of Smale's original upper-bound conjecture in high degree, we prove that the dual conjecture~\eqref{eq:conj} holds for every sufficiently large degree $d\ge d_0$ (so $D_{\min}(d)=1/d$), establish $L^*=1$ together with rigidity of asymptotically extremal sequences, and prove $c^*\ge 2/5$, closing the factor-of-$d$ scaling gap (Figure~\ref{fig:before-after} and Table~\ref{tab:before-after}). Beyond this focused core (Theorems~\ref{thm:large}--\ref{thm:linear}), this expanded version establishes three additional analytic results: the sharp bound $1/d$ when the critical points lie on a circle centered at~$a$, or in an annulus centered at~$a$ with radius ratio at most $1.01$ ($d\ge 8$) or at most a fixed $M<\sqrt{2}$ ($d\ge d_1(M)$) (Theorem~\ref{thm:annulus}), a sharp ramified Blaschke bound giving $D(P,a)>1/(2d)$ whenever every critical point has multiplicity at least~$4$ in $P'$ (Theorem~\ref{thm:ramified}), and compactness-free effective large-degree improvements $11/(20d)$ ($d\ge 10^{75}$) and $2\sqrt{2}/(5d)$ ($d\ge 10^{300\,000}$) (Theorem~\ref{thm:effective}).

\subsection*{Notation}
Throughout, $\D=\{|z|<1\}$, $\T=\{|z|=1\}$, and $\HH=\{\RePart z>0\}$. Critical points of a polynomial $P$ of degree $d\ge 2$ are counted with multiplicity in $P'$; we refer to the $n:=d-1$ roots of $P'$ (with multiplicity) as \emph{critical copies}, and write $|c|$ for the \emph{critical distance} of $c$ from~$0$. When $P(0)=0$ and $P'(0)=1$, the local inverse branch $f=P^{-1}$ with $f(0)=0$ has a finite maximal radius of convergence $\rho>0$, called the \emph{first inverse radius}. By properness of $P$, every singular boundary point $v$ of $f$ on $\{|w|=\rho\}$ is a \emph{first singular target}: the radial lift $t\mapsto f(tv)$ ($0\le t<1$) converges to a critical point $c_1$ of $P$ with $P(c_1)=v$, called a \emph{first boundary critical point}. Rescaling $P(z)\mapsto \rho^{-1}P(\rho z)$ preserves $P(0)=0$, $P'(0)=1$, and $D(P)$, while setting $\rho=1$; we call this \emph{first inverse units}. We write $\log^+ x=\max(0,\log x)$ and $\log^- x=\max(0,-\log x)$; for a real quantity $x$, we write $x_+=x^+=\max(x,0)$ and $x^-=\max(-x,0)$ (in $\delta_\pm$ and $\ell_\pm$ the sign is only a label).

\subsection*{Main theorems from the focused version}
The first three theorems form the purely analytic core of the focused companion~\cite{Gshort} and are proved in full in Sections~\ref{sec:linear}--\ref{sec:large}.

\begin{theorem}[Large-degree resolution]\label{thm:large}
There exists an integer $d_0$ such that for every degree $d\ge d_0$, every complex polynomial $P$ of degree $d$, and every regular point $a\in\C$ with $P'(a)\ne 0$,
\[
D(P,a)\ge \frac{1}{d},
\]
with equality if and only if $P(z)=A(z-c)^d+B$ for some $A\in\C\setminus\{0\}$ and $B,c\in\C$.
\end{theorem}

\begin{theorem}[Sharp asymptotic constant and rigidity]\label{thm:asymp}
Let $D_{\min}(d):=\inf\{D(P,a):\deg P=d,\ P'(a)\ne 0\}$. Then
\[
\lim_{d\to\infty} d\,D_{\min}(d)=1.
\]
Moreover, let $P_d$ be any sequence of polynomials of degree $d\to\infty$ with $P_d(0)=0$, $P_d'(0)=1$, first inverse radius $\rho_d=1$, and $d\,D(P_d)\to 1$. Then:
\begin{enumerate}
\item[(a)] for every choice of first singular targets $A_d\in\T$,
\[
P_d(z)-A_d\bigl(1-e^{-z/A_d}\bigr)\to 0
\]
locally uniformly on $\C$ with all derivatives (so every individual critical distance tends to $\infty$);
\item[(b)] along every subsequence on which $A_d\to A\in\T$ and the empirical joint law of $(c/d,P_d(c))$ over the $d-1$ critical copies converges weakly to a probability measure $\mu$, we have $\mu=\delta_{(u_0,A)}$ for some $u_0\in\T$; in particular, along the full sequence, the empirical variance of $c/d$ tends to~$0$ and the modulus of its centroid tends to~$1$.
\end{enumerate}
\end{theorem}

The limit $\lim_{d\to\infty} d\,D_{\min}(d)=1$ also follows from Theorem~\ref{thm:large}; we state it here because it is proved first and is used in the proof of Theorem~\ref{thm:large}. For example, rescaling the equality extremal $((1+z)^d-1)/d$ to first inverse units ($\rho=1$) produces $(1+z/d)^d-1\to e^z-1$, which is the case $A=-1$ of Theorem~\ref{thm:asymp}(a).

\begin{theorem}[Unconditional all-degree linear bound]\label{thm:linear}
For every integer $d\ge 2$, every complex polynomial $P$ of degree $d$, and every regular point $a\in\C$ with $P'(a)\ne 0$,
\[
D(P,a)>\frac{2}{5d}.
\]
\end{theorem}

\subsection*{Additional theorems in this expanded version}
Sections~\ref{sec:annulus}--\ref{sec:effective} establish three further analytic theorems (summarized in Table~\ref{tab:before-after}; Figure~\ref{fig:before-after} shows parts of them).

\begin{theorem}[Critical circle and uniform annulus; Section~\ref{sec:annulus}]\label{thm:annulus}
Let $P$ be a complex polynomial of degree $d\ge 2$ with $P(0)=0$ and $P'(0)=1$, let $r:=\min_{P'(c)=0}|c|$, let $\rho$ be the first inverse radius at~$0$, and let $R_{\mathrm{hit}}:=\min\{|c|:P'(c)=0,\ |P(c)|\ge\rho\}$.
\begin{enumerate}
\item[(a)] If all critical points of $P$ lie on a common circle $\{|z|=r\}$, then $D(P)\ge 1/d$ in every degree $d\ge 2$, witnessed by every first boundary critical point, with strict inequality whenever two critical points are distinct.
\item[(b)] If $d\ge 8$ and $R_{\mathrm{hit}}/r\le 101/100$ (in particular, if $\max|c|/\min|c|\le 1.01$), then $D(P)\ge 1/d$, with strict inequality whenever two critical points are distinct.
\item[(c)] For every fixed $1\le M<\sqrt{2}$, there exists an explicitly computable $d_1(M)$ such that for all $d\ge d_1(M)$, $R_{\mathrm{hit}}/r\le M$ implies $D(P)\ge 1/d$ (strictly unless all critical points coincide).
\end{enumerate}
\end{theorem}

\smallskip\noindent\emph{Remark.} Be\v{s}evi\'c~\cite{Besevic2026circle} independently proved case~(a). The same preprint proves, for every $d\ge 2$, the bound $D(P)\ge 1/(\kappa d)$, where $\kappa:=\max|c|/\min|c|$ is the radial spread of the critical points; this improves the bound $D(P)\ge 49/(50\kappa d)$ of~\cite{Besevic2026struct}.\smallskip

\begin{theorem}[Ramified multiplicity bound; Section~\ref{sec:ramified}]\label{thm:ramified}
Let $P$ be a complex polynomial of degree $d\ge 2$ with $P(0)=0$, $P'(0)=1$, and first singular target $v$ ($\rho=|v|$, endpoint $c_1$). Let $C_0$ be the connected component of $\{|P-v|<\rho\}$ containing $c_1$ (the \emph{first-value component}), and suppose every critical point of $P$ in $C_0$ has multiplicity at least $m\ge 1$ in $P'$. Set $\lambda:=2m/(m+1)$ and
\[
A_m:=\frac{4}{25}\cdot\frac{\lambda}{1+\frac{49}{1250}(\lambda-1)}.
\]
Then, counting critical copies with multiplicity,
\[
d\sum_{c\in C_0}\left|\frac{P(c)}{c}\right|^2>A_m,\qquad\text{and hence}\qquad D(P)>\frac{\sqrt{A_m}}{d}.
\]
In particular, if $m\ge 4$, then $A_m\ge 1600/6397>1/4$ and $D(P)>1/(2d)$ in every degree $d\ge 2$.
\end{theorem}

\begin{theorem}[Effective large-degree linear improvements; Section~\ref{sec:effective}]\label{thm:effective}
For every complex polynomial $P$ of degree $d\ge 2$ and every regular point $a\in\C$ with $P'(a)\ne 0$:
\begin{enumerate}
\item[(a)] If $d\ge 10^{75}$, then
\[
D(P,a)>\frac{11}{20d}.
\]
\item[(b)] For every $\varepsilon\in(0,1/100]$ and every $d\ge (1/\varepsilon)^{100/\varepsilon}$,
\[
d\,D(P,a)>\sqrt{L(\varepsilon)},\qquad L(\varepsilon):=\frac{8}{25}\cdot\frac{217}{216}(1-4\varepsilon)(1-6\varepsilon^2+4\varepsilon^3).
\]
In particular, $D(P,a)>2\sqrt{2}/(5d)$ for every $d\ge 10^{300\,000}$, and for all sufficiently large $d$,
\[
d\,D_{\min}(d)>\sqrt{\frac{8}{25}\cdot\frac{217}{216}}-350\,\frac{\log\log d}{\log d},
\]
without any appeal to compactness.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.5cm}>{\raggedright\arraybackslash}p{5.1cm}>{\raggedright\arraybackslash}p{5.2cm}@{}}
\toprule
\textbf{Question on $D(P,a)$} & \textbf{Best earlier result} & \textbf{This expanded version} \\
\midrule
Asymptotic constant $L^*=\lim d\,D_{\min}(d)$ & $0\le\liminf\le\limsup\le 1$ (neither $\liminf>0$ nor existence of the limit was known) & $=1$, with rigidity (Theorem~\ref{thm:asymp}); effective bound $d\,D_{\min}(d)>\sqrt{\frac{8}{25}\cdot\frac{217}{216}}-350\frac{\log\log d}{\log d}$ for large~$d$ (Theorem~\ref{thm:effective}) \\
\addlinespace[6pt]
Bound $D(P,a)\ge 1/d$ & $d\le 7$ published \cite{Tischler1989,DubininSugawa2009,HKK2019,HKK2025} (concurrent preprints $d=8,9,10$ \cite{Besevic2026deg,Besevic2026degII,Besevic2026degIII,Besevic2026degIV,Besevic2026degV,Besevic2026degVI}); open for all $d\ge 11$ & All $d\ge d_0$ (ineffective $d_0$, Theorem~\ref{thm:large}); centered circle ($d\ge 2$; also \cite{Besevic2026circle}), $1.01$-annulus ($d\ge 8$), and $M<\sqrt{2}$ annulus for $d\ge d_1(M)$ (Theorem~\ref{thm:annulus}) \\
\addlinespace[6pt]
All-degree lower bound ($d\ge 2$) & $(d-\tfrac12)^{1/d}/d^2$ \cite{JatarNg2026} (v1), $1/(d^2\cos^2\tfrac{\pi}{2d})$ \cite{Besevic2026bounds} (after $1/d^2$ \cite{Dubinin2010}) & $>2/(5d)$; hence $c^*\ge 2/5$ (Theorem~\ref{thm:linear}); $>1/(2d)$ if all mult.\ $\ge 4$ in $P'$ (Theorem~\ref{thm:ramified}) \\
\addlinespace[6pt]
Effective large-degree bound & $(d-\tfrac12)^{1/d}/d^2$ \cite{JatarNg2026} (v1) & $>11/(20d)$ for $d\ge 10^{75}$; \mbox{$>2\sqrt{2}/(5d)$} for $d\ge 10^{300\,000}$ (Theorem~\ref{thm:effective}) \\
\bottomrule
\end{tabular}
\smallskip
\caption{Comparison with the best earlier results for the dual Smale mean value conjecture. A later version of~\cite{JatarNg2026} strengthens its bound to $3.54/(d+1)^2$.}
\label{tab:before-after}
\end{table}

\subsection*{Organization}
Sections~\ref{sec:linear}--\ref{sec:large} reproduce the five-stage proof of Theorems~\ref{thm:large}--\ref{thm:linear} (Figure~\ref{fig:roadmap}). Sections~\ref{sec:annulus}--\ref{sec:effective} present the three additional analytic theorems specific to this expanded version: the centered-circle and uniform-annulus theorem (Section~\ref{sec:annulus}), the ramified Blaschke and multiplicity-four theorem (Section~\ref{sec:ramified}), and the explicit effective large-degree linear improvements (Section~\ref{sec:effective}).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=3pt, align=center, font=\footnotesize, minimum height=0.86cm, inner xsep=5.5pt, inner ysep=3.5pt, fill=sectorBg},
  finalbox/.style={draw, double, double distance=1.2pt, rounded corners=3pt, align=center, font=\footnotesize\bfseries, minimum height=0.86cm, inner xsep=5.5pt, inner ysep=3.5pt, fill=holdsK!45},
  arr/.style={-{Stealth[length=2.2mm]}, thick}
]
\node[box] (s2) at (0,2.45) {\textbf{\S\ref{sec:linear}: Grunsky \& Blaschke}\\$D>\tfrac{2}{5d}$ (Thm.~\ref{thm:linear})\\local mass $\tfrac{1}{25d}$};
\node[box] (s4) at (5.35,2.45) {\textbf{\S\ref{sec:tract}: 3-Phase \& Tract}\\unique first target $A$\\log tract $F(\Psi)=A(1-e^{-s})$};
\node[box] (s5) at (11.2,2.45) {\textbf{\S\ref{sec:asymp}: Sharp Limit \& ACF}\\$\lim dD_{\min}=1$ (Thm.~\ref{thm:asymp})\\$P_d\to A(1-e^{-z/A})$};
\node[box] (s3) at (3.0,0) {\textbf{\S\ref{sec:macro}: Lemniscate}\\$R\asymp d\rho$, $\#\{|c|\le r\}\le C\sqrt{dr}$\\Green limit $H^+$};
\node[finalbox] (s6) at (8.2,0) {\textbf{\S\ref{sec:large}: ACF + Barrier $V$}\\$k\to\infty$ sites;\, upper $<$ lower\\$(\tfrac{3}{2}k/N < 2k/N)\;\Rightarrow\;$Thm.~\ref{thm:large}};

\draw[arr] (s2.south) |- (s3.west);
\draw[arr] (s2.east) -- (s4.west);
\draw[arr] (s3.north) -- ++(0,0.50) -| (s4.south);
\draw[arr] (s2.north) -- ++(0,0.38) -| (s5.north);
\draw[arr] (s4.east) -- (s5.west);
\draw[arr] (s3.east) -- (s6.west);
\draw[arr] (s5.south) |- (s6.east);
\end{tikzpicture}
\caption{Logical architecture of the focused core (Sections~\ref{sec:linear}--\ref{sec:large}); here ACF stands for Alt--Caffarelli--Friedman, and the counting bound in the Section~\ref{sec:macro} box is for $\rho=1$. The statements in the \S\ref{sec:macro} and \S\ref{sec:tract} boxes assume that $d\,D$ stays bounded; the limit of $P_d$ in the \S\ref{sec:asymp} box is in first inverse units and assumes $d\,D(P_d)\to 1$ and first singular targets $A_d\to A$. In the \S\ref{sec:large} box, in first inverse units, $k$ counts the inner critical points ($|c|<\eta d$ for a fixed small $\eta$, with multiplicity), $N=d-1-k$ counts the remaining ones, and $V$ is the positive harmonic barrier of Section~\ref{sec:large}; error terms are omitted. Each box is only a summary; the full normalizations and hypotheses are given in the text. Sections~\ref{sec:annulus}--\ref{sec:effective} establish the additional Theorems~\ref{thm:annulus}--\ref{thm:effective}.}
\label{fig:roadmap}
\end{figure}
\FloatBarrier
\section{Two-sided Green estimate and the all-degree linear bound}\label{sec:linear}

\subsection{A two-sided Green estimate for disjoint conformal discs}

Let $\Omega\subset\C$ be the interior of a real-analytic Jordan curve $\Gamma$, and let $\Omega^*$ be its exterior on the Riemann sphere. For $\xi\in\Omega$, let $G_\Omega(\cdot,\xi)$ be the positive logarithmic Green function of $\Omega$ with pole at $\xi$ ($G_\Omega(z,\xi)=\log|z-\xi|^{-1}+O(1)$ as $z\to\xi$), and let $G_{\Omega^*}(\cdot,\infty)$ be the exterior Green function with pole at $\infty$ ($G_{\Omega^*}(z,\infty)=\log|z|+O(1)$). At $b\in\Gamma$, write $P_i(b,\xi):=\partial_{n_i}G_\Omega(b,\xi)$ and $P_o(b,\infty):=\partial_{n_o}G_{\Omega^*}(b,\infty)$ for the magnitudes of the inward and outward normal derivatives (so on $\D$ with $\xi=0$, $P_i=P_o=1$).

\begin{lemma}[Two-sided Green bound]\label{lem:grunsky}
For every real-analytic Jordan domain $\Omega$, every $\xi\in\Omega$, and every $b\in\partial\Omega$,
\[
P_i(b,\xi)\,P_o(b,\infty)\le \frac{1}{|b-\xi|^2}.
\]
\end{lemma}

\begin{proof}
Let $\varphi:\D\to\Omega$ be conformal with $\varphi(0)=\xi$, and let $\psi:\D\to\Omega^*$ be conformal with $\psi(0)=\infty$. Fix $W\in\Omega^*$ and expand for $|z|<1$:
\[
-\log\frac{W-\varphi(z)}{W-\xi}=\sum_{n=1}^\infty p_n(W)\,\frac{z^n}{n},
\]
taking the branch vanishing at $z=0$. Each $p_n(W)$ is a polynomial in $(W-\xi)^{-1}$ vanishing at $\infty$. On $\D$, for $|z|<|\zeta|<1$,
\[
-\log\frac{\varphi(\zeta)-\varphi(z)}{\varphi(\zeta)-\xi}=-\log\Bigl(1-\frac{z}{\zeta}\Bigr)-\log\frac{(\varphi(\zeta)-\varphi(z))/(\zeta-z)}{(\varphi(\zeta)-\xi)/\zeta},
\]
where the second logarithm is holomorphic on $\D\times\D$; hence $p_n(\varphi(\zeta))=\zeta^{-n}+h_n(\zeta)$ with $h_n$ holomorphic on $\D$.

Fix $z\in\D$ and put $S_N(W):=\sum_{n=1}^N p_n(W)\,z^n/n$. On $|\zeta|=t<1$, the Laurent expansion of $S_N\circ\varphi$ has negative-power coefficients $c_{-n}=z^n/n$ ($1\le n\le N$) and nonnegative-power coefficients $c_l$. Since $S_N$ is holomorphic outside $\varphi(\{|\zeta|\le t\})$ and vanishes at $\infty$, Green's formula (integrating clockwise around the boundary) gives
\[
\frac{1}{\pi}\int_{\C\setminus\varphi(\{|\zeta|\le t\})}|S_N'(W)|^2\,dA(W)
=\sum_{n=1}^N n|c_{-n}|^2 t^{-2n}-\sum_{l=1}^\infty l|c_l|^2 t^{2l}
\le \sum_{n=1}^N \frac{|z|^{2n}}{n}\,t^{-2n}.
\]
Since $\Omega^*\subset\C\setminus\varphi(\{|\zeta|\le t\})$, letting $t\uparrow 1$ and using conformal invariance of the Dirichlet integral yields $\frac{1}{\pi}\int_\D|(S_N\circ\psi)'|^2\,dA\le \sum_{n=1}^N |z|^{2n}/n$. Because $(S_N\circ\psi)(0)=0$, Cauchy--Schwarz on its Taylor series at $v\in\D$ gives
\[
|S_N(\psi(v))|\le\sqrt{\Bigl(\sum_{n=1}^N \frac{|z|^{2n}}{n}\Bigr)\log\frac{1}{1-|v|^2}}.
\]
Letting $N\to\infty$ gives the mixed Grunsky inequality
\[
\left|\log\frac{\psi(v)-\varphi(z)}{\psi(v)-\xi}\right|\le\sqrt{\log\frac{1}{1-|z|^2}\,\log\frac{1}{1-|v|^2}}\le\frac{1}{2}\log\frac{1}{(1-|z|^2)(1-|v|^2)},
\]
whence $|\psi(v)-\varphi(z)|/|\psi(v)-\xi|\ge\sqrt{(1-|z|^2)(1-|v|^2)}$. Both $\varphi$ and $\psi$ extend conformally across $\T$ because $\partial\Omega$ is real-analytic. Choose $e_i,e_o\in\T$ with $\varphi(e_i)=\psi(e_o)=b$, and set $z=e_i(1-\varepsilon/|\varphi'(e_i)|)$, $v=e_o(1-\varepsilon/|\psi'(e_o)|)$ as $\varepsilon\downarrow 0$. Then $|\psi(v)-\varphi(z)|/|\psi(v)-\xi|\le (2\varepsilon+o(\varepsilon))/|b-\xi|$, while the right-hand side is $2\varepsilon/\sqrt{|\varphi'(e_i)|\,|\psi'(e_o)|}+o(\varepsilon)$. Thus $|b-\xi|^2\le|\varphi'(e_i)|\,|\psi'(e_o)|$. Since $G_\Omega(\varphi(z),\xi)=-\log|z|$ and $G_{\Omega^*}(\psi(v),\infty)=-\log|v|$, we have $P_i(b,\xi)=1/|\varphi'(e_i)|$ and $P_o(b,\infty)=1/|\psi'(e_o)|$, proving the lemma.
\end{proof}

\subsection{Tangent-disc heights and the sharp Blaschke critical-product bound}

Now normalize $P(0)=0$, $P'(0)=1$, and let $v$ be any first singular target of $P^{-1}$ with $\rho:=|v|$ and critical endpoint $c_1$. For any $s>1/2$, consider the open tangent disc $\Delta_s:=\{w\in\C:|w-sv|<s\rho\}$ (which has $0\in\partial\Delta_s$ and contains the segment $(0,v]$), and let $U_s$ be the connected component of $P^{-1}(\Delta_s)$ having $0$ on its boundary. Since $P$ is a polynomial, $U_s$ is simply connected (by the maximum principle) and $P:U_s\to\Delta_s$ is proper of some degree $m\in[2,d]$, containing $c_1$. The map
\[
W(z):=\frac{sv}{P(z)}-\frac{1}{2}
\]
maps $U_s$ properly onto $\HH$, with a simple pole at $z=0$. Choose a conformal map $\xi:U_s\to\HH$ sending $0$ to $\infty$ with the normalization $W(z)/\xi(z)\to 1$ as $z\to 0$ (so $\xi(z)=sv/z+O(1)$ as $z\to 0$). For each $z\in U_s$, write $x(z):=\RePart\xi(z)>0$.

\begin{corollary}[Kernel-to-secant bound]\label{cor:kernel}
For every $s>1/2$ and every $z\in U_s$,
\[
\frac{\rho^2}{|z|^2}\ge\frac{2\,x(z)}{d\,s^2},
\qquad\text{and hence}\qquad
\left|\frac{P(z)}{z}\right|^2\ge\frac{2\,x(z)}{d}\left|\frac{P(z)}{s\rho}\right|^2.
\]
\end{corollary}

\begin{proof}
Near $z=0$, $P$ is conformal on a small disc $B(0,\delta_0)$. For regular levels $r\uparrow s\rho$ of $|P-sv|$, let $b_r:=P^{-1}((s\rho-r)v/\rho)\in B(0,\delta_0)$ (via the local inverse near~$0$), so that $|P(b_r)-sv|=r$ and $(P(b_r)-sv)/r=-v/\rho$, and let $U^{(r)}$ be the component of $\{|P-sv|<r\}$ adjoining $b_r$. Then $U^{(r)}$ is a real-analytic Jordan domain, $U^{(r)}\uparrow U_s$, and $b_r\to 0$ with $|P'(b_r)|\to 1$. Outside $U^{(r)}$, the subharmonic function $\log(|P-sv|/r)-d\,G_{(U^{(r)})^*}(\cdot,\infty)$ vanishes on $\partial U^{(r)}$ and is bounded above at $\infty$, so it is $\le 0$ everywhere; comparing outward normal derivatives at $b_r$ gives $P_o^{(r)}(b_r,\infty)\ge |P'(b_r)|/(dr)$. By Lemma~\ref{lem:grunsky},
\[
P_i^{(r)}(b_r,z)\,\frac{|P'(b_r)|}{dr}\le\frac{1}{|b_r-z|^2}.
\]
Fix a small half-disc $D_\varepsilon=\{\zeta\in\D:|\zeta+v/\rho|<\varepsilon\}$ whose image under $w_r(\zeta):=P^{-1}(sv+r\zeta)$ stays in a neighborhood $B(0,\delta_1)\subset B(0,\delta_0)$ disjoint from~$z$ for $r$ near $s\rho$. Since $U^{(r)}\subset U_s$, domain monotonicity gives $0\le g_r(\zeta):=G_{U^{(r)}}(w_r(\zeta),z)\le G_{U_s}(w_r(\zeta),z)\le\sup_{U_s\cap B(0,\delta_1)}G_{U_s}(\cdot,z)<\infty$ uniformly on $D_\varepsilon$, and $g_r=0$ on $\partial D_\varepsilon\cap\T$. For each fixed $\zeta\in D_\varepsilon$, $w_r(\zeta)\to w_{s\rho}(\zeta)\in U_s\setminus\{z\}$ while $G_{U^{(r)}}(\cdot,z)\uparrow G_{U_s}(\cdot,z)$ locally uniformly on $U_s\setminus\{z\}$, so $g_r(\zeta)\to g_{s\rho}(\zeta)$. Extending $g_r$ by odd Schwarz reflection across $\T$ yields uniformly bounded harmonic functions converging pointwise on $\{|\zeta+v/\rho|<\varepsilon\}$, hence with all derivatives on compact subsets; by the chain rule, $\frac{r}{|P'(b_r)|}P_i^{(r)}(b_r,z)=\partial_{n_\zeta}g_r(-v/\rho)\to\partial_{n_\zeta}g_{s\rho}(-v/\rho)=s\rho\,P_i(0,z)$, so $P_i^{(r)}(b_r,z)\to P_i(0,z)$. On $\HH$, $G_\HH(\xi,\xi(z))=\log|(\xi+\overline{\xi(z)})/(\xi-\xi(z))|=2x(z)\RePart(1/\xi)+O(|\xi|^{-2})$ as $\xi\to\infty$; since the inward normal to $U_s$ at~$0$ is $v/\rho$ and $\xi(u)\sim sv/u$ as $u\to 0$, we obtain $P_i(0,z)=2x(z)/(s\rho)$. Letting $r\uparrow s\rho$ yields $2x(z)/(d s^2\rho^2)\le 1/|z|^2$, proving both inequalities.
\end{proof}

\begin{lemma}[Sharp Blaschke critical-product bound]\label{lem:blaschke}
Let $B:\D\to\D$ be a finite Blaschke product of degree $\ge 2$, and let $C$ be a finite Blaschke product whose zeros in $\D$ are precisely the critical points of $B$ with multiplicity. Write $\beta(z):=(1-|z|^2)|B'(z)|/(1-|B(z)|^2)$. Then
\begin{equation}\label{eq:blaschke}
\beta(z)\ge\frac{2|C(z)|}{1+|C(z)|^2}\qquad(z\in\D).
\end{equation}
In particular, if $B(0)=0$ and the local inverse of $B$ at $0$ continues along $[0,\sigma)$ to a critical point over $\sigma\in(0,1)$, then the critical copies $u_j$ of $B$ in $\D$ satisfy
\begin{equation}\label{eq:blaschke-prod}
\prod_j |u_j|^2\le \sigma.
\end{equation}
\end{lemma}

\begin{proof}
Set $h:=2|C|/(1+|C|^2)$ and $u:=\log\beta-\log h$. Because $B'/C$ is holomorphic and nonvanishing on $\D$, $u$ extends smoothly across the critical points of $B$. Writing $B(z)=\lambda\prod_{k=1}^m (z-a_k)/(1-\overline{a}_k z)$ ($|\lambda|=1$, $|a_k|<1$), for every $\zeta\in\T$ we have $|B'(\zeta)|=\sum_{k=1}^m (1-|a_k|^2)/|\zeta-a_k|^2>0$, and expanding $1-|B(z)|^2$ in elementary factors gives $(1-|B(z)|^2)/(1-|z|^2)\to|B'(\zeta)|$ as $z\to\zeta$; hence both $\beta$ and $h$ extend continuously to $1$ on $\T$. Away from the zeros of $C$, direct computation of the Laplacian of $\log(1-|z|^2)$ and $\log(1-|B|^2)$ gives
\[
\Delta\log\beta=\frac{4(\beta^2-1)}{(1-|z|^2)^2},
\qquad
\Delta\log h=-\frac{4|C'|^2}{(1+|C|^2)^2}\ge\frac{4(h^2-1)}{(1-|z|^2)^2},
\]
where the inequality uses Schwarz--Pick $|C'|\le(1-|C|^2)/(1-|z|^2)$ and $1-h^2=(1-|C|^2)^2/(1+|C|^2)^2$. Subtracting yields $\Delta u\le 4(\beta^2-h^2)/(1-|z|^2)^2$, which extends continuously across the zeros of $C$. On $\{u<0\}$ we have $\beta<h$, so $u$ is superharmonic there with boundary limit $0$; the minimum principle forces $u\ge 0$ everywhere, proving~\eqref{eq:blaschke}.

For~\eqref{eq:blaschke-prod}, put $b:=|B'(0)|$ and $r:=\sqrt{\sigma}$. We claim $b\le 2r/(1+r^2)$. Indeed, $g(z):=B(z)/z$ maps $\D$ into $\overline{\D}$ with $|g(0)|=b$. If $b>2r/(1+r^2)$, then Schwarz--Pick makes $g$ zero-free on $\{|z|\le r\}$ with $|g(z)|\ge (b-r)/(1-br)$ on $\{|z|=r\}$, whence $|B(z)|\ge r(b-r)/(1-br)>\sigma$ on $\{|z|=r\}$; by Rouch\'e's theorem, $B$ takes every value in $\{|w|\le\sigma\}$ (and a slightly larger disc) once and simply in $\{|z|<r\}$, continuing the inverse past $\sigma$, a contradiction. By~\eqref{eq:blaschke} at $z=0$, $2p/(1+p^2)\le b\le 2r/(1+r^2)$ where $p=|C(0)|=\prod_j|u_j|$, so $p\le r=\sqrt{\sigma}$.
\end{proof}

\begin{proposition}[Localized first-hit mass]\label{prop:local-mass}
Let $P(0)=0$, $P'(0)=1$, and let $v$ be a first singular target with $\rho=|v|$ and critical endpoint $c_1$. For any $\delta\in(0,1)$, let $V_\delta$ be the component of $\{|P-v|<\delta\rho\}$ containing $c_1$. Counting critical copies with multiplicity in $P'$,
\begin{equation}\label{eq:local-mass}
\sum_{c\in V_\delta}\left|\frac{P(c)}{c}\right|^2>\frac{4\delta(1-\delta)^2}{3(1+\delta)(4-\delta)\,d}.
\end{equation}
In particular, at $\delta=1/4$, $\sum_{c\in V_{1/4}}|P(c)/c|^2>1/(25d)$.
\end{proposition}

\begin{proof}
Set $s:=(1+\delta)/2$ and $t:=s-1/2=\delta/2$. Then $\{|w-v|<\delta\rho\}\subset\Delta_s$, so $V_\delta\subset U_s$. In the $\xi$-coordinate, the marked inverse $F:=\xi\circ W^{-1}$ of $W\circ\xi^{-1}$ is defined on $\{\RePart w>t\}$ (since then $P=sv/(w+1/2)$ lies in $\{|P|<\rho\}\cap\Delta_s$) and maps it into $\HH$ with $F(w)=w+O(1)$ as $w\to+\infty$. Applying Schwarz--Pick to $z\mapsto F(t+z)$ on $\HH$ with a second point tending to $+\infty$ gives $\RePart F(w)\ge\RePart w-t$. For $\sigma=1/4$, the marked preimage of $(1-\sigma\delta)v$ has $W$-value $w_*=s/(1-\sigma\delta)-1/2$ and $\HH$-coordinate $\xi_*:=F(w_*)$, whose height $X:=\RePart\xi_*$ obeys $X\ge w_*-t=s\sigma\delta/(1-\sigma\delta)=s\delta/(4-\delta)$.

Since $V_\delta$ is simply connected and $P:V_\delta\to\{|w-v|<\delta\rho\}$ is proper, let $\phi:\D\to V_\delta$ be conformal with $\phi(0)$ equal to this marked preimage. Post-composing $(P\circ\phi/v-1)/\delta$ with the automorphism $q\mapsto (q+\sigma)/(1+\sigma q)$ gives a finite Blaschke product $B$ with $B(0)=0$ whose radial inverse hits a critical point at $\sigma=1/4$. Let $u_j$ be the critical copies of $B$ in $\D$ and $x_j:=x(\phi(u_j))$ their heights in $U_s$. By Lemma~\ref{lem:blaschke}, $\prod_j|u_j|\le\sqrt{\sigma}=1/2$. On the other hand, Schwarz--Pick for $\xi\circ\phi:\D\to\HH$ gives
\[
|u_j|\ge\left|\frac{\xi(\phi(u_j))-\xi_*}{\xi(\phi(u_j))+\overline{\xi_*}}\right|\ge\frac{|X-x_j|}{X+x_j}.
\]
Put $Y:=\sum_j x_j/X$. If $Y<1$, then $\prod_j(1-x_j/X)/(1+x_j/X)\ge (1-Y)/(1+Y)$ (by superadditivity of $\operatorname{artanh}$ on $[0,1)$), so $(1-Y)/(1+Y)\le\sqrt{\sigma}$ and hence
\begin{equation}\label{eq:height-sum}
\sum_{c\in V_\delta} x_c\ge X\,\frac{1-\sqrt{\sigma}}{1+\sqrt{\sigma}}.
\end{equation}
For $Y\ge 1$, \eqref{eq:height-sum} is trivial. With $\sigma=1/4$, $(1-\sqrt{\sigma})/(1+\sqrt{\sigma})=1/3$, so $\sum_{V_\delta}x_c\ge s\delta/[3(4-\delta)]$. On $V_\delta$ we have $|P(c)|>(1-\delta)\rho$, so summing Corollary~\ref{cor:kernel} gives
\[
\sum_{c\in V_\delta}\left|\frac{P(c)}{c}\right|^2>\frac{2}{d}\cdot\frac{(1-\delta)^2}{s^2}\cdot\frac{s\delta}{3(4-\delta)}=\frac{4\delta(1-\delta)^2}{3(1+\delta)(4-\delta)\,d},
\]
which equals $1/(25d)$ at $\delta=1/4$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:linear}}

To boost the constant from $1/5$ to $2/5$ (Proposition~\ref{prop:local-mass} alone gives $D(P)>1/(5d)$, as at most $d-1$ critical copies share the mass $1/(25d)$), we replace the inner disc by a half-disc in the $W$-plane, sharpen the lower bound for $X$ with a rational comparison domain, and integrate over the modulus cutoff $h$ (Figure~\ref{fig:halfdisk}). We isolate the elementary rational positivity check as a standalone lemma.

\begin{lemma}[Explicit rational positivity]\label{lem:rat-pos}
For $x\in(0,1)$, set $A:=8-3x^2$, $s:=A/8$, $t:=s-1/2$, $T:=s/x^2-1/2$, $w:=s/x-1/2$,
\[
\sigma:=\frac{w-t}{w+t}\cdot\frac{T^2+tw}{T^2-tw},
\qquad
H:=\frac{2}{s x(1+x)}\Bigl(1+\frac{t}{w+1/3}\Bigr).
\]
Then $0<\sigma<1$, $H>1$, and
\begin{equation}\label{eq:H-claim}
H\,\frac{1-\sqrt{\sigma}}{1+\sqrt{\sigma}}>\frac{12}{25}\qquad(0<x<1).
\end{equation}
\end{lemma}

\begin{proof}
Direct substitution gives $0<t<w<T$, so $0<\sigma<1$, and $s\le 1$, $x(1+x)<2$ give $H>1$. Clearing fractions, $H=n_h/d_h$ and $\sigma=n_s/d_s$, where
\begin{align*}
n_h&=16[3A(1+x)-16x], & d_h&=A x(1+x)(3A-4x),\\
b&=(A-4x^2)^2, & e&=(A-4)(A-4x)x^3,\\
n_s&=A(1-x)(b+e), & d_s&=[A(1+x)-8x](b-e),
\end{align*}
with $d_h,d_s>0$ on $(0,1)$. Since $H>1>12/25$, \eqref{eq:H-claim} is equivalent to $(25n_h-12d_h)^2 d_s-n_s(25n_h+12d_h)^2>0$. Factoring out $32\,x A(1-x)$ (strictly positive on $(0,1)$) yields $32\,x A(1-x)\,n(x)$, where $n(x)$ is a primitive degree-$17$ polynomial with positive constant term. Under $x=y/(1+y)$ ($y>0$), the polynomial $(1+y)^{17}n(y/(1+y))$ has exact integer coefficients (from $y^0$ to $y^{17}$):
\begin{align*}
&7372800,\; 137625600,\; 1120735232,\; 5311864832,\; 16340546048,\; 34169743360,\\
&48985449152,\; 46608536192,\; 26046649808,\; 4353192768,\; -3506415528,\; -623233648,\\
&2320073300,\; 1944574760,\; 713222245,\; 138205862,\; 13259420,\; 441800.
\end{align*}
Only degrees $10$ and $11$ are negative. For $0<y\le 1$, the degree-$9$ term dominates both negative terms: $4353192768\,y^9>(3506415528+623233648)\,y^{10}$. For $y\ge 1$, degrees $12$ and $13$ dominate both: $2320073300\,y^{12}+1944574760\,y^{13}>3506415528\,y^{10}+623233648\,y^{11}$ (since $4264648060>4129649176$ and $y^{13}\ge y^{12}\ge y^{11}\ge y^{10}$). Hence $n(x)>0$ on $(0,1)$, and therefore $(25n_h-12d_h)^2 d_s-n_s(25n_h+12d_h)^2=32\,x A(1-x)\,n(x)>0$ throughout $(0,1)$, proving~\eqref{eq:H-claim}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.96,font=\small]
\begin{scope}[xshift=-4.6cm]
\fill[sectorBg] (1.1,0) circle (1.1);
\begin{scope}
  \clip (1.1,0) circle (1.1);
  \fill[holdsK!25] (-0.2,-1.3) rectangle (2.4,1.3);
  \fill[white] (0,0) circle (0.75);
\end{scope}
\draw[thick] (1.1,0) circle (1.1);
\draw[dashed] (0,0) circle (1.35);
\draw[thick,phaseNeg] (0,0) circle (0.75);
\draw[line width=1.4pt,phasePos,-{Stealth[length=2mm]}] (1.00,0) -- (1.35,0);
\fill (0,0) circle (1.5pt) node[below left] {$0$};
\fill (1.00,0) circle (1.5pt) node[below=2pt] {\footnotesize $xv$};
\fill (1.35,0) circle (1.8pt) node[above right] {$v$};
\node[anchor=west] (pch) at (2.05,1.08) {\footnotesize $P(C_h)$};
\draw[-{Stealth[length=1.8mm]},thin] (pch.south west) -- (1.68,0.48);
\node[align=center] at (0.75,-2.05) {\footnotesize $P$-plane:\\[-1pt]\footnotesize $|P-s_h v|<s_h\rho$, $|P|>h\rho$};
\end{scope}
\draw[->,thick] (-1.95,0) -- (0.55,0) node[midway,above] {\footnotesize $W=\frac{s_h v}{P}-\frac12$};
\begin{scope}[xshift=2.3cm]
\fill[holdsK!25] (0,-1.45) arc (-90:90:1.45) -- cycle;
\draw[thick] (0,-1.65) -- (0,1.65);
\draw[thick,arcCol] (0,-1.45) arc (-90:90:1.45);
\draw[dashed] (-0.45,0) circle (0.9);
\draw[line width=1.4pt,phasePos,-{Stealth[length=2mm]}] (0.95,0) -- (0.45,0);
\fill (0.45,0) circle (1.8pt) node[below right=1.5pt,inner sep=1pt] {\footnotesize $t$};
\fill (0.95,0) circle (1.6pt) node[above=3pt,inner sep=1pt] {\footnotesize $w$};
\fill (1.45,0) circle (1.4pt) node[right] {\footnotesize $T$};
\node[align=center] at (0.9,-2.05) {\footnotesize $W$-plane:\\[-1pt]\footnotesize half-disc $\{\RePart W>0,\,|W|<T\}$};
\end{scope}
\end{tikzpicture}
\caption{Geometry of Theorem~\ref{thm:linear} in the $P$- and $W$-planes. The green region $\{|P-s_h v|<s_h\rho,\,|P|>h\rho\}$ contains the preimage of the right half-disc $\{\RePart W>0,\,|W|<T\}$; the dashed circles mark $\{|P|=\rho\}$ (left) and its image $\{|W+\tfrac12|=s_h\}$ (right), the orange circle is $\{|P|=h\rho\}$, the purple arc $\{|W|=T\}$ bounds the half-disc and is not the image of that circle, and the blue arrow shows the radial segment from $xv$ ($x=\sqrt{h}$) to the first singular target $v$ (mapped from $w$ to $t$ in $W$). The two panels are schematic; $h$, $s_h$, $t$, $T$ and $w$ are as in the proof of Theorem~\ref{thm:linear}.}
\label{fig:halfdisk}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:linear}]
Normalize $P(0)=0$, $P'(0)=1$, choose a first singular target $v$ with $\rho=|v|$ and endpoint $c_1$, and for $0\le h<1$ set $s_h:=1-3h/8$. Let $C_h$ be the component containing $c_1$ of $\{|P-s_h v|<s_h\rho,\ |P|>h\rho\}$. We prove the stronger layer bound
\begin{equation}\label{eq:layer-bound}
d\sum_{c\in C_h}\left|\frac{P(c)}{c}\right|^2>\frac{4}{25}(1-h^3)\qquad(0\le h<1).
\end{equation}
At $h=0$, $C_0$ contains $N\le d-1$ critical copies, so~\eqref{eq:layer-bound} yields $D(P)>2/(5\sqrt{dN})>2/(5d)$.

Fix $0<h<1$ and set $x:=\sqrt{h}\in(0,1)$, $s:=s_h$, $t:=s-1/2$, $T:=s/h-1/2$, and $w:=s/x-1/2$. In the right-half-plane coordinate $\xi$ of $U_s$, $W=sv/P-1/2$ maps $U_s$ properly onto $\HH$ with $W(\xi)=\xi+O(1)$ at $\infty$. Let $V\subset U_s$ be the preimage component of the half-disc $\{\RePart W>0,\ |W|<T\}$ containing $c_1$, which lies over $W=t$. On this half-disc $|W+1/2|<T+1/2=s/h$, so $|P|>h\rho$ and hence $V\subset C_h$. The radial lift from $P=xv$ to $P=v$ runs along $[t,w]$ in $V$, which is simply connected and maps properly onto the half-disc.

The conformal map $U(W):=1/W-W/T^2$ maps the half-disc onto $\HH$, sending $t<w$ to $U(t)>U(w)>0$, whose pseudohyperbolic distance in $\HH$ is the $\sigma$ of Lemma~\ref{lem:rat-pos}. Uniformizing $V$ from $\D$ with $0$ at the marked preimage of $w$ (whose height in $U_s$ is $X$), Lemma~\ref{lem:blaschke} and the Schwarz--Pick argument of~\eqref{eq:height-sum} give
\begin{equation}\label{eq:Vh-sum}
\sum_{c\in V}x_c\ge X\,\frac{1-\sqrt{\sigma}}{1+\sqrt{\sigma}}.
\end{equation}

To bound $X$ from below, note that in the $\xi$-coordinate, the marked inverse $F:=\xi\circ W^{-1}$ maps $\Omega_s:=\{\RePart z>0,\ |z+1/2|>s\}$ into $\HH$ with $F(z)=z+O(1)$ at $+\infty$. Set $J(z):=z-t(t+1/3)/(z+1/3)$. The quadratic inverse $G$ of $J$ selected by $G(u)=u+O(1/u)$ at $+\infty$ is holomorphic on $\HH$ (its branch points lie on $\RePart u=-1/3$). On the imaginary axis, $\RePart J(iy)=-t(t+1/3)/(3(y^2+1/9))<0$; on the arc $|z+1/2|=s$ with $z_1=\RePart z\in[0,t]$, we have $|z|^2=t^2+t-z_1$ and therefore
\[
\left|z+\frac{1}{3}\right|^2\RePart J(z)=(z_1-t)\Bigl(\frac{t-z_1}{3}+\frac{1}{9}\Bigr)\le 0.
\]
Hence $G(\HH)\subset\Omega_s$ by connectedness (as $G(u)\in\Omega_s$ for large $u>0$ and $J(\partial\Omega_s)\subset\{\RePart u\le 0\}$), so $F\circ G:\HH\to\HH$ has unit slope at $+\infty$. By Julia's lemma, $\RePart F(G(u))\ge\RePart u$; evaluating at $u=J(w)>0$ gives $X\ge J(w)=(w-t)(1+t/(w+1/3))$.

Combining Corollary~\ref{cor:kernel}, \eqref{eq:Vh-sum}, and Lemma~\ref{lem:rat-pos} (noting $2J(w)/[s^2(1-h)]=H$) shows that the cumulative reciprocal-square mass $M(h):=d\sum_{c\in C_h}\rho^2/|c|^2$ satisfies
\begin{equation}\label{eq:Mh}
M(h)>\frac{12}{25}(1-h)\qquad(0<h<1).
\end{equation}
The domains $C_h$ are decreasingly nested as $h$ increases (the tangent discs shrink about $0$, the lower cutoff $h\rho$ rises, and all contain $c_1$). Therefore, for any $0\le b<1$, each copy $c\in C_b$ contributes to $M(h)$ on a subinterval of $[b,|P(c)|/\rho)$, so
\[
d\sum_{c\in C_b}\left|\frac{P(c)}{c}\right|^2\ge b^2 M(b)+\int_b^1 2h\,M(h)\,dh>\frac{12}{25}\Bigl(b^2(1-b)+\int_b^1 2h(1-h)\,dh\Bigr)=\frac{4}{25}(1-b^3),
\]
proving~\eqref{eq:layer-bound} and Theorem~\ref{thm:linear}.
\end{proof}

\section{Macroscopic critical-point geometry and the filled lemniscate}\label{sec:macro}

Throughout this section we normalize $P(0)=0$ and $P'(0)=1$, and write $n:=d-1$, $R:=\max_j|c_j|$, $M:=\max_j|P(c_j)|$, $X:=dD(P)$, and $G:=(\prod_{j=1}^n |c_j|^{-1})^{1/n}$.

\begin{proposition}[Lemniscate projection and farthest-radius scale]\label{prop:lemniscate-scale}
For every degree $d\ge 2$, with $K:=4(2X)^{1/n}$,
\begin{equation}\label{eq:RG-scale}
X\ge\frac{(RG/4)^n}{2}\qquad\text{and}\qquad \frac{1}{4 K^{25 X^2}}\le\frac{d\rho}{R}\le X.
\end{equation}
In particular, in first inverse units ($\rho=1$) along any sequence with $X=dD$ bounded, $R\asymp d$.
\end{proposition}

\begin{proof}
For any $T>M$, every component of $\{|P|<T\}$ is bounded, simply connected, and maps properly onto $\{|w|<T\}$ with degree equal to its number of zeros and critical-copy count equal to that degree minus one. Summing over all components gives $n=d-(\text{number of components})$, so $\{|P|<T\}$ is connected and contains a path from $0$ to a farthest critical point $c_{\max}$ with $|c_{\max}|=R$. Rotate so that $c_{\max}=R>0$, project all $d$ zeros $\zeta_k$ of $P$ onto $\R$, and set $Q(x):=\prod_{k=1}^d(x-\RePart\zeta_k)$. For every $x\in[0,R]$ there is $z$ on the path with $\RePart z=x$, so $|Q(x)|\le\prod|z-\zeta_k|=(d/G^n)|P(z)|<(d/G^n)T$ (since the leading coefficient of $P$ has modulus $G^n/d$). By Chebyshev's minimal-deviation theorem on $[0,R]$, $\max_{[0,R]}|Q|\ge 2(R/4)^d$. Letting $T\downarrow M$ and using $M\le XR/d$ gives $X\ge (RG/4)^n/2$, so $RG\le K$.

For the second inequality in~\eqref{eq:RG-scale}, put $x_j:=d\rho/|c_j|$ and $x_{\min}:=d\rho/R$. Any first singular endpoint $c_1$ has $\rho=|P(c_1)|\le D|c_1|\le DR$, so $x_{\min}\le X$. For the lower bound, \eqref{eq:Mh} at $h=1/2$ gives $d\sum_{c\in C_{1/2}}\rho^2/|c|^2>6/25$. Every $c\in C_{1/2}$ has $\rho/2<|P(c)|\le D|c|$, hence $x_c<2X$. Let $f$ be the fraction of all $n$ copies with $1/4<x_j<2X$. Using $d\sum\rho^2/|c|^2=d^{-1}\sum x_c^2$, we get $6/25<(n/d)(1/16+4X^2 f)$, forcing $f>1/(25X^2)$. If $x_{\min}<1/4$, these copies contribute at least $f\log(1/(4x_{\min}))$ to $n^{-1}\sum\log(x_j/x_{\min})=\log(RG)\le\log K$, giving $x_{\min}\ge 1/(4K^{25X^2})$; if $x_{\min}\ge 1/4$, this holds since $K\ge 1$.
\end{proof}

Inequality~\eqref{eq:cont-markov} below is a weaker form of a known Markov-type inequality. For every continuum $E\subset\C$ and every polynomial $Q$ of degree at most~$d$, Eremenko~\cite{Eremenko2007}, sharpening Pommerenke~\cite{Pommerenke1959}, proved $\operatorname{cap}(E)\max_E|Q'|\le 2^{1/d-1}d^2\max_E|Q|$; hence $\max_E|Q'|\le 2^{1/d+1}d^2\max_E|Q|/\diam E$ when $\diam E>0$. We include a short proof of the weaker form.

\begin{proposition}[Radial Lagrange interpolation and square-root counting]\label{prop:radial-interp}
Write $y_j:=|c_j|/R$. For every $s>0$,
\begin{equation}\label{eq:radial-tail}
\sum_{j=1}^n\log^+\frac{s}{y_j}\le\log\frac{X}{ds}+d\,\arcosh(1+4s)\le\log\frac{X}{ds}+d\sqrt{8s}.
\end{equation}
Consequently, for every continuum $E\subset\C$ with $\diam E>0$ and every polynomial $Q$ of degree at most~$d$,
\begin{equation}\label{eq:cont-markov}
\max_{x\in E}|Q'(x)|\le \frac{2\cosh(2)\,d^2}{\diam E}\max_{z\in E}|Q(z)|.
\end{equation}
Moreover, if $X=dD$ stays bounded, then:
\begin{enumerate}
\item[(a)] in first inverse units ($\rho=1$), there is $C=C(X)$ such that $\#\{j:|c_j|\le r\}\le C\sqrt{dr}$ for every $r>0$;
\item[(b)] (scale-invariantly, with no unit normalization required) the empirical logarithms $\log(|c_j|/R)$ are uniformly integrable, and if the empirical measures $\sigma_d$ of $c_j/R$ converge weakly to $\sigma$, then $\sigma(\{|z|\le t\})\le 4\sqrt{t}/\log 2$ for all $t>0$ and $n^{-1}\sum\log(|c_j|/R)\to\int\log|z|\,d\sigma(z)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $T>M$, pick a path in $\{|P|<T\}$ from $0$ to a farthest critical point of modulus $R$, and let $T_d$ denote the degree-$d$ Chebyshev polynomial ($T_d(x)=\cosh(d\arcosh x)$ for $x\ge 1$). Choose nodes $z_j$ on the path with $|z_j|=t_j:=R(1-\cos(j\pi/d))/2$ ($0\le j\le d$). By Lagrange interpolation and the reverse triangle inequality, for $|z|\le u$,
\[
|P(z)|\le T\sum_{j=0}^d\prod_{k\ne j}\frac{u+t_k}{|t_j-t_k|}=T\,T_d\Bigl(1+\frac{2u}{R}\Bigr),
\]
where the identity follows by evaluating the Lagrange basis of $T_d(1-2x/R)$ at $x=-u$ (its values at $t_j$ are $(-1)^j$). Letting $T\downarrow M$ and applying Cauchy's estimate on the disc of radius $sR$ centered at any $z$ with $|z|=sR$ gives $|P'(z)|\le M T_d(1+4s)/(sR)\le X T_d(1+4s)/(ds)$. Averaging $\log|P'|$ over $\{|z|=sR\}$ yields $\sum_{j=1}^n\log^+(s/y_j)$ by Jensen's formula and $P'(0)=1$. Since $T_d(x)\le\exp(d\arcosh x)$ and $\arcosh(1+4s)\le\sqrt{8s}$, this proves~\eqref{eq:radial-tail}.

For~\eqref{eq:cont-markov}, given $x\in E$, pick $y\in E$ with $|y-x|\ge(\diam E)/2$, translate $x$ to $0$, and by connectedness of $E$ choose nodes $z_j\in E$ with $|z_j-x|=t_j$ (with $R_E:=|y-x|$ in place of $R$) and repeat the same radial Lagrange interpolation to get $|Q(z)|\le\|Q\|_E\,T_d(1+2|z-x|/|y-x|)$; Cauchy's estimate on $|z-x|=|y-x|/d^2$ gives $|Q'(x)|\le\|Q\|_E\,T_d(1+2/d^2)\,d^2/|y-x|\le 2\cosh(2)\,d^2\|Q\|_E/\diam E$ (using $\arcosh(1+2/d^2)\le 2/d$).

For~(a), put $s=2r/R$ in~\eqref{eq:radial-tail}: for $r\ge 1$, every copy with $|c_j|\le r$ contributes at least $\log 2$, while $R\asymp d$ (Proposition~\ref{prop:lemniscate-scale}) bounds $\log(X/(ds))\le C$ and $d\sqrt{8s}\le C\sqrt{dr}$. By Koebe's quarter theorem applied to the normalized inverse $f:\D\to\C$, every critical point satisfies $|c_j|\ge 1/4$, so for $r<1/4$ the count is $0$, and for $1/4\le r<1$ it is bounded by the $r=1$ count $\le C\sqrt{d}\le 2C\sqrt{dr}$. For~(b), applying~\eqref{eq:radial-tail} at $s=2t$ gives $\limsup n^{-1}\#\{y_j\le t\}\le 4\sqrt{t}/\log 2$; hence $\sigma(\{|z|<t'\})\le\liminf\sigma_d(\{|z|<t'\})\le 4\sqrt{t'}/\log 2$ for every $t'>t$, and letting $t'\downarrow t$ yields $\sigma(\{|z|\le t\})\le 4\sqrt{t}/\log 2$. On $\{y_j\le t\}$, $n^{-1}\sum_{y_j\le t}(-\log y_j)=n^{-1}\sum\log^+(t/y_j)+\log(1/t)\,n^{-1}\#\{y_j\le t\}$, whose $\limsup$ is at most $\sqrt{8t}+(4/\log 2)\sqrt{t}\log(1/t)\to 0$ as $t\downarrow 0$, proving uniform integrability and convergence of the log potential at~$0$.
\end{proof}

\begin{proposition}[Filled lemniscate and exterior Green limit]\label{prop:filled-lemniscate}
Normalize $P_d(0)=0$, $P_d'(0)=1$, and $\max_c|c|=1$. Suppose $d\to\infty$, $dD(P_d)\le Q$, and the empirical measure $\sigma_d$ of the $d-1$ critical copies converges weakly to $\sigma$. Put $V(z):=\int\log|z-u|\,d\sigma(u)$, $\ell:=V(0)$, and $H(z):=V(z)-\ell$. Then for every fixed $B>Q$ and $\tau_d:=B/d$, the functions $g_d:=d^{-1}\log^+(|P_d|/\tau_d)$ converge locally uniformly on $\C$ to $H^+$.
\end{proposition}

\begin{proof}
Set $K_d:=\{|P_d|\le \tau_d\}$; by Proposition~\ref{prop:lemniscate-scale} each $K_d$ is connected and contains $0$ and a point of modulus $1$. Let $\ell_d:=\int\log|u|\,d\sigma_d(u)\to\ell$ (Proposition~\ref{prop:radial-interp}(b)). The leading coefficient of $P_d$ has modulus $e^{-(d-1)\ell_d}/d\ge 1/d$. Applying Chebyshev projection along a path between any two points of $K_d$ at distance $S$ gives $\tau_d\ge(2/d)(S/4)^d$, so $\diam K_d\le 4(B/2)^{1/d}$. For any $x\in K_d$, one of $0$ or the unit-modulus point lies at distance $\ge 1/2$ from $x$; radial Lagrange interpolation from $x$ yields $g_d(z)\le\sqrt{8\,\dist(z,K_d)}$ uniformly on $\C$.

Pass to a Hausdorff-convergent subsequence $K_d\to K$. Off $K$, $g_d$ is positive harmonic and locally bounded, hence converges locally uniformly along a further subsequence to a continuous function $g$ on $\C$ that vanishes on $K$ and is harmonic off $K$ (so $g=0$ on every bounded complementary component of $K$). Since all zeros of $P_d$ lie in $K_d$, $g(z)=\log|z|-\ell+O(1/|z|)$ as $z\to\infty$, so $g$ is the Green function of the unbounded complementary component $\Omega_\infty$ of $K$. On compact subsets of $\Omega_\infty$, $2\partial g_d=P_d'/(dP_d)\to 2\partial g\ne 0$ (since all critical points lie in $K_d$, by Hurwitz and growth at $\infty$), whence $(d-1)^{-1}\log|P_d'|\to g$. Since $(d-1)^{-1}\log|P_d'(z)|=\int\log|z-u|\,d\sigma_d(u)-\ell_d$, weak convergence gives $g=H$ on $\Omega_\infty$. On the filled hull $\widehat{K}=\C\setminus\Omega_\infty$, averaging $\log|P_d'|$ over $|y-z|=s$ (via $\avg_{|y-z|=s}\log|y-u|=\log\max(s,|z-u|)$) and applying Cauchy's estimate on $B(y,s)$ (which gives $|P_d'(y)|\le(\tau_d/s)\exp(d\max_{|w-z|\le 2s}g_d(w))$) yields $\int\log\max(s,|z-u|)\,d\sigma(u)\le\ell+\max_{|w-z|\le 2s}g(w)$; letting $s\downarrow 0$ gives $H\le 0$ on $\widehat{K}$. Thus $g=H^+$ everywhere, independent of the subsequence, giving full-sequence convergence.
\end{proof}

\section{Coalescence of first targets and the logarithmic tract}\label{sec:tract}

\subsection{Multiphase Dirichlet-energy monotonicity}

From now on we write $F_d$ for the polynomial in first inverse units. We collect the planar monotonicity inequalities of Alt--Caffarelli--Friedman (ACF) type~\cite{ACF1984} that we use, in one lemma. Part~(b) is the planar case of the many-phase monotonicity formula of Conti, Terracini, and Verzini~\cite{CTV2005}, stated here on a range of radii on which every phase already has positive energy (the phases need not meet the center); we include the short proof. For a nonnegative, continuous, locally Lipschitz subharmonic function $w$ on a disc $B_r=B(z_0,r)$, write $I_w(r):=\int_{B_r}|\nabla w|^2\,dA$.

\begin{lemma}[Planar multiphase monotonicity]\label{lem:multiphase}
Let $w_1,\dots,w_k\ge 0$ ($k\ge 2$) be continuous, locally Lipschitz, subharmonic functions on $B(z_0,R)$ with pairwise disjoint positive sets ($w_i w_j=0$ for $i\ne j$).
\begin{enumerate}
\item[(a)] \emph{Flux and cutoff bounds.} For a.e.\ $r\in(0,R)$, $I_{w_i}(r)\le\int_{\partial B_r}w_i\,\partial_r w_i\,ds=\frac{r}{2}m_i'(r)$ where $m_i(r):=\int_0^{2\pi}w_i(z_0+re^{i\vartheta})^2\,d\vartheta$. For $r\le R/2$, $I_{w_i}(r)\le C\avg_{B_{2r}}w_i^2$ with an absolute constant $C$. Moreover, if $w_1(y)\ge a>0$ for some $y\in B_{r/4}$ and $w_2$ is positive somewhere in $B_{r/4}$, then $I_{w_1}(r)\ge c\,a^2$ with an absolute constant $c>0$.
\item[(b)] \emph{Multiphase growth.} If $[r_1,r_2]\subset(0,R)$ and $I_{w_i}(r_1)>0$ for every $i$, and $\theta_i(r)$ denotes the angular length of $\{w_i>0\}$ on $\partial B_r$, then $r I_{w_i}'(r)/I_{w_i}(r)\ge 2\pi/\theta_i(r)$ for a.e.\ $r$, and consequently
\[
\frac{d}{dr}\log\prod_{i=1}^k I_{w_i}(r)\ge\frac{k^2}{r}\qquad\text{for a.e.\ }r\in[r_1,r_2],
\qquad
\prod_{i=1}^k\frac{I_{w_i}(r_2)}{I_{w_i}(r_1)}\ge\Bigl(\frac{r_2}{r_1}\Bigr)^{k^2}.
\]
\item[(c)] \emph{ACF mean-square bound ($k=2$).} If $k=2$ and near $z_0$ we have $w_i=(h_i)_+$ where $h_1,h_2$ are harmonic with $h_i(z_0)=0$ and nonzero gradients at $z_0$ in opposite directions, with $\{w_1>0\}$ and $\{w_2>0\}$ on opposite sides of a smooth curve through $z_0$, then $I_{w_1}(r)I_{w_2}(r)/r^4$ is nondecreasing on $(0,R)$ with limit $(\pi/2)^2|\nabla h_1(z_0)|^2|\nabla h_2(z_0)|^2$ as $r\downarrow 0$, and for every $r\in(0,R)$ (and at $r=R$ if $w_1,w_2$ extend continuously to $\overline{B(z_0,R)}$),
\[
\int_0^{2\pi}\bigl(w_1^2+w_2^2\bigr)(z_0+re^{i\vartheta})\,d\vartheta\ge \pi r^2|\nabla h_1(z_0)|\,|\nabla h_2(z_0)|.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $w\ge 0$ is subharmonic and locally Lipschitz, $\Delta(w^2)\ge 2|\nabla w|^2$ distributionally, giving $I_w(r)\le\int_{\partial B_r}w\partial_r w\,ds=\frac{r}{2}m'(r)$ by Green's formula and $I_w(r)\le C\avg_{B_{2r}}w^2$ by testing against a smooth radial cutoff supported in $B_{2r}$. If $w_1(y)\ge a$ and $w_2$ is positive at some point in $B_{r/4}$, the submean property for $w_1^2$ gives $\avg_{B_{r/2}}w_1^2\ge c_1 a^2$, so every circle mean of $w_1^2$ on $[r/2,r]$ is $\ge c_1 a^2$; by the maximum principle $w_2$ attains a positive value on every circle $\partial B_s$ ($s\in[r/2,r]$), so $w_1$ vanishes at some point on $\partial B_s$, and the angular Poincar\'e inequality $\int_{\partial B_s}w_1^2\le 4s^2\int_{\partial B_s}|\nabla_{\mathrm{tan}}w_1|^2$ integrated over $[r/2,r]$ gives $I_{w_1}(r)\ge c a^2$.

(b) Since $k\ge 2$ and $I_{w_j}(r_1)>0$ for $j\ne i$, the maximum principle forces $w_j>0$ somewhere on $\partial B_r$, so $w_i$ vanishes at some point of $\partial B_r$ and every component of $\{w_i>0\}\cap\partial B_r$ is a proper open arc with zero endpoints. On each such arc of angular length $\alpha\le\theta_i(r)$, Wirtinger's inequality gives $\int w_i^2\le(\alpha r/\pi)^2\int|\nabla_{\mathrm{tan}}w_i|^2$. By Cauchy--Schwarz and $2ab\le a^2+b^2$,
\[
I_{w_i}(r)\le\int_{\partial B_r}w_i|\partial_r w_i|\le\frac{\theta_i(r)r}{2\pi}\int_{\partial B_r}\bigl(|\partial_r w_i|^2+|\nabla_{\mathrm{tan}}w_i|^2\bigr)=\frac{\theta_i(r)r}{2\pi}I_{w_i}'(r).
\]
Since $\sum_{i=1}^k\theta_i(r)\le 2\pi$, Cauchy--Schwarz gives $\sum_{i=1}^k 2\pi/\theta_i(r)\ge k^2$, yielding~(b).

(c) Near $z_0$, $w_i(z_0+re^{i\vartheta})=r|\nabla h_i(z_0)|(\cos(\vartheta-\vartheta_i))_++O(r^2)$, so $I_{w_i}(r)=(\pi/2)|\nabla h_i(z_0)|^2 r^2+O(r^3)$. By~(b) with $k=2$, $I_{w_1}(r)I_{w_2}(r)/r^4$ increases from $(\pi/2)^2|\nabla h_1(z_0)|^2|\nabla h_2(z_0)|^2$. Thus $(r/2)(m_1+m_2)'(r)\ge I_{w_1}(r)+I_{w_2}(r)\ge 2\sqrt{I_{w_1}(r)I_{w_2}(r)}\ge \pi r^2|\nabla h_1(z_0)||\nabla h_2(z_0)|$. Dividing by $r/2$ and integrating over $[0,r]$ gives~(c).
\end{proof}

\subsection{Nontangential escape and three-phase target coalescence}

Work now in first inverse units ($\rho_d=1$, $F_d(0)=0$, $F_d'(0)=1$) with $dD(F_d)\le J<\infty$. Let $f_d:\D\to\C$ be the normalized univalent inverse branch ($f_d(0)=0$, $f_d'(0)=1$). Passing to a subsequence (by compactness of normalized univalent functions and Proposition~\ref{prop:lemniscate-scale}), we have $f_d\to f$ locally uniformly on $\D$, and the joint empirical law of $(u,v)=(c/d,F_d(c))$ converges weakly to a compactly supported probability measure $\mu$. Let $S\subset\T$ be the compact set of boundary points across which $f$ admits no local conformal continuation.

\begin{proposition}[Nontangential escape at boundary singularities]\label{prop:escape}
For every $A\in S$, $f(z)\to\infty$ as $z\to A$ in every fixed Stolz cone. In particular, $S$ is nonempty (every Hausdorff limit point of first singular targets of $f_d$ lies in $S$).
\end{proposition}

\begin{proof}
Fix $A\in S$ and $t\in(0,1)$; set $w:=tA$, $\tau:=1-t$, and $b_d:=f_d(w)$. The Taylor radius $r_d$ of the inverse of $F_d$ at $w$ through $b_d$ satisfies $r_d\ge\tau$; we claim $r_d\to\tau$. Otherwise along a subsequence the inverse continues univalently to $B(w,\tau+\varepsilon)$, and schlicht compactness produces a conformal continuation of $f$ across $A$, contradicting $A\in S$. Let $v_d$ be any first singular target of this recentered inverse ($|v_d-w|=r_d$). Since $f_d$ is analytic on $\D$, $v_d\notin\D$, so $r_d\to\tau$ forces $v_d\to A$.

Apply Proposition~\ref{prop:local-mass} ($\delta=1/4$) at the shifted mark $b_d$ (with derivative $1/f_d'(w)$):
\[
\frac{1}{25d}<\sum_{|F_d(c)-v_d|<r_d/4}\frac{|F_d(c)-w|^2\,|f_d'(w)|^2}{|c-b_d|^2}.
\]
On this target disc $|F_d(c)|\ge 1-\tau/4-o(1)$, so $|c|/d\ge (1-\tau/4)/(2J)$ stays bounded away from $0$, while $b_d/d\to 0$ and $f_d'(w)\to f'(tA)$. Passing to the weak limit $\mu$ gives
\[
\frac{1}{25}\le |f'(tA)|^2\int_{|v-A|\le\tau/4}|v-tA|^2|u|^{-2}\,d\mu(u,v)\le |f'(tA)|^2\cdot\Bigl(\frac{5\tau}{4}\Bigr)^2\cdot\Bigl(\frac{J}{1-\tau/4}\Bigr)^2.
\]
Hence $\tau|f'(tA)|\ge 3/(25J)$ for all $t\in(0,1)$. In any fixed Stolz cone ending at $A$, Koebe's distortion theorem compares $(1-|z|^2)|f'(z)|$ from below to a positive multiple of $(1-t^2)|f'(tA)|$, and Koebe's quarter theorem then keeps $f(z)$ at a uniformly positive distance from $\partial f(\D)$. Thus no subsequence of $f(z)$ can converge to a finite point (which would lie in $f(\D)$, contradicting $|z|\to 1$), so $f(z)\to\infty$. Conversely, every limit of first singular targets of $f_d$ satisfies the same estimate along $[0,A)$, hence lies in $S$.
\end{proof}

\begin{proposition}[Three-phase coalescence of first targets]\label{prop:coalescence}
Keep first inverse units with $dD(F_d)\le J$. Suppose $b_1,b_2$ are two, not necessarily distinct, regular points with $|b_i|$ and $|w_i|$ (where $w_i:=F_d(b_i)$) bounded and $|F_d'(b_i)|,t_i$ bounded above and away from $0$, such that the local inverse branch $\varphi_i$ of $F_d$ sending $w_i$ to $b_i$ is univalent on $B(w_i,t_i)$. Let $v_i\in\partial B(w_i,t_i)$ satisfy $|v_i|\ge a>0$ and $|v_1-v_2|\ge\delta>0$, with radial lift endpoints $z_i:=\lim_{t\uparrow 1}\varphi_i(w_i+t(v_i-w_i))$. Then for all sufficiently large $d$,
\begin{equation}\label{eq:short-endpoint}
\min(|z_1|,|z_2|)\le C\sqrt{d}\,(\log d)^5,
\end{equation}
where $C$ depends only on $J,a,\delta$ and the uniform bounds on $b_i,w_i,F_d'(b_i),t_i$. Consequently, if both $v_i$ are first singular targets of the germs $\varphi_i$ at $w_i$, they must coalesce ($|v_1-v_2|\to 0$); in particular $|S|=1$.
\end{proposition}

\begin{proof}
Set $Q:=F_d'$ and $R:=\min(ad/[100(J+1)],|z_1|/8,|z_2|/8)$; we show $R\le C\sqrt{d}(\log d)^5$ (we may assume $R\to\infty$). On $B_{2R}$ (writing $B_r:=B(0,r)$) every critical point satisfies $|F_d(c)|\le a/50$, and $|z_1|,|z_2|\ge 8R$.

We construct three disjoint subharmonic phases on $B_{2R}$. Write $\xi_i:=(F_d-w_i)/t_i$ and $e_i:=(v_i-w_i)/t_i\in\T$. Fix a large threshold $T>0$ (chosen below). On the $i$-th inverse sheet $\varphi_i(B(w_i,t_i))$, set $H_i:=[\RePart((e_i+\xi_i)/(e_i-\xi_i))-T]_+$ and extend by $0$ elsewhere; by properness of the polynomial $F_d$ and Carath\'eodory's theorem (the boundary of the algebraic domain $\varphi_i(B(w_i,t_i))$ is locally connected), $\varphi_i$ extends continuously to $\overline{B(w_i,t_i)}$ with unique boundary point $z_i$ over $v_i$, and since $z_i$ lies outside $B_{2R}$, $H_i$ is continuous, locally Lipschitz, and subharmonic on $B_{2R}$. Put
\[
\Phi:=\log^+\bigl|(2/a^4)\,Q(F_d-v_1)^2(F_d-v_2)^2\bigr|.
\]
Then $\Phi(0)\ge\log 2$. On the $i$-th sheet, Koebe distortion gives $|Q|\le 8|Q(b_i)|/(1-|\xi_i|)$, while $H_i>0$ gives (via $\RePart\frac{e_i+\xi_i}{e_i-\xi_i}=\frac{1-|\xi_i|^2}{|e_i-\xi_i|^2}>T$) $|F_d-v_i|\le 2t_i/T$ and $|F_d-v_i|^2\le 2t_i^2(1-|\xi_i|)/T$; fixing $T$ sufficiently large makes $H_1,H_2,\Phi$ have pairwise disjoint positive sets with $\{H_i>0\}\subset\{|F_d-v_i|<\delta/8\}$. Testing at $\xi_i=te_i$ gives a fixed $r_0$ such that $H_1,H_2,\Phi$ are each bounded below by a fixed positive constant inside $B_{r_0/4}$.

When $H_i$ grows too large we switch to a localized derivative-decay phase $N_i$ supported near $F_d=v_i$ and vanishing on $\{|Q|\ge h\}$ (the letters $X$, $Z$, $u$, $h$, and $M$ are local to this proof). Given a radius $S_0$ and parameters $h,M>0$ with $hS_0\le M$, put $X:=F_d-zQ$ (so $X'=-zQ'$), $Z:=Q/h$, $u:=-\log|Z|$, and define on $\{|Z|<1\}\cap B_{S_0}$
\[
N_i(z;h,M):=\Bigl[u-\frac{u+1-|Z|}{32}\sum_{\tau\in\{\pm 1,\pm i\}}\exp\Bigl(\frac{\RePart(\tau(X-v_i))}{5M}\Bigr)\Bigr]_+,
\]
extended by $0$ on $\{|Z|\ge 1\}$. Putting $\psi_0(r):=-\log r+1-r$ and $f_\tau:=\RePart(\tau(X-v_i))/M$, we have $|\nabla f_\tau|=|zQ'|/M\le |Z'|$, $\Delta\psi_0(|Z|)=-|Z'|^2/|Z|$, and $|Z|\psi_0(|Z|)\le 1$, so off $\{Q=0\}$
\[
\Delta\bigl(e^{f_\tau/5}\psi_0(|Z|)\bigr)\le \frac{e^{f_\tau/5}|Z'|^2}{|Z|}\Bigl(-1+\frac{2(1+|Z|)}{5}+\frac{|Z|\psi_0(|Z|)}{25}\Bigr)\le 0.
\]
Thus $N_i$ is subharmonic off $\{Q=0\}$, and hence across $\{Q=0\}$ whenever $N_i$ vanishes in a neighborhood of the zeros of $Q$. Where $N_i>0$, we have $|X-v_i|\le 5\sqrt{2}M\log 32$ and hence $|F_d-v_i|<26M$; for $M\le m:=\min(a,\delta,1)/1000$ this excludes all critical points in $B_{2R}$ (where $|F_d(c)|\le a/50$). Thus $N_i$ is continuous, locally Lipschitz, and subharmonic on $B_{S_0}$, obeys $0\le N_i\le\log^+(h/|Q|)$, and satisfies $N_i\ge(\log 2)/2$ whenever $0<|Q|\le h/2$ and $|X-v_i|\le M$. Set $m_0:=m/100$, $h_1:=m/(2R)$, and $N_i^{\mathrm{fin}}:=N_i(\cdot;h_1,m)$ on $B_{2R}$; note $\Phi=0$ on $\{N_i^{\mathrm{fin}}>0\}$ for large $R$.

By Proposition~\ref{prop:radial-interp}(a), $\#\{|c|\le s\}\le C\sqrt{ds}$ for all $s>0$, so $\sum\log(1+2R/|c|)\le C\sqrt{dR}$. Thus $\log^+|Q|$ and $\log^+|F_d|$ are $O(\sqrt{dR})$ on $B_{2R}$, and the normalized area $L^2$-norm $(\avg_{B_R}(\log^-|Q|)^2)^{1/2}$ is also $O(\sqrt{dR})$ (at most $C\sqrt{dR}$ copies in $B_{2R}$ each have bounded rescaled $L^2$-norm, while distant copies contribute $\le 2R/|c|$, summing to $O(\sqrt{dR})$ by partial summation from Proposition~\ref{prop:radial-interp}(a)). By Lemma~\ref{lem:multiphase}(a), $I_\Phi(R/16)$ and $I_{N_i^{\mathrm{fin}}}(R/16)$ are at most $CdR$.

Set $L:=\log d$. For each $i\in\{1,2\}$, follow $H_i$ up to $R/4$ until the first radius $\rho\ge r_0$ where $\max_{\overline{B}_\rho}H_i\ge L^6$. If no hit occurs, keep $H_i$ on $[r_0,R/16]$ (energy $\le CL^{12}$). If a hit occurs, at some $z^*\in\overline{B}_\rho$ we have $|F_d(z^*)-v_i|\le 2t_i/L^6$. Follow the straight target segment from $F_d(z^*)$ to $v_i$ on the $i$-th branch until reaching radius $2\rho$ (possible since $|z_i|\ge 8R$); the source arc has length $\ge\rho$ and target length $\le 2t_i/L^6$, giving $y\in\overline{B}_{2\rho}$ with $0<|Q(y)|\le C/(\rho L^6)$ and $|F_d(y)-v_i|\le C/L^6$.
\begin{itemize}
\item If $\rho\ge R/L^4$, then $|Q(y)|\le h_1/2$ and $|X(y)-v_i|<m$, so $N_i^{\mathrm{fin}}(y)\ge(\log 2)/2$; discard $[\rho/2,8\rho]$ (stopping at $\rho/2$ if $8\rho>R/16$) and switch from $H_i$ to $N_i^{\mathrm{fin}}$ (using continuity of $N_i^{\mathrm{fin}}$ at $y\in\overline{B}_{2\rho}$ to apply Lemma~\ref{lem:multiphase}(a) on $B_{8\rho}$).
\item If $\rho<R/L^4$, introduce the intermediate phase $N_i^{\mathrm{int}}:=N_i(\cdot;m_0/S_1,m_0)$ on $B_{S_1}$ with $S_1:=\rho L^4$ (note $\Phi=0$ on $\{N_i^{\mathrm{int}}>0\}$ for large $d$). Then $N_i^{\mathrm{int}}(y)\ge(\log 2)/2$, so $I_{N_i^{\mathrm{int}}}(8\rho)\ge c$ by Lemma~\ref{lem:multiphase}(a) (using $\Phi$). On $[8\rho,S_1/8]$, $rI'/I\ge 1$ (since $\Phi>0$ somewhere on each circle by the maximum principle, forcing the disjoint phase $N_i^{\mathrm{int}}$ to vanish there), so $I_{N_i^{\mathrm{int}}}(S_1/8)\ge cS_1/\rho=cL^4$, forcing $\max_{\overline{B}_{S_1/4}}N_i^{\mathrm{int}}\ge c'L^2>2\log d$. At the first radius $\sigma\in[8\rho,S_1/4]$ where $N_i^{\mathrm{int}}$ hits $2\log d$, we have $|Q|\le (m_0/S_1)d^{-2}\le h_1/2$ (since $R=O(d)$ and $S_1 d^2\gg d$) and $|X-v_i|<m$, triggering $N_i^{\mathrm{fin}}\ge(\log 2)/2$. We discard $[\rho/2,8\rho]$ and $[\sigma/2,8\sigma]$ (stopping at $\sigma/2$ if $8\sigma>R/16$; if $\sigma\le 16\rho$, the discarded intervals overlap and we switch directly from $H_i$ to $N_i^{\mathrm{fin}}$), and switch successively from $H_i$ (energy $\le CL^{12}$) to $N_i^{\mathrm{int}}$ (energy $\le CL^2$) to $N_i^{\mathrm{fin}}$ on the remaining subintervals.
\end{itemize}
The discarded intervals have total logarithmic length $O(1)$. On the remaining subset of $[r_0,R/16]$, three disjoint active phases have energies starting at $\ge c>0$. By Lemma~\ref{lem:multiphase}(b) ($k=3$) and telescoping each function's monotone energy,
\[
9\log R-O(1)\le 3\log(dR)+2(12\log L+2\log L)+O(1),
\]
giving $6\log R\le 3\log d+28\log\log d+O(1)$, i.e., $R\le C\sqrt{d}(\log d)^{14/3}$. This proves~\eqref{eq:short-endpoint}.

If both $v_i$ are first singular targets, both endpoints are critical with $|z_i|\ge ad/J$, impossible for large $d$. For $A_1,A_2\in S$, recentering at $w_i=A_i/2$ as in Proposition~\ref{prop:escape} gives $t_i\to 1/2$ and $v_i\to A_i$, forcing $A_1=A_2$. Thus $|S|=1$.
\end{proof}

\subsection{The twice-punctured covering and logarithmic tract}

Let $\Omega$ be the connected component containing $0$ of the open set where $F_d$ converges locally uniformly along our subsequence to a finite holomorphic function $F$.

\begin{proposition}[Covering property and logarithmic tract]\label{prop:tract}
Let $A$ be the unique point of $S$ from Proposition~\ref{prop:coalescence}. Then $\Omega$ is simply connected and unbounded, $F(0)=0$, $F'(0)=1$, and
\[
F:\Omega\setminus F^{-1}(\{0,A\})\longrightarrow \C\setminus\{0,A\}
\]
is a surjective unbranched covering. Moreover, the component of $\{0<|F-A|<1\}$ in $\Omega$ containing the marked radial lift $f(tA)$ ($0<t<1$) is parametrized injectively by $\HH$ via a holomorphic map $\Psi:\HH\to\Omega$ satisfying
\[
F(\Psi(s))=A(1-e^{-s}),\qquad \Psi(x)=f\bigl((1-e^{-x})A\bigr)\quad(x>0),
\]
and $\Psi$ extends holomorphically across $s=0$ with $\Psi(0)=0$ and $|\Psi'(0)|=1$.
\end{proposition}

\begin{proof}
By Rouch\'e's theorem on compact discs inside $f(\D)$, $f(\D)\subset\Omega$ with $F\circ f=\mathrm{id}$, so $F(0)=0$, $F'(0)=1$, and $\Omega$ is unbounded (Proposition~\ref{prop:escape}). By the maximum principle on pairwise differences $F_d-F_{d'}$, $\Omega$ is simply connected. Every critical point of $F$ in $\Omega$ is a limit of critical points of $F_d$ (by Hurwitz), hence has value $0$ since $|F_d(c)|\le J|c|/d\to 0$.

Take any $y\in\Omega$ with $W:=F(y)\in\C\setminus\{0,A\}$. Then $F'(y)\ne 0$, so local inverses $h_d$ of $F_d$ near $W$ through $y_d\to y$ (paired with the mark $f_d(A/2)$ targeting~$A$) satisfy the hypotheses of Proposition~\ref{prop:coalescence}, with first inverse radii bounded away from~$0$ by Rouch\'e's theorem and bounded above by $|W|+O(1)$ because Proposition~\ref{prop:lemniscate-scale} bounds all critical values $|F_d(c)|\le DR=O(1)$. Hence every limit of their first singular targets must be $0$ or $A$, so the first inverse radii of $h_d$ have $\liminf\ge\dist(W,\{0,A\})$. By schlicht compactness and Rouch\'e's theorem, the inverse germ of $F$ at $y$ continues univalently over $B(W,\dist(W,\{0,A\}))$ with image inside $\Omega$. Lifting arbitrary paths in $\C\setminus\{0,A\}$ from $f(\D)\setminus\{0\}$ gives surjectivity, and discs of radius $\dist(W,\{0,A\})/4$ are evenly covered, proving the covering property.

Restricting this covering to $B(A,1)\setminus\{A\}$, the marked component $T$ over $0<|F-A|<1$ is either a finite cyclic cover $F(T_0(\xi))=A(1-\xi^m)$ ($\xi\in\D\setminus\{0\}$) or the universal cover $F(\Psi(s))=A(1-e^{-s})$ ($s\in\HH$). In the finite-degree case, injectivity of $T_0$ excludes an essential singularity at $\xi=0$ (Casorati--Weierstrass), nontangential escape $f(tA)\to\infty$ excludes a removable singularity, and a pole would place a neighborhood of $\infty$ inside simply connected $\Omega$, forcing $\Omega=\C$ and boundedness of $F$ near $\infty$, contradicting $F'(0)=1$. Hence $T$ is the universal cover, yielding $\Psi$ with $\Psi(x)=f((1-e^{-x})A)$ for $x>0$; since $f$ is conformal near $0$ with $f(0)=0$, $f'(0)=1$, $\Psi$ extends holomorphically across $s=0$ with $\Psi(0)=0$ and $|\Psi'(0)|=1$.
\end{proof}

\section{Sharp asymptotic constant and rigidity}\label{sec:asymp}

\begin{proof}[Proof of Theorem~\ref{thm:asymp}, part 1: $\lim_{d\to\infty} d\,D_{\min}(d)=1$]
Shifted powers $P(z)=((1+z)^d-1)/d$ give $d\,D_{\min}(d)\le 1$. Conversely, take any subsequence with $d\,D(F_d)\to q<\infty$ in first inverse units (with first singular targets $A_d\to A$), and extract $f_d\to f$, $\mu$, $\Omega$, $F$, $A$, and $\Psi$ as in Propositions~\ref{prop:escape}--\ref{prop:tract}. We prove
\begin{equation}\label{eq:sharp-asymp}
1\le\int_{v=A}|u|^{-2}\,d\mu(u,v)\le q^2\,\mu(\{v=A\}),
\end{equation}
which immediately yields $q\ge 1$.

Fix $\delta\in(0,1/2)$ and put $S:=\log(1/\delta)$. Choose regular levels $r_d\uparrow 1$ of $|F_d-A_d|$, put $b_d:=f_d((1-r_d)A_d)\to 0$, and let $U_d$ be the adjacent component of $\{|F_d-A_d|<r_d\}$. Let $V_d\subset U_d$ be the component of $\{|F_d-A_d|<\delta\}$ containing $y_0:=\Psi(S+1)$ (for large $d$, $y_0\in V_d\subset U_d$ by local convergence along the radial lift). Every critical copy $c\in K_d:=\{c\in V_d:F_d'(c)=0\}$ has $|F_d(c)|\ge 1-\delta$, hence $|c|\ge (1-\delta)/D$. Set
\[
u_d(z):=\sum_{c\in K_d} G_{U_d}(z,c).
\]

First, we claim that the Carath\'eodory kernel of $V_d$ at $y_0$ is $T_S:=\Psi(\{\RePart s>S\})$ along every further subsequence. Every compact subset of $T_S$ connected to $y_0$ eventually lies in $V_d$ by convergence on $\Omega$. Conversely, let $U$ be a kernel domain containing $y_0$ for some further subsequence. There $|F_d|\le 1+\delta$, so by normality a still further subsequence converges on $U$ to a holomorphic function $\widetilde{F}$, and $\widetilde{F}=F$ near $y_0$. Let $\widetilde{\Omega}$ be the domain defined as $\Omega$ for that subsequence. Then $\widetilde{\Omega}\supset\Omega\cup U$, and its limit function extends both $F$ and $\widetilde{F}$. Proposition~\ref{prop:tract} applies to it with the same map $\Psi$, since the two parametrizations agree on the real ray and hence everywhere. As $U\setminus\widetilde{F}^{-1}(A)$ is connected, contains $y_0$, and maps into $B(A,\delta)\setminus\{A\}$, it lies in $T_S$. Moreover, $\widetilde{F}$ does not take the value $A$ in $U$: every critical point of the limit function in $\widetilde{\Omega}$ has value $0$ (proof of Proposition~\ref{prop:tract}), so any preimage $z_*\in U$ of $A$ would be simple, and a punctured disc $B(z_*,\varepsilon)\setminus\{z_*\}$ would form a one-sheeted cover of $B(A,\eta)\setminus\{A\}$ inside the connected infinite-sheeted universal cover $T_S$, a contradiction. Hence $U\subset T_S$. Since $V_d$ is simply connected, omits $0$, and contains a fixed disc about $y_0$, Carath\'eodory's kernel theorem~\cite[Theorem~1.8]{Pommerenke1992} gives convergence of the conformal radii of $V_d$ to those of $T_S$.

On $V_d$, $(F_d-A_d)/\delta$ in disc coordinates is a finite Blaschke product with critical copies $K_d$; let $\beta_d$ denote the hyperbolic derivative of $(F_d-A_d)/\delta:V_d\to\D$. By Lemma~\ref{lem:blaschke}, $\beta_d\ge 2|C|/(1+|C|^2)\ge |C|$ (trivially also if $K_d=\emptyset$, where $\beta_d\equiv 1$), and $G_{U_d}\ge G_{V_d}$ gives $u_d\ge-\log\beta_d$. For any $Y_d\to\Psi(x)$ ($x>S$ real), kernel convergence gives $\beta_d(Y_d)\to (x-S)/\sinh(x-S)$ (the hyperbolic derivative of $s\mapsto e^{-(s-S)}$ from $\{\RePart s>S\}$ to $\D$), so
\begin{equation}\label{eq:ud-lower}
\liminf_{d\to\infty} u_d(Y_d)\ge\log\frac{\sinh(x-S)}{x-S}.
\end{equation}

Next, fix $x>S$ and $L>x$. Because $\Psi$ extends holomorphically across $s=0$ and maps $\{|s-L|\le L\}\setminus\{0\}$ into $\Omega$ where $F'\ne 0$, Rouch\'e's theorem transfers $\Psi$ to holomorphic maps $\Psi_d$ on a neighborhood of $\{|s-L|\le L\}$ satisfying $F_d(\Psi_d(s))=A_d(1-r_d e^{-s})$ and $\Psi_d\to\Psi$, with $\Psi_d(0)=b_d$ and $|\Psi_d'(0)|=r_d/|F_d'(b_d)|\to 1$. For large $d$, $\Psi_d(\{|s-L|<L\})\subset U_d\setminus K_d$ (it is bounded while $K_d$ is at distance $\asymp d$) and $\Psi_d(x)\in V_d$. Thus $h_d(s):=u_d(\Psi_d(s))$ is positive harmonic on $\{|s-L|<L\}$ and vanishes at $0$. Mapping $\{|s-L|<L\}$ onto $\HH$ via $s\mapsto s/(1-s/(2L))$ and applying Harnack's inequality between $\varepsilon\downarrow 0$ and $x$ yields
\[
h_d'(0)\ge\Bigl(1-\frac{x}{2L}\Bigr)\frac{h_d(x)}{x}.
\]
Because $|F_d(\Psi_d(s))-A_d|=r_d e^{-\RePart s}$, the real ray $s>0$ is normal to $\partial U_d$ at $b_d$, so $h_d'(0)=|\Psi_d'(0)|\sum_{c\in K_d}P_i(b_d,c)$. By exterior comparison on $F_d-A_d$, $P_o(b_d,\infty)\ge|F_d'(b_d)|/(dr_d)$. Lemma~\ref{lem:grunsky} gives $P_i(b_d,c)\le (dr_d/|F_d'(b_d)|)|c-b_d|^{-2}$, whence
\begin{equation}\label{eq:hd-upper}
\Bigl(1-\frac{x}{2L}\Bigr)\frac{h_d(x)}{x}\le h_d'(0)\le d\Bigl(\frac{r_d}{|F_d'(b_d)|}\Bigr)^2\sum_{c\in K_d}\frac{1}{|c-b_d|^2}.
\end{equation}
Taking $d\to\infty$ with~\eqref{eq:ud-lower}, then $L\to\infty$, then $x\to\infty$ at fixed $\delta$, we obtain
\begin{equation}\label{eq:partial-in-ge1}
\liminf_{d\to\infty}\partial_{\mathrm{in}}u_d(b_d)\ge 1
\qquad\text{and}\qquad
\int_{|v-A|\le\delta}|u|^{-2}\,d\mu(u,v)\ge 1.
\end{equation}
Letting $\delta\downarrow 0$ gives the first inequality in~\eqref{eq:sharp-asymp}; the second follows from $|v|\le q|u|$ on the support of $\mu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:asymp}, part 2: angular rigidity and exponential limit]
Assume now that $q=1$, i.e., $d\,D(F_d)\to 1$. By~\eqref{eq:sharp-asymp} and $|v|\le |u|$ on the support of $\mu$, we have $v=A$ and $|u|=1$ $\mu$-a.e. Let $\sigma$ be the source marginal of $\mu$ (supported on $\T$). Fix $\delta\in(0,1/2)$ and retain $r_d,b_d,U_d,u_d$ from above.

\emph{Step 1: Angular rigidity ($\sigma=\delta_{u_0}$).} Define macroscopic phases on $\C$:
\[
p_d(z):=d^{-1}\log^+\frac{|F_d(dz)-A_d|}{r_d},\qquad n_d(z):=d^{-1}u_d(dz)\;\text{ on }U_d/d\text{ (zero outside)}.
\]
Near $b_d/d$ (away from $K_d/d$, whose points have modulus $\ge (1-\delta)/2$), $p_d,n_d$ satisfy Lemma~\ref{lem:multiphase}(c) with slopes $a_d:=|F_d'(b_d)|/r_d\to 1$ and $k_d:=\partial_{\mathrm{in}}u_d(b_d)$ ($\liminf k_d\ge 1$ by~\eqref{eq:partial-in-ge1}). Integrating Lemma~\ref{lem:multiphase}(c) over $B(b_d/d,t)$ (fixed small $t>0$) gives
\begin{equation}\label{eq:macro-acf}
\avg_{B(b_d/d,t)}\bigl(p_d^2+n_d^2\bigr)\ge \frac{a_d k_d t^2}{4}.
\end{equation}
Because $\overline{U_d}$ is a continuum containing $b_d$ and a pole of $u_d$ at distance $\asymp d$, with $|F_d-A_d|\le 1$, the continuum Markov bound~\eqref{eq:cont-markov} gives $\sup_{U_d}|F_d'|\le Cd$. Thus $\log(Cd)-\log|F_d'|$ is nonnegative superharmonic on $U_d$ with at least the logarithmic poles of $u_d$, so $0\le n_d(z)\le[d^{-1}\log(Cd)-d^{-1}\log|F_d'(dz)|]^+$. By Proposition~\ref{prop:radial-interp}(b) (uniform integrability of $\log|c/R|$), $d^{-1}\log|F_d'(dz)|\to H(z):=\int\log|z-u|\,d\sigma(u)-\int\log|u|\,d\sigma(u)$ in local area $L^2$, so the majorant of $n_d$ converges in $L^2$ to $H^-$. Let $R_d:=\max_c|c|\asymp d$ (Proposition~\ref{prop:lemniscate-scale}). Since $|A_d|=1$, shifting $F_d(dz)$ by $-A_d$ and replacing $r_d$ by a fixed $B_0>2\sup(R_d/d)$ changes $d^{-1}\log^+$ by $O(1/d)$, and rescaling from $R_d$ to $d$ cancels identically in $H$; thus Proposition~\ref{prop:filled-lemniscate} gives $p_d\to H^+$ locally uniformly.

Passing to the $\limsup$ in~\eqref{eq:macro-acf} yields $\avg_{B(0,t)}H^2\ge t^2/4$. Since $\sigma$ is supported on $\T$, $H$ is harmonic near $0$ with $H(0)=0$ and $|\nabla H(0)|=|\int u^{-1}\,d\sigma(u)|$, so $\avg_{B(0,t)}H^2=|\nabla H(0)|^2 t^2/4+O(t^3)$. Letting $t\downarrow 0$ forces $|\int_\T u^{-1}\,d\sigma(u)|\ge 1$, so $\sigma=\delta_{u_0}$ for a single $u_0\in\T$. Every subsequence has a further subsequence on which the empirical laws of $c/d$, with uniformly bounded support (Proposition~\ref{prop:lemniscate-scale}), converge weakly to a point mass on $\T$; hence the empirical variance of $c/d$ tends to~$0$ and the modulus of its centroid tends to~$1$ along the full sequence.

\emph{Step 2: Physical-scale energy saturation ($F_d(z)\to A(1-e^{-z/A})$ on $\C$).} Now define the \emph{unscaled} physical phases $\tilde{p}_d:=\log^+(|F_d-A_d|/r_d)$ and $\tilde{n}_d:=u_d$ on $U_d$ (zero outside), with energies $I_{\tilde{p}_d}(s),I_{\tilde{n}_d}(s)$ on $B(b_d,s)$ and $J_d(s):=I_{\tilde{p}_d}(s)I_{\tilde{n}_d}(s)/s^4$. By Lemma~\ref{lem:multiphase}(c), $J_d(s)\ge(\pi^2/4)a_d^2 k_d^2$. For any fixed $s>0$ and small fixed $t>0$, integrating $(r/2)(m_{\tilde{p}_d}+m_{\tilde{n}_d})'\ge 2r^2\sqrt{J_d(s)}$ from $s$ to $T=td$ and averaging over $B(b_d,T)$ gives
\[
\frac{1}{d^2}\avg_{B(b_d,td)}(\tilde{p}_d^2+\tilde{n}_d^2)\ge \frac{\sqrt{J_d(s)}}{2\pi}\,t^2\Bigl(1-\frac{s^2}{t^2 d^2}\Bigr)^2.
\]
The left-hand side has $\limsup_{d\to\infty}\le\avg_{B(0,t)}H^2=t^2/4+O(t^3)$ (since $H(z)=\log|1-z/u_0|$). Letting $d\to\infty$ and then $t\downarrow 0$ yields $\limsup_{d\to\infty}\sqrt{J_d(s)}\le\pi/2$, hence $J_d(s)\to\pi^2/4$ for every fixed $s>0$.

On a small disc $B(0,s_2)$ inside $\Omega$ where $F\ne A$ and $F'\ne 0$, set $l(z):=\log((F(z)-A)/(-A))$ ($l(0)=0$, $l'(0)=-1/A$) and $p:=(\RePart l)^+$. Let $\theta_d(s)$ denote the angular length of $\{\tilde{p}_d>0\}$ on $\partial B(b_d,s)$, and let $\theta(s)$ denote the angular length of $\{p>0\}$ on $\partial B(0,s)$. On $[s_1,s_2]$ ($s_1>0$), Lemma~\ref{lem:multiphase}(b) gives
\[
0\le\int_{s_1}^{s_2}\Bigl(\frac{s I_{\tilde{p}_d}'(s)}{I_{\tilde{p}_d}(s)}+\frac{2\pi}{2\pi-\theta_d(s)}-4\Bigr)\frac{ds}{s}\le\log\frac{J_d(s_2)}{J_d(s_1)}\to 0.
\]
By analytic convergence $\tilde{p}_d(b_d+\cdot)\to p$ and Fatou's lemma, $s I_p'(s)/I_p(s)+2\pi/(2\pi-\theta(s))=4$ for a.e.\ $s\in[s_1,s_2]$, forcing $\theta(s)=\pi$ and $I_p'(s)=2I_p(s)/s$ a.e. Since $\int_{\partial B_s}p^2/s^2\le\int_{\partial B_s}|\nabla_{\mathrm{tan}}p|^2$ (for $\theta(s)=\pi$) and $I_p(s)=\int_{\partial B_s}p\partial_r p$, we get $\int_{\partial B_s}(\partial_r p-p/s)^2\le I_p'(s)-2I_p(s)/s=0$. Thus $p(sz)/s$ is independent of $s$ and equals $(\RePart(l'(0)z))^+$ on a half-disc. By harmonic continuation, $l(z)=-z/A$ and $F(z)=A(1-e^{-z/A})$ on $\Omega$.

Finally, $E(z):=A(1-e^{-z/A})$ is a covering from $Z:=\C\setminus E^{-1}(\{0,A\})$ onto $\C\setminus\{0,A\}$, and so is $E|_{\Omega\cap Z}$ by Proposition~\ref{prop:tract}. Lifting any path in $Z$ from a point of $\Omega\cap Z$ forces $Z\subset\Omega$; simple connectivity of $\Omega$ fills the discrete lattice $E^{-1}(\{0,A\})$, so $\Omega=\C$. Because every subsequence has a further extraction converging locally uniformly to $A(1-e^{-z/A})$ and the model depends continuously on $A\in\T$, we obtain $F_d(z)-A_d(1-e^{-z/A_d})\to 0$ locally uniformly on $\C$ (with all derivatives by Cauchy's estimates) along the full sequence. Since $E'$ is nowhere zero, Hurwitz's theorem forces every individual critical distance $|c_j|\to\infty$.
\end{proof}

We also show that, in large degree, $d\,D(P)>1$ when the critical points of $P$ do not all coincide and have bounded radial spread; so a sequence with $d\to\infty$, $d\,D\le 1$ and critical points not all coincident, as assumed for contradiction in Section~\ref{sec:large}, would have radial spread tending to infinity and, in first inverse units, $\min_j|c_j|/d\to 0$.

\begin{proposition}[Bounded-spread strictness]\label{prop:bounded-spread}
For every $K\ge 1$ there exists $d_2(K)$ such that the following holds. Let $P$ have degree $d\ge d_2(K)$, with $P(0)=0$, $P'(0)=1$, and critical points $c_j$. If these are not all coincident and $\max|c_j|/\min|c_j|\le K$, then $d\,D(P)>1$.
\end{proposition}

\begin{proof}
Suppose not: take a sequence of noncoincident weak failures ($dD\le 1$) with radial spread $\le K$. By Theorem~\ref{thm:asymp} and Proposition~\ref{prop:lemniscate-scale}, in first inverse units $u_l:=c_l/d$ satisfy $1/(2K)\le|u_l|\le C$ (for large $d$, as $\liminf\max|u_l|\ge 1$) and concentrate at $u_0\in\T$ along an extracted subsequence. Let $\mu_1:=n^{-1}\sum u_l^{-1}\to u_0^{-1}$ and normalize $\alpha_l:=u_l^{-1}/\mu_1$: then $n^{-1}\sum\alpha_l=1$, $|\alpha_l|\le M$, and $0<v:=n^{-1}\sum|\alpha_l-1|^2\to 0$.

Let $\mathcal{G}:=\{l:\RePart\alpha_l\ge 3/4\}$, pick $j\in\mathcal{G}$ maximizing $|\alpha_l|$, and set $e:=|\alpha_j|-1\ge 0$. Every $l\notin\mathcal{G}$ has $\RePart(1-\alpha_l)>1/4$ while every $l\in\mathcal{G}$ has $\RePart(\alpha_l-1)\le e$, so $\#(\mathcal{G}^c)/n\le 4e$. On $\mathcal{G}$, $\sum_{\mathcal{G}}\RePart(\alpha_l-1)\ge 0$ gives $n^{-1}\sum_{\mathcal{G}}|\alpha_l-1|^2\le 2e+e^2$, while $\mathcal{G}^c$ contributes $\le 4e(M+1)^2$. Thus $|\alpha_j|\ge 1+c_M v$ ($c_M>0$).

Put $\beta:=1/\alpha_j$. The normalized secant at $c_j$ is $I=\int_0^1\prod_l(1-t\beta\alpha_l)\,dt$, compared with $J:=\int_0^1(1-t\beta)^n\,dt=\alpha_j[1-(1-\beta)^d]/d$. Interpolate by $w_l(a):=\beta[1+a(\alpha_l-1)]$ ($a\in[0,1]$) and $Q_a(t):=\prod_l(1-tw_l(a))$. Since $\log|1-tw|\le -t\RePart w+t^2|w|^2/2$ and $2\RePart\beta-|\beta|^2(1+v)=(2\RePart\alpha_j-1-v)/|\alpha_j|^2\ge 1/(4M^2)$ for small $v$, we have $|Q_a(t)|\le e^{-cnt}$ on $[0,1]$ (and $\le C_M e^{-cnt}$ after omitting one or two factors). On $[0,1/4]$, subtracting the zero sum $\sum(\alpha_l-1)=0$ (via $1/(1-tw_l(a))-1/(1-t\beta)=at\beta(\alpha_l-1)/[(1-tw_l(a))(1-t\beta)]$) gives
\[
\partial_a Q_a(t)=-\frac{a t^2}{1-t\beta}\sum_l[\beta(\alpha_l-1)]^2\prod_{k\ne l}(1-tw_k(a)),
\]
whose integral over $[0,1/4]\times[0,1]$ is $O_M(v/n^2)$. On $[1/4,1]$, $\partial_a Q_0=0$ and $|\partial_a^2 Q_a(t)|\le C_M n^2 v e^{-cn/4}$ by Cauchy--Schwarz. Hence $d|I-J|=o(v)$. Finally $|1-\beta|^2\le 1-1/(2M^2)$ and $|1-\beta|^2\le (16/9)nv$, so $|1-\beta|^d=o(v)$ (use the first bound if $v\ge n^{-2}$, the second if $v<n^{-2}$), giving $d|I|\ge|\alpha_j|-o(v)\ge 1+c_M v-o(v)>1$, a contradiction.
\end{proof}

\section{Resolution for all sufficiently large degrees}\label{sec:large}

Suppose for contradiction that Theorem~\ref{thm:large} fails: there exists a sequence of polynomials $F_d$ of degrees $d\to\infty$ with noncoincident critical points and $d\,D(F_d)\le 1$ (weak failures). Since $d\,D_{\min}(d)\to 1$ by Theorem~\ref{thm:asymp}, we have $d\,D(F_d)\to 1$. Work in first inverse units ($\rho_d=1$, with first singular targets $A_d\in\T$). By Theorem~\ref{thm:asymp} and Proposition~\ref{prop:bounded-spread}, the least critical distance $r_*:=\min_j|c_j|$ satisfies $r_*\to\infty$ and $r_*/d\to 0$. Fix a small constant $\eta\in(0,1/4)$, call critical copies with $|c|<\eta d$ \emph{inner} (let $k$ be their number), and the remaining $N:=d-1-k$ copies \emph{outer}. By Theorem~\ref{thm:asymp}, $k=o(d)$. Passing to a subsequence on which $A_d\to A$ and the empirical joint law converges to $\delta_{(u_0,A)}$ by Theorem~\ref{thm:asymp}(b), let $\mu_{\mathrm{out}}$ be the mean reciprocal of the outer copies; since $u_l=c_l/d$ on the outer annulus stays bounded and concentrates at $u_0\in\T$ with $k=o(d)$, we have $d\cdot\mu_{\mathrm{out}}\to 1/u_0$ and $|d\cdot\mu_{\mathrm{out}}|\to 1$. (In this section the letters $B$, $E$, $F$, $G$, $H$, $L$, and $Z$ have new meanings.) Rescale by $z=\mu_{\mathrm{out}}\cdot(\text{old coordinate})$ and $G(z):=\mu_{\mathrm{out}}F_d(z/\mu_{\mathrm{out}})$: then $G(0)=0$, $G'(0)=1$, $D$ is unchanged, and $G'=BE$ where
\[
B(z)=\prod_{l=1}^N(1-\alpha_l z),\qquad E(z)=\prod_{i=1}^k(1-\gamma_i z),
\]
with outer reciprocals $\alpha_l$ having mean $1$, $|\alpha_l|\le A_0$, $v:=N^{-1}\sum|\alpha_l-1|^2\to 0$, $v_c:=N^{-1}\sum(\alpha_l-1)^2\to 0$, and inner sites $x_i=1/\gamma_i$ satisfying $|x_i|\le 1/(1+c_0)$ for a fixed constant $c_0>0$ (since $\eta<1/4$). Every critical point $x$ obeys $|G(x)|\le|x|/d$.

\subsection{Divergence of the inner population}

\begin{proposition}[Logarithmically many inner copies]\label{prop:many-inner}
Along the weak-failure sequence above, $k\ge c_\eta\log(2+r_*)$ for all sufficiently large $d$; in particular $k\to\infty$.
\end{proposition}

\begin{proof}
Suppose along a subsequence $k=o(\log(2+r_*))$. Let $r:=\min_i|x_i|$ (so $Nr\sim r_*\to\infty$, $r\to 0$, $k=o(\log(Nr))$) and $T:=\sum_{i=1}^k|\gamma_i|\le k/r=o(N)$.

Put $H(z):=-N^{-1}\log B(z)$ ($H(0)=0$, $H'(0)=1$). Since $|\alpha_l|\le A_0$, fix $a\in(0,1/4)$ so small that $H$ has a univalent inverse $\psi$ on $\{|\zeta|\le 8a\}$ with $|\psi'|\le 2$ and $\psi'(0)=1$. Call $x_i$ \emph{small} if $|x_i|\le a$ (small sites exist for all large $d$), set $\zeta_i:=H(x_i)$ ($|\zeta_i|\le 2a$), and put $W_2:=\sum_{\text{small}}|\gamma_i|^2$. For each small $x_i$, integrate $G'dz=e^{-N\zeta}E(\psi(\zeta))\psi'(\zeta)\,d\zeta$ from $0$ to $4a$, across to $4a+\zeta_i$, and back to $\zeta_i$. On $[0,4a]$, $N\int_0^{4a}\to 1$ by dominated convergence ($T/N\to 0$). On the connecting segment $\RePart\zeta\ge 2a$, $|E(\psi(\zeta))|\le (1+C_a/r)^k=e^{o(N)}$, so the contribution is $o(1/N)$. On the return segment $\zeta_i+t$ ($0\le t\le 4a$), factor out $B(x_i)=e^{-N\zeta_i}$: the $i$-th factor of $E$ is $\le 2t/|x_i|$, while every other factor is $\le(1+|x_i|/|x_l|)e^{2t/|x_l|}$; integrating $Nt e^{-Nt+2Tt}$ gives $O(1/N)$. Since $N|G(x_i)|\le a$, we obtain
\[
|B(x_i)|\ge \frac{c N|x_i|}{\prod_{l\ne i}(1+|x_i|/|x_l|)}.
\]
Comparing with $\log|B(x_i)|\le N|x_i|^2[(1+v)/2-\RePart\gamma_i]$, multiplying by $|\gamma_i|^2$, and summing over small $i$ (bounding the denominator sum by $kW_2$: for small $l\ne i$, $\log(1+|x_i|/|x_l|)\le |x_i|/|x_l|$ and Cauchy--Schwarz contribute $\sum_{\mathrm{small}\,i,l}|\gamma_i||\gamma_l|\le k_{\mathrm{small}}W_2$; for nonsmall $l$, $|x_i|/|x_l|<1$ and $\log 2<1$ contribute $\le k_{\mathrm{nonsmall}}W_2$, with $k_{\mathrm{small}}+k_{\mathrm{nonsmall}}=k$) yields
\[
\sum_{\text{small}}\Bigl(\frac{1+v}{2}-\RePart\gamma_i\Bigr)\ge\frac{W_2}{N}\bigl(\log(cNr)-k\bigr).
\]
For any nonsmall inner site ($a\le|x_j|\le 1/(1+c_0)$), if $\RePart\gamma_j\ge 3/4$ then along $z=tx_j$ we have $|B(tx_j)|\le e^{-c_a Nt}$ and $|E(tx_j)|\le e^{Tt}$, giving $NG(x_j)=1+o(1)$, contradicting $N|G(x_j)|\le 1/(1+c_0)$. Thus every nonsmall inner copy has $\RePart\gamma_j<3/4$, and for small $v$,
\begin{equation}\label{eq:inner-real-gain}
k-\RePart\sum_{i=1}^k\gamma_i\ge\frac{k}{4}+\frac{W_2}{N}\bigl(\log(cNr)-k\bigr).
\end{equation}

Now pick an outer copy with $\RePart\alpha_j\ge 1$ and put $\beta:=1/\alpha_j$ ($|\beta|\le 1$, $|1-\beta|\le\kappa<1$). By the same interpolation as in Proposition~\ref{prop:bounded-spread} (the factor $|E(t\beta)|\le e^{Tt}$ absorbs at most half the decay $e^{-cNt}$), the secant $I=\int_0^1 B(t\beta)E(t\beta)\,dt$ agrees with $\int_0^1(1-t\beta)^N E(t\beta)\,dt$ up to $O(v/(Nd))$. Substituting $z=t\beta$, completing the segment from $\beta$ to $1$ at cost $O(e^{-c'N})$, and expanding $E(z)=\sum_{s=0}^k (-1)^s e_s(\gamma)z^s$ against the Beta integrals $\int_0^1(1-z)^N z^s\,dz=s!/(N+1)\cdots(N+s+1)$ (with $s!|e_s(\gamma)|\le T^s$ and $T>k$) gives
\[
d|I|\ge|\alpha_j|\Bigl(1+\frac{k-\RePart\sum\gamma_i}{N}-\frac{C T^2}{N^2}\Bigr)-O\Bigl(\frac{v}{N}\Bigr)-O(e^{-c'N}).
\]
Since $T^2\le k(W_2+k/a^2)$ and $k=o(\log(Nr))$, the term $(W_2/N^2)\log(cNr)$ from~\eqref{eq:inner-real-gain} dominates $CkW_2/N^2$, and $k/(4N)$ absorbs $O(k^2/(a^2 N^2))+O(v/N)+O(e^{-c'N})$ (as $k\ge 1$, $v\to 0$). Hence $d|I|>1$, contradicting weak failure.
\end{proof}

\subsection{Outer coordinate, estimates for \texorpdfstring{$F$}{F}, and the positive-phase barrier}

Fix an outer critical point $\beta=1/\alpha_j$ with $\RePart\alpha_j\ge 1$ (so $|\beta|\le 1$ and $|G(\beta)|\le 1/d$; moreover $G(\beta)\ne 0$ for large $d$, by the comparison with $G(\beta')$ and the concentration at $A$ used below, which need neither $Z$ nor $F$). Define
\[
Z:=\frac{1}{G(\beta)},\qquad F(z):=1-Z\,G(z)=Z\int_z^\beta B(\zeta)E(\zeta)\,d\zeta.
\]
Then $F(0)=1$, $F(\beta)=0$, $F'=-ZBE$, and $|Z|\ge d=N+k+1$.

\emph{Counting and $|Z|\sim N$.} Set $L:=\log(2+N/k)$. By Proposition~\ref{prop:radial-interp}(a), $n(r):=\#\{i:N|x_i|\le r\}\le\min(k,C\sqrt{Nr})$ (equivalently the $j$-th smallest $N|x_i|$ is $\ge cj^2/N$). Therefore $\Lambda(\rho):=\sum_{i=1}^k\log(1+\rho/(N|x_i|))\le Ck+k\log(1+\rho N/k^2)$ for all $\rho>0$; in particular $\Lambda(CN)=o(N)$. Fix a large constant $C_1$ (chosen in order below) and set $\rho_{\mathrm{in}}:=C_1 k L=o(N)$. For all $\rho\ge\rho_{\mathrm{in}}$,
\[
\frac{\Lambda(C\rho+4k)+Ck}{\rho}\le\varepsilon_1,
\]
where $\varepsilon_1=O((1+\log C_1)/C_1)\to 0$ as $C_1\to\infty$. The convex quadratic majorant $m(z):=-N\RePart z+N(1+v)|z|^2/2$ satisfies $\log|B|\le m$ and $m(\beta')\le -c_3 N$ for every outer $\beta'=1/\alpha$ with $\RePart\alpha\ge 3/4$; since $|E|\le e^{\Lambda(N|z|)}=e^{o(N)}$ on $|z|\le C$, $G(\beta)$ and $G(\beta')$ differ by $O(e^{-c_3 N/2})$, and concentration at $A$ (Theorem~\ref{thm:asymp}) gives $|Z|/N\to 1$. At every inner site $x_i$, $|F(x_i)-1|=|Z G(x_i)|\le(1+o(1))|x_i|$, so $|F(x_i)|\ge c_4>0$.

\emph{The $s$-coordinate.} Set $b:=-\log B$, $\nu:=b'$, and $\sigma:=b+\log(\nu/N)$. Then $\sigma(0)=0$, $\sigma'(0)=N+1+v_c$, $\sigma''(0)=N(1+v_c)+O(1)$, $\sigma'''=O(N)$, and $B=e^{-\sigma}\nu/N$. Fix $h_0\le 1/(16A_0^2)$ with $h_0\ll c_3$ so that $\sigma$ is univalent with $N/2\le|\sigma'|\le 2N$ on $\{|z|\le 4h_0\}$ and its image contains $\{|s|<2h_0 N\}$. Write $s=\sigma(z)$, $z(s):=\sigma^{-1}(s)$, $\Omega_0:=\{|s|<R_0\}$ with $R_0:=h_0 N/100$, $s_i:=\sigma(x_i)$ whenever $x_i\in z(\{|s|\le 2R_0\})$, and $D_i(s):=N|z(s)-x_i|$. On $\{|s|<2h_0 N\}$, we abbreviate $F(s):=F(z(s))$ and $E(s):=E(z(s))$, and set
\[
g:=-\log|F|,\qquad \mathcal{L}:=\log|F|+\RePart s\quad(\text{subharmonic on }\Omega_0).
\]
In $\Omega_0$ the only critical points of $F$ are inner sites $s_i=\sigma(x_i)$, where $|F(s_i)-1|\le 1.1|x_i|$ and $g(s_i)\le 2|x_i|\le 4|s_i|/N<1$. We now find the limit of $F$ near~$0$. Since $d\,D_{\min}(d)\to 1$ and $d\,D(F_d)\le 1$, we have $d\,D(F_d)\to 1$, so Theorem~\ref{thm:asymp} applies to $F_d$. Since $v\to 0$, and by Theorem~\ref{thm:asymp}(b), all but $o(d)$ outer critical copies $c$ of $F_d$ have $\mu_{\mathrm{out}}c$ near~$1$ and $F_d(c)$ near~$A$; so we may choose one, $c'=c'_d$, with $\mu_{\mathrm{out}}c'\to 1$ and $F_d(c')\to A$. Then $G(\beta)=G(\mu_{\mathrm{out}}c')+O(e^{-c_3 N/2})=\mu_{\mathrm{out}}(A+o(1))$, whence $Z\mu_{\mathrm{out}}=(1+o(1))/A$. As $F(z)=1-Z\mu_{\mathrm{out}}F_d(z/\mu_{\mathrm{out}})$, Theorem~\ref{thm:asymp}(a) gives $F(z)=\exp(-(1+o(1))Zz)+o(1)$ for $z=O(1/N)$. For bounded $s$ we have $z(s)=s/\sigma'(0)+O(|s|^2/N^2)$, so $F=e^{-\lambda_0 s}+o(1)$, where $\lambda_0:=Z/\sigma'(0)$ has $|\lambda_0|\to 1$. Hence the branch $w:=-\log F$ with $w(0)=0$ satisfies $w=\lambda_0 s+o(1)$ and $dw/ds=\lambda_0+o(1)$ on $\{|s|\le S'\}$ for some $S'\to\infty$ with $S'\le\rho_{\mathrm{in}}$ and no critical sites in $\{|s|\le S'\}$.

\begin{lemma}[Estimates for $F$ and $\mathcal{L}$ in the $s$-plane]\label{lem:F-estimates}
For all sufficiently large $d$:
\begin{enumerate}
\item[(a)] For $|s|\le 2R_0$,
\[
F(s)=\frac{Z}{N}e^{-s}\int_0^{h_0 N}e^{-t}E(s+t)\bigl(1+O(1/N)\bigr)\,dt+O(e^{-h_0 N/3}),
\]
and $\mathcal{L}(s)\le\log|Z/N|+\log|E(s)|+\sum_i\log(1+4k/D_i(s))+C\le\Lambda(2|s|+4k)+Ck+C$. Consequently $\mathcal{L}\le\varepsilon_1\rho$ on $\{|s|\le 32\rho\}$ for $\rho_{\mathrm{in}}/2\le\rho\le R_0/32$ (absorbing a factor of $2$ in $C_1$), and every inner site $x_i\in z(\{\rho_{\mathrm{in}}/8\le|s|\le 2R_0\})$ satisfies $\RePart s_i\le 8\varepsilon_1|s_i|$.
\item[(b)] Fix $\delta_1\ge 64\varepsilon_1$. On $\{\RePart s\ge\delta_1|s|,\ \rho_{\mathrm{in}}\le|s|\le R_0\}$, every $D_i(s)\ge c\delta_1\max(|s|,N|x_i|)$, $\sum_i 1/D_i\le Ck/(\delta_1|s|)$, $F=(Z/N)e^{-s}E(s)(1+O(k/(\delta_1|s|))+O(1/N))$, $|\mathcal{L}|\le C(\delta_1)\varepsilon_1|s|$, and for $\RePart s\ge 2\delta_1|s|$, $dw/ds=1+O(k/(\delta_1^2|s|))$ for any branch $w=-\log F$.
\item[(c)] Let $R_1:=\varrho_1 N$ with $\varrho_1$ small ($2^{14}R_1\le R_0$), and $\Lambda_0:=\Lambda(R_1)\le CkL$. Write $\mathcal{L}_\Psi:=\mathcal{L}-\log|Z/N|-\log|E|$. Then the area averages over $\{|s|\le 2R_1\}$ of $|\mathcal{L}-\Lambda_0|^2$, $|\log|E|-\Lambda_0|^2$, and $\mathcal{L}_\Psi^2$ are all $\le Ck^2$, with $C$ independent of $\varrho_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In $F(s)=Z\int_{z(s)}^\beta BE\,dz$, integrate horizontally from $s$ to $s+h_0 N$ using $BE\,dz=N^{-1}e^{-s'}E(\nu/\sigma')\,ds'$ and $\nu/\sigma'=1+O(1/N)$, then along the straight segment to $h_0 N$ inside $\RePart s'\ge 0.98h_0 N$, and finally along the segment from $z(h_0 N)$ to $\beta$, where $m\le -h_0 N/2$ and $|E|=e^{o(N)}$. On $[0,h_0 N]$, $|E(s+t)/E(s)|\le\prod_i(1+2t/D_i)$; splitting $e^{-t}=e^{-t/2}\prod_i e^{-t/(2k)}$ and using $\sup_t e^{-t/(2k)}(1+2t/D_i)\le 1+4k/D_i$ gives the bound for $\mathcal{L}$ (for the $O(e^{-h_0 N/3})$ term, $1/|E|\le\prod_i(1+4k/D_i)(1+N|x_i|/k)$ and $k\log(1+N/k)=o(N)$). Using $D_i\le 2|s|+N|x_i|$ yields $\mathcal{L}\le\Lambda(2|s|+4k)+Ck+C$, whence $\mathcal{L}\le\varepsilon_1\rho$ on $|s|\le 32\rho$; at an inner site $|F(s_i)|\ge c_4$ then forces $\RePart s_i\le 8\varepsilon_1|s_i|$ (applying the $\Lambda$-bound directly at $|s_i|$ when $|s_i|>R_0$).

(b) In the cone $\RePart s\ge\delta_1|s|$, every inner site $x_i$ satisfies either $x_i\in z(\{|s'|\le|s|/8\})$, or $x_i\in z(\{\rho_{\mathrm{in}}/8\le|s'|\le 2R_0\})$ (where $\RePart s_i\le 8\varepsilon_1|s_i|\le\frac18\delta_1|s_i|$), or $x_i\notin z(\{|s'|\le 2R_0\})$, giving $D_i(s)\ge c\delta_1\max(|s|,N|x_i|)$. Thus $|E(s+t)/E(s)-1|=O(t\sum 1/D_i)$ when $t\sum 1/D_i\le 1$, while for $t\sum 1/D_i>1$ we have $|E(s+t)/E(s)|\le\exp(2t\sum 1/D_i)\le e^{t/2}$ (since $\sum 1/D_i\le C/(\delta_1 C_1 L)\le 1/4$), yielding the asymptotics for $F$, $\mathcal{L}$, and $w'=-F'/F$.

(c) On $\{|s|\le 2^{10}R_1\}$, $\mathcal{L}\le\Lambda_0+Ck$ by~(a), while at $p=R_1$ we have $\mathcal{L}(p)\ge\Lambda_0-Ck$ by~(b) (and similarly for $\log|E|$). Rescaling by $s=R_1\zeta$, the function $\tilde{v}_0(\zeta):=\Lambda_0+Ck-\mathcal{L}(R_1\zeta)$ is nonnegative and superharmonic on $\{|\zeta|\le 2^{10}\}$ and satisfies $\tilde{v}_0(1)\le Ck$. Writing its Riesz decomposition on $B(0,8)$ as $\tilde{v}_0(\zeta)=h(\zeta)+\int_{|\xi|<8}G_{B(0,8)}(\zeta,\xi)\,d\mu_0(\xi)$ with $h\ge 0$ harmonic on $B(0,8)$ and $\mu_0\ge 0$, splitting the integral into $|\xi|\le 4$ and $4<|\xi|<8$ yields a nonnegative harmonic function $\tilde{h}(\zeta):=h(\zeta)+\int_{4<|\xi|<8}G_{B(0,8)}(\zeta,\xi)\,d\mu_0(\xi)$ on $B(0,4)$ with $\tilde{h}(1)\le\tilde{v}_0(1)\le Ck$, while $G_{B(0,8)}(1,\xi)\ge\log(3/2)$ for $|\xi|\le 4$ gives $\mu_0(\{|\xi|\le 4\})\le Ck$; Harnack's inequality bounds $\tilde{h}\le Ck$ on $\{|\zeta|\le 2\}$, and since $0\le G_{B(0,8)}(\zeta,\xi)\le\log(9/|\zeta-\xi|)$ for $|\zeta|\le 2$ and $|\xi|\le 4$, Minkowski's integral inequality bounds the area $L^2$-norm of $\tilde{v}_0$ on $\{|\zeta|\le 2\}$ by $Ck$, with $C$ independent of $\varrho_1$. The same holds for $\log|E|$, and Minkowski's inequality bounds $\mathcal{L}_\Psi$.
\end{proof}

Fix $\delta:=1/100$, and take $C_1$ so large that $\varepsilon_1$ and the errors in Lemma~\ref{lem:F-estimates}(b) (with $\delta_1=\delta/4$) are $\le 10^{-4}\delta$ for $|s|\ge\rho_{\mathrm{in}}$. Define the right sector and the positive-phase basin (Figure~\ref{fig:acf-splane}):
\begin{align*}
\Sigma&:=\{\rho_{\mathrm{in}}<|s|<R_0,\ |\arg s|<\pi/2-\delta\},\\
\mathfrak{B}&:=\{s\in\Omega_0: g(s)>0,\ \text{the ascending }\nabla g\text{-trajectory reaches }\Sigma\text{ in }\Omega_0\}.
\end{align*}
On $\Sigma$, $g>0$ and $dw/ds=1+O(\delta/100)$ (so $\nabla g$ is close to $(1,0)$), so ascending trajectories ($\ImPart w$ constant) move rightward and exit $\Sigma$ only through $|s|=R_0$. Clearly $\mathfrak{B}$ is open, contains no zero of $F$, and $\{g>0\}\setminus\mathfrak{B}$ is invariant under ascending trajectories in $\Omega_0$.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[scale=1.0,font=\small]
\draw[dashed,gray] (0,0) circle (3.2);
\node[gray,anchor=west] at (36:3.32) {\footnotesize $|s|=R_0$};

\fill[sectorBg] (66:0.7) arc (66:-66:0.7) -- (-66:3.2) arc (-66:66:3.2) -- cycle;
\draw[phasePos,thick] (66:0.7) -- (66:3.2) (-66:0.7) -- (-66:3.2);
\node[phasePos,font=\bfseries] at (48:2.03) {$\Sigma$};

\draw[thin,black!50] (0,0) circle (0.95);
\draw[thin,black!50] (0,0) circle (2.35);
\draw[dotted,thick,black!70] (0,0) circle (2.75);
\node[black!60,fill=white,inner sep=1pt] at (-78:0.95) {\tiny $\rho$};
\node[black!60,fill=white,inner sep=1.2pt] at (135:2.35) {\tiny $8\rho$};
\node[black!75,anchor=north] (acfR) at (0,-3.42) {\footnotesize $|s|=R\in[R_1/2,R_1]$};
\draw[black!70,-{Stealth[length=1.6mm]},thin] (acfR.north) -- (0,-2.77);

\draw[line width=1.6pt,holdsK!85!black] (66:1.72) to[out=160,in=20] (108:1.82);
\draw[line width=1.6pt,holdsK!85!black] (-66:1.72) to[out=-160,in=-20] (-108:1.82);
\draw[line width=1.5pt,phaseNeg] (108:1.82) -- (108:2.12) arc (108:252:2.12) -- (-108:1.82);
\draw[line width=1.5pt,phasePos] (66:1.72) arc (66:-66:1.72);
\node[holdsK!75!black] at (86:2.05) {\footnotesize $\ell_+$};
\node[holdsK!75!black] at (-86:2.05) {\footnotesize $\ell_-$};

\node[phaseNeg,anchor=east] (gneg) at (-3.35,0.75) {\footnotesize $g<0$ here on $\mathcal{Q}$};
\draw[phaseNeg,-{Stealth[length=1.8mm]},thin] (gneg.east) -- (165:2.14);

\draw[line width=1.2pt,black] (0,-0.62) -- (0,0.62);
\fill (0,0) circle (2pt) node[below left] {\footnotesize $0$};
\node[phasePos] at (0.44,0.18) {\footnotesize $u_1,\mathfrak{B}$};
\node[phaseNeg] at (-0.44,0.18) {\footnotesize $u_2$};

\foreach \ang/\rad in {130/1.35, 165/1.55, 215/1.25, 240/1.68} {
  \fill[failsK] (\ang:\rad) circle (2pt);
  \draw[failsK,thin] (\ang:\rad) circle (0.14);
}
\node[failsK,anchor=east,align=right] (sites) at (-3.35,-1.25) {\footnotesize inner sites $s_i$\\[-1pt]\footnotesize (shielded by $V$)};
\draw[failsK,-{Stealth[length=1.8mm]},thin] (sites.east) -- (215:1.42);

\foreach \yy in {-0.9, -0.3, 0.3, 0.9} {
  \draw[-{Stealth[length=1.6mm]},phasePos!80] (1.3,\yy) -- (1.85,\yy);
}
\end{tikzpicture}
\caption{Two-phase ACF geometry in the $s$-plane (Section~\ref{sec:large}). The closed blocking curve $\mathcal{Q}$ winds around~$0$ using an arc in $\Sigma\subset\mathfrak{B}$, two trajectories $\ell_\pm$, and arcs where $g<0$, confining every component of $\{g>0\}\setminus\mathfrak{B}$. The thick segment through~$0$ stands for the interface $g=0$ near~$0$; its direction is schematic (only $|\lambda_0|\to 1$ is used). Here $u_1=(g-V)_+$ lives in $\mathfrak{B}$, where $g>0$, and $u_2=\log^+|F|$ is positive where $g<0$. Inner critical sites $s_i$ with $|s_i|\ge\rho_{\mathrm{in}}/8$ lie near or left of the imaginary axis ($\RePart s_i\le 8\varepsilon_1|s_i|$) and are cut off from $u_1$ by the positive harmonic barrier $V$. The picture is schematic and not to scale.}
\label{fig:acf-splane}
\end{figure}

\begin{lemma}[Blocking curve]\label{lem:blocking}
For every $\rho\in[2\rho_{\mathrm{in}},R_0/64]$, the open annulus $\mathcal{A}=\{\rho<|s|<8\rho\}$ contains a closed curve $\mathcal{Q}$ winding once around $0$, composed of an arc in $\Sigma$, two trajectories $\ell_\pm$ ($\ImPart w$ constant) starting on $\arg s=\pm(\pi/2-\delta)$ at radii in $(3\rho,5\rho)$ and ending on $\arg s=\pm(\pi/2+\delta_\pm)$ with $\delta_\pm\in(\delta,2\delta)$, and curves on which $g<0$. Consequently, no connected set $K\subset\{g>0\}\setminus\mathfrak{B}$ meets both $\{|s|=\rho\}$ and $\{|s|=8\rho\}$.
\end{lemma}

\begin{proof}
(i) The nonnegative superharmonic function $v_0:=\varepsilon_1\rho-\mathcal{L}$ on $\{|s|\le 32\rho\}$ satisfies $v_0(4\rho)\le C\varepsilon_1\rho$ by Lemma~\ref{lem:F-estimates}(b). By the Riesz decomposition on $B(0,32\rho)$, on $\{|s|\le 16\rho\}$ the function $v_0$ decomposes as a logarithmic potential of $\le C\varepsilon_1\rho$ zeros plus a harmonic function $\le C\varepsilon_1\rho$. By Cartan's lemma~\cite[Lecture~11]{Levin1996}, outside discs of total radius $\le\delta\rho/100$, the potential is $\le C\varepsilon_1\rho\log(C/\delta)$, so $\mathcal{L}\ge -\frac12\rho\sin\delta$ on $\mathcal{A}$ outside these discs (for $\varepsilon_1\ll\delta$). The discs meeting $\mathcal{A}$ cast angular shadows from $0$ of total size $<\delta$. Whenever $g\ge 0$ and $|\arg s|\ge\pi/2+\delta$ in $\mathcal{A}$, we have $\mathcal{L}=\RePart s-g\le -\rho\sin\delta$, so every such point lies inside the discs. Pick $r\in(\rho,8\rho)$ and $\delta_\pm\in(\delta,2\delta)$ so that $\{|s|=r\}$ and the ray segments of $\arg s=\pm(\pi/2+\delta_\pm)$ inside $\mathcal{A}$ avoid all discs meeting $\mathcal{A}$ (hence carry $g<0$ on $|\arg s|\ge\pi/2+\delta$).

(ii) Put $\mathbb{A}:=\{\rho<|s|<8\rho,\ \pi/2-\delta<\arg s<\pi/2+\delta_+\}$. From $te^{i(\pi/2-\delta)}$ ($t\in(3\rho,5\rho)$), follow the \emph{descending} trajectory of $g$: since $dw/ds=1+O(\delta/100)$ (so $\nabla g$ is close to $(1,0)$), it enters $\mathbb{A}$ transversely and cannot re-cross its starting ray. Along the starting segment, $y=\ImPart w$ has $dy/dt\ge 0.9$, filling an interval of length $\ge 1.8\rho$; distinct $y$ give disjoint trajectories, and only finitely many hit critical points. On $\mathbb{A}$, $g\ge -(8\rho\sin 2\delta+\varepsilon_1\rho)$ by Lemma~\ref{lem:F-estimates}(a), while at the start $g\le 5.1\delta\rho$, so $g$ drops by $\Delta g\le 23\delta\rho$. If no trajectory exited through $\arg s=\pi/2+\delta_+$, each would travel length $L_y\ge 2\rho$ inside $\mathbb{A}$; by Cauchy--Schwarz $L_y^2\le\Delta g\int dg/|\nabla g|^2$, so the swept area would be $\int dy\int dg/|\nabla g|^2\ge 1.8\rho\cdot 4\rho^2/(23\delta\rho)\ge 31\rho^2$, exceeding $\operatorname{Area}(\mathbb{A})\le 96\delta\rho^2<\rho^2$. Thus some trajectory $\ell_+$ exits through $\arg s=\pi/2+\delta_+$, and symmetrically $\ell_-$ exits below.

(iii) Connect $\ell_+$, the upper ray to $|s|=r$, the arc $\{|s|=r,\ \arg s\in[\pi/2+\delta_+,\,2\pi-(\pi/2+\delta_-)]\}$, the lower ray, $\ell_-$, and an arc in $\Sigma\cap\{3\rho\le|s|\le 5\rho\}$ to form $\mathcal{Q}$. Any $K\subset\{g>0\}\setminus\mathfrak{B}$ misses $\Sigma\subset\mathfrak{B}$, misses the arcs with $g<0$, and misses $\{g>0\}\cap\ell_\pm\subset\mathfrak{B}$ (points there ascend along $\ell_\pm$ into $\Sigma$).
\end{proof}

\begin{lemma}[Univalent logarithm on $\mathfrak{B}$]\label{lem:mark-B}
Set $S:=S'/4$. Every point with $w=x+iy$ in the local chart at $0$ satisfying $0<x\le 2$ and $|y|\le S$ lies in $\mathfrak{B}$. Extending $w=-\log F$ from $0$ into $\Sigma$ along the ascending trajectory of the point with $w=2$ in the local chart at~$0$, continuing on simply connected $\Sigma$, and pulling back along trajectories defines a univalent holomorphic map on $\mathfrak{B}$ with $\RePart w=g>0$.
\end{lemma}

\begin{proof}
Let $c(y)$ be the point with $w=2+iy$ ($|y|\le S$). Its ascending trajectory cannot hit a critical point (since $g<1$ at all inner sites in $\Omega_0$) and cannot exit $\Omega_0$ outside $\Sigma$ (by Lemma~\ref{lem:blocking} at $\rho=2\rho_{\mathrm{in}}$). Hence it either enters $\Sigma$ or terminates at a zero of $F$ in $\Omega_0$. Both alternatives are open in $y$ (with the terminal zero fixed). If the second held, all $|y|\le S$ would reach the same zero $q\in\Omega_0$. Every zero of $F$ in $\Omega_0$ is simple (as $|F|\ge c_4$ at all critical sites), so $F$ is injective near $q$. Taking $y=0$ and $y=2\pi$ (for $S>2\pi$), $c(0)$ and $c(2\pi)$ have the same $F$-value and ascend to $q$ along the same target ray; continuing back along this ray (which meets no critical point with $g\ge 2$) forces $c(0)=c(2\pi)$, contradicting injectivity of the local $w$-chart. Thus every $c(y)$ enters $\Sigma$, so $\{0<x\le 2,\ |y|\le S\}\subset\mathfrak{B}$.

For univalence on $\mathfrak{B}$: every trajectory in $\Sigma$ exits through the outer arc $|s|=R_0$, where $\partial_\vartheta\ImPart w=R_0\RePart(e^{i\vartheta}w')\ge R_0(\sin\delta-O(\delta/100))>0$. Thus each value of $\ImPart w$ corresponds to at most one exit point and hence one trajectory; since $\RePart w=g$ increases strictly along trajectories, $w$ is injective on $\mathfrak{B}$. Moreover, the trajectory of $c(0)$ crosses $\mathcal{Q}$ ($\rho=2\rho_{\mathrm{in}}$) inside $\Sigma$ or on $\ell_\pm$, so it enters $\Sigma$ at radius $\le 32\rho_{\mathrm{in}}$.
\end{proof}

\begin{lemma}[Boundary of $\mathfrak{B}$ and harmonic barrier]\label{lem:barrier}
Fix $R\in[R_1/2,R_1]$ and a large constant $K_2$.
\begin{enumerate}
\item[(a)] For every $s_0\in\partial\mathfrak{B}$ with $g(s_0)>0$ and $|s_0|\le R$, the ascending trajectory of $s_0$ ends at an inner site $s_i=\sigma(x_i)\in\Omega_0$; the boundary limit $w(s_0)$ exists from each side of $\partial\mathfrak{B}$ and satisfies $|w(s_0)-2\pi im|\le 1.5|x_i|$ for an integer $m$ with $|m|\ge S/20$. If $|s_0|\le K_2\rho_{\mathrm{in}}$ then $|x_i|\le CK_2\rho_{\mathrm{in}}/N$; if $|s_0|\ge K_2\rho_{\mathrm{in}}$ then $|x_i|\le C|m|/N$.
\item[(b)] Let $\mathcal{M}$ be the finite set of integers $m$ arising in~(a), put $\rho_m:=1.5\max|x_i|$ over sites with label $m$, and define the positive harmonic barrier
\[
V:=\sum_{m\in\mathcal{M}}\rho_m^2\,\RePart\frac{1}{w-2\pi i m}\qquad\text{on }\mathfrak{B}.
\]
Set $u_1:=(g-V)_+$ on $\mathfrak{B}\cap\{|s|\le R\}$ (and $0$ elsewhere) and $u_2:=\log^+|F|$. Then $u_1,u_2$ satisfy Lemma~\ref{lem:multiphase}(c) on $\{|s|\le R\}$, $u_1\le g_+$, and
\[
|\nabla h_1(0)|\,|\nabla h_2(0)|=(1-\eta_V)\,\frac{|Z|^2}{|N+1+v_c|^2},\qquad \eta_V:=\sum_{m\in\mathcal{M}}\frac{\rho_m^2}{(2\pi m)^2}=o\Bigl(\frac{k}{N}\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The ascending trajectory from $s_0$ cannot reach $\Sigma$ or a zero of $F$ (both basins are open) and cannot exit $\Omega_0$ (Lemma~\ref{lem:blocking}), so it ends at an inner critical point $s_i=\sigma(x_i)\in\Omega_0$ with $g(s_0)<g(s_i)$. Along it $\ImPart w$ is constant, and $w_i:=w(s_i)$ satisfies $e^{-w_i}=F(s_i)$ with $|F(s_i)-1|\le 1.1|x_i|$ and $|x_i|\le 2R_0/N=h_0/50\ll 1$, whence $|w_i-2\pi im|\le 1.5|x_i|$ for some $m\in\Z$; moving back along the real decrease of $g$ from $g(s_i)$ to $g(s_0)>0$ keeps $|w(s_0)-2\pi im|\le 1.5|x_i|$. Since $0<\RePart w(s_0)<g(s_i)<1$, Lemma~\ref{lem:mark-B} and univalence of $w$ force $|\ImPart w(s_0)|\ge S$, so $|m|\ge S/20$. By Lemma~\ref{lem:blocking} at $\rho=\max(|s_0|,2\rho_{\mathrm{in}})$, the trajectory stays inside $|s|\le 16\max(|s_0|,\rho_{\mathrm{in}})$, bounding $|x_i|\le 2|s_i|/N$. Now let $\rho_0:=|s_0|\ge K_2\rho_{\mathrm{in}}$ and put $\rho:=\rho_0/16$, where $K_2\ge 1024$, so that $32\rho_{\mathrm{in}}\le\rho/2$ and $\rho\le R_0/64$ (since $\rho_0\le R\le R_1$). Let $\mathcal{Q}$ be the curve of Lemma~\ref{lem:blocking} for this $\rho$. It lies in $\{\rho<|s|<8\rho\}$, so $s_0$ and all points near $s_0$ lie in the unbounded component of $\C\setminus\mathcal{Q}$. The disc $\{|s|\le\rho\}$, together with the points having $|\arg s|\le\pi/2-\delta$ and $|s|<3\rho$, is a connected set that contains~$0$ and misses $\mathcal{Q}$; it lies in the component of $\C\setminus\mathcal{Q}$ containing~$0$. Each point of $\overline{\Sigma}\cap\Omega_0$ lies in $\mathfrak{B}$, since its ascending trajectory runs into $\Sigma$. As $s_0\notin\mathfrak{B}$ (a boundary point of an open set), $s_0$ and all points near it lie outside $\overline{\Sigma}$.

Take $s\in\mathfrak{B}$ near $s_0$ and follow its ascending trajectory until it first reaches $\overline{\Sigma}$, at a point $e$. Before that it cannot meet the arc of $\mathcal{Q}$ in $\Sigma$, and it cannot meet the arcs of $\mathcal{Q}$ on which $g<0$, because $g$ increases along it from $g(s)>0$. If it meets $\ell_+$ or $\ell_-$, then it runs along the same trajectory and ascends to the starting point of $\ell_\pm$, so $e$ is that point and $3\rho<|e|<5\rho$. Otherwise it stays in the unbounded component until it reaches $e$, so $|e|\ge 3\rho$. As the trajectory stays in $\Omega_0$, in both cases $e$ lies on an edge $\arg e=\pm(\pi/2-\delta)$ of $\Sigma$ and $|e|\ge 3\rho$.

Let $e_0$ be the point where the trajectory of $c(0)$ enters $\Sigma$; then $|e_0|\le 32\rho_{\mathrm{in}}\le\rho/2$ and $\ImPart w(e_0)=0$ (proof of Lemma~\ref{lem:mark-B}). Join $e_0$ to $e$ in $\overline{\Sigma}$ by a radial segment followed by a circular arc. This path has length at most $(1+\pi)|e|$, and $dw/ds=1+O(\delta/100)$ on it. Hence $|\ImPart w(e)|\ge|\ImPart e|-|e_0|-|e|/100\ge |e|\cos\delta-\rho/2-|e|/100\ge 2\rho$. Since $\ImPart w$ is constant on trajectories, $|\ImPart w(s)|\ge 2\rho$, and hence $|\ImPart w(s_0)|\ge 2\rho=\rho_0/8$. As $|w(s_0)-2\pi i m|\le 1.5|x_i|$ with $|x_i|\ll 1$, this gives $|m|\ge c\rho_0$. Together with $|x_i|\le 2|s_i|/N\le 32\rho_0/N$, it follows that $|x_i|\le C|m|/N$.

(b) At $s_0\in\partial\mathfrak{B}$ with $g(s_0)>0$, $|w-2\pi im|\le\rho_m$ gives $\rho_m^2\RePart(1/(w-2\pi im))=\rho_m^2 g/|w-2\pi im|^2\ge g$, so $g-V\le 0$. At $g(s_0)=0$, $u_1\le g\to 0$. Hence $u_1$ is continuous, subharmonic, and locally Lipschitz on $\{|s|\le R\}$ (for each fixed polynomial, $\nabla u_1$ is bounded on $\{u_1>0\}$ since $|w-2\pi im|>\rho_m$ there and zeros of $F$ stay off $\mathfrak{B}$). Near $0$, $\mathfrak{B}=\{g>0\}$ and $g-V=\RePart w\cdot(1-\sum\rho_m^2/|w-2\pi im|^2)$, giving $h_1=\RePart(w-\sum\rho_m^2/(w-2\pi im))$, $h_2=-g$, and $|\nabla h_1(0)|=(1-\eta_V)|\nabla g(0)|$ with $|\nabla g(0)|=|Z|/|\sigma'(0)|=|Z|/|N+1+v_c|$. On $\Sigma$, $|\ImPart w|=O(R_0)=O(N)$, so $|\mathcal{M}|=O(N)$. Splitting $\mathcal{M}$ by~(a) gives
\[
\eta_V\le\sum_{|m|\ge S/20}\frac{(CK_2\rho_{\mathrm{in}}/N)^2}{(2\pi m)^2}+O(N)\cdot\frac{C}{N^2}\le\frac{C(kL/N)^2}{S}+\frac{C}{N}=o\Bigl(\frac{k}{N}\Bigr),
\]
because $S\to\infty$, $(k/N)L^2\to 0$, and $k\to\infty$ (Proposition~\ref{prop:many-inner}).
\end{proof}

\subsection{First Fourier coefficient and completion of the proof}

\begin{proof}[Proof of Theorem~\ref{thm:large}]
Fix the constants in order: $A_0$ (from $\eta$), $h_0$, then $\varrho_1$ small enough that $C\varrho_1<1/4$ below, then $C_1$ large enough that $\varepsilon_1\le\varrho_1^3$ and the errors in Lemma~\ref{lem:F-estimates}(b) with $\delta_1=\delta/4$ are $\le 10^{-4}\delta$, then $K_2$; finally let $d\to\infty$.

Since $u_1^2+u_2^2\le g^2=(R\cos\vartheta-\mathcal{L})^2$, choose $R\in[R_1/2,R_1]$ ($R\ne|s_i|$ for all $x_i\in z(\{|s|\le 2R_0\})$) by Markov's inequality so that the $\vartheta$-averages on $\{|s|=R\}$ of $|\mathcal{L}-\Lambda_0|^2$, $\mathcal{L}_\Psi^2$, $|\mathcal{L}_\Psi|$, and $(\mathcal{L}_\Psi)_+$ are at most $10$ times their area averages on $\{|s|\le R_1\}$. Expanding $g^2$ gives
\[
\int_0^{2\pi}(u_1^2+u_2^2)(Re^{i\vartheta})\,d\vartheta\le\pi R^2-2R\int_0^{2\pi}\cos\vartheta\,\mathcal{L}(Re^{i\vartheta})\,d\vartheta+\int_0^{2\pi}\mathcal{L}(Re^{i\vartheta})^2\,d\vartheta.
\]
Write $\mathcal{L}=\log|Z/N|+\sum_{i=1}^k\log|1-z/x_i|+\mathcal{L}_\Psi$. We bound each term in turn:
\begin{enumerate}
\item[(i)] \emph{Square term.} By Lemma~\ref{lem:F-estimates}(c), $\int\mathcal{L}^2\,d\vartheta\le C(\Lambda_0^2+k^2)=O(k^2 L^2)=o(kN)$.
\item[(ii)] \emph{Residual $\mathcal{L}_\Psi$.} Put $\delta_1:=\varrho_1^2\ge 64\varepsilon_1$. On $\{\cos\vartheta\ge\delta_1\}$, $\mathcal{L}_\Psi=O(k/(\delta_1 R)+1/N)$ by Lemma~\ref{lem:F-estimates}(b). On $\{\cos\vartheta\le -\delta_1\}$, $-\cos\vartheta>0$ and $(\mathcal{L}_\Psi)_+\le\sum_i\log(1+4k/D_i)+C$ (Lemma~\ref{lem:F-estimates}(a)), whose area average on $\{|s|\le R_1\}$ is $\le Ck^2/R_1+C=o(k)$ (since $\log(1+4k/D_i)\le 4k/D_i$ and the normalized area average of $1/D_i$ is $O(1/R_1)$). On $\{|\cos\vartheta|\le\delta_1\}$, $\int|\mathcal{L}_\Psi|\,d\vartheta\le Ck$ by Lemma~\ref{lem:F-estimates}(c). Altogether, $-2R\int\cos\vartheta\,\mathcal{L}_\Psi\,d\vartheta\le(C\varrho_1+o(1))R^2 k/N$.
\item[(iii)] \emph{Inner sites with $x_i\in z(\{|s|<R\})$ (count $k_{\mathrm{in}}$).} Write $\log(1-z/x_i)=\log(1-s/s_i)+\phi_i(s)$, where $\phi_i$ is holomorphic on $\{|s|\le R\}$ with
\[
\phi_i'(0)=\frac{1}{s_i}-\frac{1}{\sigma'(0)x_i}=-\frac{\sigma''(0)}{2\sigma'(0)^2}+O\Bigl(\frac{|x_i|}{N}\Bigr)=-\frac{1}{2N}\bigl(1+o(1)+O(\varrho_1)\bigr).
\]
The first cosine coefficients of $\log|1-s/s_i|$ and $\RePart\phi_i$ on $\{|s|=R\}$ are $-\RePart s_i/R$ and $R\RePart\phi_i'(0)$, respectively. By Lemma~\ref{lem:F-estimates}(a), $\RePart s_i\le 8\varepsilon_1 R+\rho_{\mathrm{in}}\le(C\varrho_1+o(1))R^2/N$, so each enclosed site contributes
\[
-2R\int_0^{2\pi}\cos\vartheta\,\log\Bigl|1-\frac{z}{x_i}\Bigr|\,d\vartheta=2\pi\RePart s_i+\frac{\pi R^2}{N}\bigl(1+o(1)+O(\varrho_1)\bigr)\le\frac{\pi R^2}{N}\bigl(1+C\varrho_1+o(1)\bigr).
\]
\item[(iv)] \emph{Inner sites with $x_i\notin z(\{|s|\le R\})$ (count $k_{\mathrm{out}}=k-k_{\mathrm{in}}$).} Here $\log|1-z/x_i|$ is harmonic on $\{|s|\le R\}$, so $-2R\int_0^{2\pi}\cos\vartheta\log|1-z/x_i|\,d\vartheta=2\pi R^2\RePart(\gamma_i/\sigma'(0))=(2\pi R^2/N)(\RePart\gamma_i+o(1))$. We claim $\RePart\gamma_i\le 3/4$: if $x_i\in z(\{|s|\le 2R_0\})$, then $\RePart\sigma(x_i)\le 8\varepsilon_1|s_i|\le 16\varepsilon_1 N|x_i|$; dividing by~$N$ and expanding $\sigma(x_i)/N$ gives $\RePart x_i+\frac12\RePart(x_i^2)+O(|x_i|^3)+o(1)|x_i|\le 16\varepsilon_1|x_i|$, giving $\RePart\gamma_i\le 1/2+O(h_0)+C\varepsilon_1/\varrho_1+o(1)<3/4$ (dividing by $|x_i|^2$ with $|x_i|\ge c\varrho_1$ and $\RePart(x_i^2)\ge -|x_i|^2$); if $x_i\notin z(\{|s|\le 2R_0\})$, then $|x_i|\ge ch_0$, and $\RePart\gamma_i\ge 3/4$ would make the quadratic majorant satisfy $m(x_i)\le -N|x_i|^2/5$ and (by convexity of $m$) $m\le -cN$ on the segment from $x_i$ to $\beta$, forcing $F(x_i)\to 0$ against $|F(x_i)|\ge c_4$. Thus each outside inner site contributes at most $(3/2+o(1))\pi R^2/N$.
\end{enumerate}
Summing~(i)--(iv) gives
\[
\int_0^{2\pi}(u_1^2+u_2^2)(Re^{i\vartheta})\,d\vartheta\le\pi R^2\Bigl[1+\frac{k_{\mathrm{in}}+\tfrac32 k_{\mathrm{out}}}{N}+(C\varrho_1+o(1))\frac{k}{N}\Bigr]\le\pi R^2\Bigl[1+\Bigl(\frac{3}{2}+C\varrho_1+o(1)\Bigr)\frac{k}{N}\Bigr].
\]
On the other hand, Lemma~\ref{lem:multiphase}(c) and Lemma~\ref{lem:barrier}(b) give the lower bound
\[
\int_0^{2\pi}(u_1^2+u_2^2)(Re^{i\vartheta})\,d\vartheta\ge\pi R^2\bigl(1-o(k/N)\bigr)\frac{|Z|^2}{|N+1+v_c|^2}.
\]
Because $|Z|\ge d=N+k+1$, $v_c\to 0$, $k\to\infty$, and $k=o(N)$, we have
\[
\frac{|Z|^2}{|N+1+v_c|^2}\ge\frac{(N+k+1)^2}{(N+1+|v_c|)^2}=1+\bigl(2-o(1)\bigr)\frac{k}{N}.
\]
Comparing the two bounds gives $2-o(1)\le 3/2+C\varrho_1+o(1)$, contradicting $C\varrho_1<1/4$ for large $d$. Thus no noncoincident weak failure exists for $d\ge d_0$. When all critical points coincide, $P(z)=A(z-c)^d+B$ satisfies $D(P,a)=1/d$ by direct integration of $(1-t)^{d-1}$.
\end{proof}

\section{Centered critical circle and the uniform annulus}\label{sec:annulus}

We give a self-contained analytic proof of Theorem~\ref{thm:annulus}, combining radial derivative integration along the first inverse lift with a finite-sampling expansion of the elementary symmetric polynomials in critical-point deficits.

\begin{proof}[Proof of Theorem~\ref{thm:annulus}]
Normalize $P(0)=0$ and $P'(0)=1$, write $n:=d-1$, and let $c_1,\dots,c_n$ be the critical copies of $P$ with $r:=\min_j|c_j|$. Put $u_j:=r/c_j$ (so $|u_j|\le 1$), $m:=n^{-1}\sum_{j=1}^n u_j$, $S:=|m|\in[0,1]$, and $V:=n^{-1}\sum_{j=1}^n|u_j-m|^2$. Note that $P'(z)=\prod_{j=1}^n(1-z/c_j)=\prod_{j=1}^n(1-u_j z/r)$.

\emph{Step 1: Radial lift bounds for the first inverse radius $\rho$.} Let $v$ be a first singular target ($|v|=\rho$) and let $\gamma(t)=f(tv)$ ($0\le t<1$) be its radial lift, terminating at a first boundary critical point $c_*$ with $|P(c_*)|=\rho$ (so the set defining $R_{\mathrm{hit}}$ is nonempty with $R_{\mathrm{hit}}\le|c_*|$, and by definition $D(P)\ge\rho/R_{\mathrm{hit}}$). Since $|c_*|\ge r$, $\gamma$ crosses every circle $\{|z|=xr\}$ ($0<x<1$), and its image $[0,v]$ is a straight segment of length $\rho$; hence $\rho=\int_\gamma|P'(z)|\,|dz|\ge r\int_0^1\min_{|z|=xr}|P'(z)|\,dx$.

At $z=xr e^{i\theta}$, set $a_j:=1-\RePart(e^{i\theta}u_j)\ge 0$. Then $\sum_{j=1}^n a_j=n(1-\RePart(e^{i\theta}m))\ge n(1-S)$, and $|1-u_j z/r|\ge 1-x+xa_j$ for each $j$. Expanding and retaining only the terms of degree $0$ and $1$ in the nonnegative quantities $xa_j$ yields
\[
|P'(xr e^{i\theta})|\ge\prod_{j=1}^n(1-x+xa_j)\ge(1-x)^n+x(1-x)^{n-1}\sum_{j=1}^n a_j\ge(1-x)^n+n(1-S)x(1-x)^{n-1}.
\]
Integrating over $x\in[0,1]$ (using $\int_0^1(1-x)^n\,dx=1/d$ and $\int_0^1 n x(1-x)^{n-1}\,dx=1/d$) gives
\begin{equation}\label{eq:circle-radial}
\frac{d\rho}{r}\ge 2-S.
\end{equation}
If all critical points lie on $\{|z|=r\}$, then every first boundary critical point $c_*$ has $|c_*|=r$, so $d|P(c_*)/c_*|=d\rho/r\ge 2-S\ge 1$. Equality forces $S=1$, which with $|u_j|=1$ forces all $u_j$ to coincide, proving part~(a).

For large $n$, we record a second radial bound. For $0\le x\le 1/2$ and $|w|\le 1$, the logarithm series gives $\log|1-xw|\ge -x\RePart w-\sum_{k=2}^\infty x^k/k\ge -x\RePart w-x^2$, since $x^2/[2(1-x)]\le x^2$. Summing over $j$ gives $\log|P'(xre^{i\theta})|\ge -nxS-nx^2$. Substituting $y=nx$, for any fixed $H>0$ and $n\ge 2H$ we obtain
\begin{equation}\label{eq:large-n-radial}
\frac{n\rho}{r}\ge\int_0^H\exp\Bigl(-Sy-\frac{y^2}{n}\Bigr)\,dy.
\end{equation}

\emph{Step 2: Finite-sampling estimate at a selected critical point.} Fix any index $a\in\{1,\dots,n\}$ and set $U:=|u_a|>0$, $v_j:=1-u_j/u_a$, $\mu:=n^{-1}\sum_{j=1}^n v_j=1-m/u_a$, and $\sigma^2:=n^{-1}\sum_{j=1}^n|v_j-\mu|^2=V/U^2$. Let $b_k:=e_k(v_1,\dots,v_n)/\binom{n}{k}$ be the normalized elementary symmetric polynomial ($b_0=1$, $b_1=\mu$, and $b_n=0$ because $v_a=0$). Substituting $z=tc_a$ into $P(c_a)/c_a=\int_0^1\prod_{j=1}^n(1-t+tv_j)\,dt$ and evaluating the Beta integrals $\int_0^1(1-t)^{n-k}t^k\,dt=1/[d\binom{n}{k}]$ gives
\[
F:=\frac{d\,P(c_a)}{c_a}=\sum_{k=0}^n b_k.
\]
Assume $n\ge 3$ and put $B^2:=\frac{n}{n-2}\cdot n^{-1}\sum_{j=1}^n|v_j|^2$. We claim that whenever $B<1$,
\begin{equation}\label{eq:sampling-bound}
\left|\frac{m}{u_a}F-1\right|\le\frac{\sigma^2}{(n-1)(1-B)^2}.
\end{equation}
Indeed, for $1\le k\le n-1$, let $(I_1,\dots,I_{k+1})$ be a uniformly random ordered $(k+1)$-tuple of distinct indices in $\{1,\dots,n\}$, and put $X_l:=v_{I_l}$. Appending an independent uniform index $Y$ to $(I_1,\dots,I_k)$ produces a distinct index with probability $(n-k)/n$ and repeats one of $I_1,\dots,I_k$ with probability $k/n$; by symmetry of the first $k$ draws, $\mu b_k=\frac{n-k}{n}b_{k+1}+\frac{k}{n}\E[X_1^2 X_2\cdots X_k]$. Subtracting $b_{k+1}=\E[X_1 X_{k+1} X_2\cdots X_k]$ and symmetrizing $I_1\leftrightarrow I_{k+1}$ gives
\[
\mu b_k-b_{k+1}=\frac{k}{2n}\E\bigl[(X_1-X_{k+1})^2 X_2\cdots X_k\bigr].
\]
Conditional on $(I_1,I_{k+1})$, Maclaurin's inequality for nonnegative numbers bounds $|\E[X_2\cdots X_k\mid I_1,I_{k+1}]|$ by the $(k-1)$-th power of the mean of the remaining $n-2$ values $|v_j|$, which by Cauchy--Schwarz is at most $B^{k-1}$ (for $k=1$ the empty product is~$1$). Since $\E[|X_1-X_{k+1}|^2]=2n\sigma^2/(n-1)$, we get $|\mu b_k-b_{k+1}|\le k B^{k-1}\sigma^2/(n-1)$. Summing over $1\le k\le n-1$ telescopes to
\[
\sum_{k=1}^{n-1}(\mu b_k-b_{k+1})=\mu(F-1)-(F-1-\mu)=1-(1-\mu)F=1-\frac{m}{u_a}F,
\]
and $\sum_{k=1}^\infty k B^{k-1}=(1-B)^{-2}$ yields~\eqref{eq:sampling-bound}.

\emph{Step 3: Choosing the witness index.} Fix $\lambda\in(0,1/2]$ and choose $a$ maximizing $|u_j|^2-\lambda|u_j-m|^2$. Comparing with the average over $j=1,\dots,n$ (which equals $S^2+(1-\lambda)V$) gives
\[
U^2-S^2\ge(1-\lambda)V+\lambda|u_a-m|^2.
\]
Hence $U\ge S$, and since $n^{-1}\sum|v_j|^2=(V+|u_a-m|^2)/U^2$ and $\lambda\le 1/2\le 1-\lambda$,
\begin{equation}\label{eq:B-bound}
B^2\le\frac{n}{n-2}\cdot\frac{1-S^2/U^2}{\lambda}\le\frac{n}{n-2}\cdot\frac{1-S^2}{\lambda}.
\end{equation}
If $V>0$ and $S>0$, then $1-S/U=(U^2-S^2)/[U(U+S)]\ge(1-\lambda)\sigma^2/2$. Whenever $B<1$ and
\begin{equation}\label{eq:witness-cond}
\frac{1}{(n-1)(1-B)^2}<\frac{1-\lambda}{2},
\end{equation}
\eqref{eq:sampling-bound} implies $|(m/u_a)F|\ge 1-\frac{\sigma^2}{(n-1)(1-B)^2}>1-(1-\lambda)\sigma^2/2\ge S/U=|m/u_a|$, whence $|F|>1$ and $dD(P)>1$. If $V=0$, all critical points coincide and $D(P)=1/d$.

\emph{Step 4: Proof of~(b) and~(c).} For~(b), assume $d\ge 8$ ($n\ge 7$) and $R_{\mathrm{hit}}/r\le 101/100$. If $S<99/100$, then~\eqref{eq:circle-radial} gives $dD(P)\ge d\rho/R_{\mathrm{hit}}\ge(2-S)/(R_{\mathrm{hit}}/r)>1$. If $S\ge 99/100$ and $V>0$, choose $\lambda=1/3$; then~\eqref{eq:B-bound} gives
\[
B^2\le\frac{7}{5}\cdot 3\cdot\frac{199}{10000}=\frac{4179}{50000}<\Bigl(\frac{29}{100}\Bigr)^2,
\]
so $(n-1)(1-B)^2>6(71/100)^2=3.0246>3=2/(1-\lambda)$, verifying~\eqref{eq:witness-cond} and proving~(b).

For~(c), fix $1\le M<\sqrt{2}$ and choose $s$ with $1/\sqrt{2}<s<1/M$. If $S\ge s$ and $V>0$, take $\lambda=1/2$: then~\eqref{eq:B-bound} gives $B^2\le\frac{n}{n-2}\cdot 2(1-s^2)$, which stays bounded strictly below~$1$ for all large $n$, so $(n-1)(1-B)^2\to\infty>4=2/(1-\lambda)$ and~\eqref{eq:witness-cond} holds uniformly for $n\ge n_1(M)$. If $S\le s$, choose $H>0$ so that $\int_0^H e^{-sy}\,dy>M$ (possible since $1/s>M$). Then~\eqref{eq:large-n-radial} gives $d\rho/r>n\rho/r\ge e^{-H^2/n}\int_0^H e^{-sy}\,dy>M\ge R_{\mathrm{hit}}/r$ for all $n\ge n_2(M)$, so $dD(P)>1$.
\end{proof}

\section{Sharp ramified Blaschke bound and multiplicity floor}\label{sec:ramified}

In this section we sharpen Lemma~\ref{lem:blaschke} when every critical point of a finite Blaschke product has multiplicity at least $m\ge 1$, establish two elementary parameter inequalities for the half-disc geometry of Lemma~\ref{lem:rat-pos} (which are also used in Section~\ref{sec:effective}), and deduce Theorem~\ref{thm:ramified}.

\begin{lemma}[Sharp ramified Blaschke derivative bound]\label{lem:ramified-blaschke}
Let $B:\D\to\D$ be a finite Blaschke product of degree $\ge 2$ whose critical points in $\D$ all have multiplicity at least $m\ge 1$ in $B'$. Let $C$ be a finite Blaschke product whose zeros are the critical copies of $B$ with full multiplicity, and set $U:=-\log|C|$ and $\beta(z):=(1-|z|^2)|B'(z)|/(1-|B(z)|^2)$. Then
\begin{equation}\label{eq:ram-beta}
\beta(z)\ge\frac{(m+1)\sinh(U(z)/m)}{\sinh\bigl((1+1/m)U(z)\bigr)}\qquad(z\in\D),
\end{equation}
with the right-hand side interpreted as $0$ at zeros of $C$. In particular, if $B(0)=0$, $B'(0)\ne 0$, and the local inverse of $B$ at~$0$ continues along $[0,\sigma)$ to a critical point over $\sigma\in(0,1)$, then
\begin{equation}\label{eq:ram-prod}
|C(0)|^{1+1/m}\le \sigma.
\end{equation}
Both inequalities are sharp for the power map $z\mapsto z^{m+1}$ composed with disc automorphisms.
\end{lemma}

\begin{proof}
Away from the zeros of $C$, pick any local analytic branch $G:=C^{1/m}$ (mapping into $\D$); its hyperbolic derivative $\gamma:=(1-|z|^2)|G'|/(1-|G|^2)$ is independent of the branch. At a zero $a$ of $C$ of order $k\ge m$, $|G'|=O(|z-a|^{k/m-1})$, so $\gamma$ extends continuously across all zeros of $C$ (smoothly to a positive value if $k=m$, where $G$ extends holomorphically with $G'(a)\ne 0$, and by~$0$ if $k>m$). Since $C$ is a finite Blaschke product, $\gamma\to 1$ as $|z|\to 1$. With $T:=\frac{1}{4}(1-|z|^2)^2\Delta$, at any interior maximum of $\gamma>1$ (necessarily away from zeros of $C$ of order $k>m$ and zeros of $G'$, where $\gamma=0$; at any zero $a$ of $C$ of order $k=m$, $G$ extends holomorphically with $G'(a)\ne 0$, so $T\log\gamma=\gamma^2-1$ holds there as well) we would have $T\log\gamma=\gamma^2-1>0$, impossible. Hence $\gamma\le 1$ on $\D$, which off the zeros of $C$ reads
\begin{equation}\label{eq:ram-grad}
(1-|z|^2)|\nabla U|\le 2m\sinh(U/m).
\end{equation}

Put $F(u):=(m+1)\sinh(u/m)/\sinh((1+1/m)u)$. Direct differentiation gives
\[
m^2\sinh^2(u/m)\,(\log F)''(u)=F(u)^2-1<0,
\]
since $\sinh(v)/v$ is strictly increasing on $(0,\infty)$. Because $U$ is harmonic off the zeros of $C$, the chain rule and~\eqref{eq:ram-grad} yield $T\log F(U)=(\log F)''(U)\cdot\frac{1}{4}(1-|z|^2)^2|\nabla U|^2\ge F(U)^2-1$. Writing $w:=\log(\beta/F(U))$, we obtain $Tw\le \beta^2-F(U)^2$ off the zeros of $C$. Expressing $F(U)=(m+1)|C|(1-|C|^{2/m})/(1-|C|^{2+2/m})$, since $B'/C$ is holomorphic and nonvanishing while $|C|^{2/m}$ is smooth at order-$m$ zeros (as a positive smooth multiple of $|z-a|^2$) and has leading radial exponent $2k/m>2$ at zeros of order $k>m$, $w$ extends $C^2$ across all critical points of $B$, with boundary limit $0$ on $\T$. On $\{w<0\}$, $w$ is superharmonic, so the minimum principle forces $w\ge 0$ on $\D$, proving~\eqref{eq:ram-beta}.

For~\eqref{eq:ram-prod}, equip source and target discs with the hyperbolic metric $2|dz|/(1-|z|^2)$. Along the radial lift of $[0,\sigma)$ parametrized by source hyperbolic arclength $l$, \eqref{eq:ram-grad} gives $|dU/dl|\le m\sinh(U/m)$, while the target speed is $\beta\ge F(U)$. Since $\frac{d}{du}\log\tanh(\frac{m+1}{2m}u)=\frac{m+1}{m\sinh((1+1/m)u)}$, we obtain
\[
\frac{d}{dl}\log\tanh\Bigl(\frac{m+1}{2m}U\Bigr)\le\frac{m+1}{m\sinh((1+1/m)U)}\cdot m\sinh(U/m)=F(U)\le\beta.
\]
Integrating from $l=0$ to the critical endpoint (where $U\to+\infty$ and $\log\tanh\to 0$, while total target hyperbolic length equals $2\operatorname{artanh}\sigma$) gives $2\operatorname{artanh}\sigma\ge -\log\tanh(\frac{m+1}{2m}U(0))$, which simplifies to $|C(0)|^{1+1/m}\le\sigma$. For $B(z)=z^{m+1}$ recentered from a real point $r\in(0,1)$ to $0$, $|C(0)|=r^m$ and $\sigma=r^{m+1}$, attaining equality in both~\eqref{eq:ram-beta} and~\eqref{eq:ram-prod}.
\end{proof}

\begin{lemma}[Two-sided parameter bounds for the half-disc map]\label{lem:q-bounds}
For $x\in(0,1)$, retain $A=8-3x^2$, $s=A/8$, $t=s-1/2$, $T_0:=s/x^2-1/2$, $w=s/x-1/2$, and $\sigma$ from Lemma~\ref{lem:rat-pos}, and set $q:=(1-\sqrt{\sigma})/(1+\sqrt{\sigma})$. Then
\begin{equation}\label{eq:q-two-sided}
\frac{x}{6}\le q\le\frac{7x}{25}\qquad(0<x<1).
\end{equation}
\end{lemma}

\begin{proof}
Recall the half-disc map $U(z):=1/z-z/T_0^2$ from the proof of Theorem~\ref{thm:linear} (with $T_0$ in place of $T$), so $\sigma=(U(t)-U(w))/(U(t)+U(w))$. Put $z_0:=U(w)/U(t)=(1-\sigma)/(1+\sigma)=2q/(1+q^2)$, so $q\ge z_0/2$. Since $0<t<w<T_0$,
\[
z_0=\frac{t}{w}\cdot\frac{T_0-w}{T_0-t}\cdot\frac{T_0+w}{T_0+t}\ge\frac{t}{w}\cdot\frac{T_0-w}{T_0-t}.
\]
Substituting $T_0-w=s(1-x)/x^2$ and $T_0-t=s(1-x^2)/x^2$ gives $(T_0-w)/(T_0-t)=1/(1+x)$, while $t/w=x(A-4)/(A-4x)$. Because $3(A-4)-(1+x)(A-4x)=(1-x)(4-2x^2)+x^3>0$ on $(0,1)$, we have $z_0\ge x/3$ and hence $q\ge x/6$.

For the upper bound, $q\le 7x/25$ is equivalent to $\sigma\ge [(25-7x)/(25+7x)]^2$. Subtracting the right-hand side from $\sigma$ and clearing the strictly positive denominators on $(0,1)$ leaves a numerator proportional to
\[
x\bigl(2709x^7+5733x^6-4911x^5-18343x^4+8332x^3+12932x^2-8800x+2400\bigr).
\]
Substituting $x=y/(1+y)$ ($y>0$) and multiplying by $(1+y)^8$ yields the exact polynomial
\[
2400y+8000y^2+10532y^3+24992y^4+52305y^5+37772y^6+2870y^7+52y^8,
\]
whose coefficients are all strictly positive, so the numerator never vanishes on $(0,1)$. Evaluating the difference $\sigma-[(25-7x)/(25+7x)]^2$ at $x=1/2$ gives the positive value $555692/29127285>0$, proving $q\le 7x/25$ throughout $(0,1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ramified}]
For $h\in(0,1)$ with $x:=\sqrt{h}$, let $V\subset C_h\subset C_0$ be the half-disc preimage component in the proof of Theorem~\ref{thm:linear}, with marked height $X\ge J(w)$ and critical heights $x_j$. As in that proof, composing $W=s_h v/P-1/2$, which maps $V$ properly onto the half-disc, with conformal maps of $\D$ onto $V$ and of the half-disc onto $\D$ gives a normalized finite Blaschke product $B:\D\to\D$. Since $W$ is a M\"obius function of $P$ and the other two maps are conformal, the critical points of $B$ correspond to those of $P$ in $V$, with the same multiplicities, so each has multiplicity at least~$m$. By Lemma~\ref{lem:ramified-blaschke}, $|C(0)|\le \sigma^{m/(m+1)}$; setting $a:=\operatorname{artanh} q$ gives $\sqrt{\sigma}=(1-q)/(1+q)=e^{-2a}$ and hence $|C(0)|\le e^{-2\lambda a}$, where $\lambda=2m/(m+1)\in[1,2)$. By Schwarz--Pick and superadditivity of $\operatorname{artanh}$ as in~\eqref{eq:height-sum},
\[
\sum_{c\in V}\frac{x_c}{X}\ge\frac{1-|C(0)|}{1+|C(0)|}\ge\tanh(\lambda a).
\]
Since $\lambda-1\in[0,1)$ and $\tanh$ is concave on $[0,\infty)$, we have $\tanh((\lambda-1)a)\ge(\lambda-1)\tanh a=(\lambda-1)q$; by the tangent-hyperbolic addition formula,
\[
\tanh(\lambda a)=\frac{\tanh a+\tanh((\lambda-1)a)}{1+\tanh a\tanh((\lambda-1)a)}\ge\frac{\lambda q}{1+(\lambda-1)q^2}.
\]
Applying Lemma~\ref{lem:q-bounds} ($q^2\le \frac{49}{625}h$) together with the rational lower bound $[2J(w)/s^2]q>(12/25)(1-h)$ from Lemma~\ref{lem:rat-pos} upgrades~\eqref{eq:Mh} to
\[
M(h)=d\sum_{c\in C_h}\frac{\rho^2}{|c|^2}>\frac{12}{25}(1-h)\cdot\frac{\lambda}{1+\frac{49}{625}(\lambda-1)h}\qquad(0<h<1).
\]
By the layer-cake identity of Theorem~\ref{thm:linear}, $d\sum_{c\in C_0}|P(c)/c|^2\ge\int_0^1 2h\,M(h)\,dh$. With respect to the probability density $6h(1-h)\,dh$ on $[0,1]$, the mean of $h$ is $1/2$; applying Jensen's inequality to the convex function $h\mapsto [1+\frac{49}{625}(\lambda-1)h]^{-1}$ yields
\[
d\sum_{c\in C_0}\left|\frac{P(c)}{c}\right|^2>\frac{4}{25}\cdot\frac{\lambda}{1+\frac{49}{1250}(\lambda-1)}=A_m.
\]
Since $C_0$ contains at most $d-1$ critical copies, $D(P)>\sqrt{A_m}/d$. Because $A_m$ increases strictly with $\lambda$ (hence with $m$), for $m\ge 4$ ($\lambda\ge 8/5$) we have $A_m\ge A_4=1600/6397>1/4$, giving $D(P)>1/(2d)$.
\end{proof}

\section{Effective large-degree linear improvements}\label{sec:effective}

While Theorem~\ref{thm:asymp} establishes $\lim_{d\to\infty} d\,D_{\min}(d)=1$ via compactness (with an ineffective threshold), refining Lemma~\ref{lem:blaschke} with explicit finite-disc curvature barriers yields both parts of Theorem~\ref{thm:effective} completely effectively.

\subsection{Sixth-power curvature comparison and \texorpdfstring{$D>11/(20d)$ for $d\ge 10^{75}$}{D > 11/(20d) for d >= 10\^{}75}}

\begin{lemma}[Sixth-power Blaschke curvature comparison]\label{lem:sixth-power}
Let $B:\D\to\D$ be a finite Blaschke product of degree $\ge 2$ with $B'(0)\ne 0$, hyperbolic derivative $\beta(z)=(1-|z|^2)|B'(z)|/(1-|B(z)|^2)$, and critical Blaschke product $C$. Suppose every zero $u_j$ of $C$ satisfies $1-|u_j|^2\le 10^{-65}$. Write $U_0:=-\log|C(0)|$ and $f(v):=v/\sinh v$. With $k:=17/16$ and $\alpha:=19/20$,
\begin{equation}\label{eq:sixth-power}
\beta(0)\ge\frac{f(k\sqrt{\alpha}\,U_0)}{1+3\cdot 10^{-4}}.
\end{equation}
\end{lemma}

\begin{proof}
Take $r_0\in(0,1)$ with $1-r_0^2=10^{-60}$, so $C$ is zero-free on $\{|z|\le r_0\}$ and $U:=-\log|C|$ is positive harmonic there. Put $T:=\frac{1}{4}(1-|z|^2)^2\Delta$, $Y:=f(kU)^2$, $A_0:=1-\alpha+\alpha Y$, and $m:=f(kU)^\alpha$. Because all zeros of $C$ lie outside $\{|z|<R\}$ with $1-R^2=10^{-65}$ (so $U$ is positive harmonic on $\{|z|<R\}\supset\{|z|\le r_0\}$), half-plane Schwarz--Pick on the $R$-disc bounds $(1-|z|^2)^2|\nabla U|^2/(4U^2)\le [R(1-|z|^2)/(R^2-|z|^2)]^2\le(1-10^{-5})^{-2}\le 1+4\cdot 10^{-5}$; combined with $T\log\beta=\beta^2-1$ and $U^2(\log f(kU))''=Y-1$, this gives $T\log(\beta/m)\le \beta^2-A_0+e$ with $e:=4\cdot 10^{-5}$.

Set $w:=\log(\beta/m)$ and $\tilde{v}:=1-e^{-6w}$. On $\{\tilde{v}\le 0\}$, put $y:=e^w\le 1$; dropping the nonpositive gradient-square term in $T\tilde{v}$ gives $T\tilde{v}\le 6y^{-6}(y^2 Y^\alpha-A_0+e)$. Minimizing $1-\alpha+\alpha Y-y^2 Y^\alpha$ over $Y\in[0,1]$ yields its minimum $(1-\alpha)(1-y^{40})\ge(1-\alpha)(1-y^6)$ at $Y=y^{40}$. Hence on $\{\tilde{v}\le 0\}$,
\[
T\tilde{v}\le\bigl(6(1-\alpha)-6e\bigr)\tilde{v}+6e\le c\,\tilde{v}+6e,\qquad c:=\frac{149}{500}.
\]
By Lemma~\ref{lem:blaschke}, $\beta\ge\operatorname{sech} U$, which with $\alpha k-1=3/320$ implies $m/\beta\le 64$ on $\{|z|\le r_0\}$ (for $U\le 1$, $m\le 1$ and $\cosh 1<2$; for $U\ge 1$, $\cosh U\le\frac35 e^U$ and $\sinh(kU)\ge\frac25 e^{kU}$ give $m/\beta\le\frac{3k}{2}U e^{-3U/320}<64$), so $\tilde{v}\ge -64^6$.

Define the radial barrier $G(r):=10^{-3}+64^6[(1-r_0^2)/(1-r^2)]^p$ with $p:=6/25$. Since $T(1-r^2)^{-p}=p(1+pr^2)(1-r^2)^{-p}$ and $p(1+p)=186/625<c$, we have $TG\le c(G-10^{-3})$. On $|z|=r_0$, $\tilde{v}+G\ge 0$, and at any negative interior minimum we would have $\tilde{v}<0$ and $T(\tilde{v}+G)\le c(\tilde{v}+G)+6e-c\cdot 10^{-3}<0$, impossible. Thus $\tilde{v}(0)+G(0)\ge 0$. Since $64^6<7\cdot 10^{10}$ and $10^{-60\cdot 6/25}=10^{-14.4}$, we get $G(0)<0.0017$ and hence $m(0)/\beta(0)\le(1+G(0))^{1/6}<1+3\cdot 10^{-4}$.

Finally, $\psi(t):=\log(\sinh(\sqrt{t})/\sqrt{t})$ is concave on $t\ge 0$ with $\psi(0)=0$: the derivative of $(\coth u-1/u)/u$ is nonpositive because $u\sinh(2u)/2+u^2-\cosh(2u)+1=\sum_{j\ge 3}(j/2-1)2^{2j}u^{2j}/(2j)!\ge 0$. Concavity gives $\psi(\alpha t)\ge\alpha\psi(t)$, i.e., $f(v)^\alpha\ge f(\sqrt{\alpha}\,v)$, proving~\eqref{eq:sixth-power}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:effective}(a)]
Assume $dD\le 1$ (otherwise $D>1/d>11/(20d)$ immediately). On the band $h\in[1/20,19/20]$ ($x=\sqrt{h}\in[1/\sqrt{20},\sqrt{19/20}]$), let $B$ be the half-disc auxiliary finite Blaschke product from the proof of Theorem~\ref{thm:linear}, with marked height $X\ge J(w)>w-t=s(1-x)/x\ge (5/8)(1-\sqrt{19/20})>1/64$, critical heights $x_j$, pseudohyperbolic target distance $\sigma$, and $q=(1-\sqrt{\sigma})/(1+\sqrt{\sigma})$. By Corollary~\ref{cor:kernel} and $dD\le 1$, $|P(c)|>\rho/20$ forces $|c|>d\rho/20$, giving $x_j\le 200/d$ and hence $y_j:=x_j/X\le 12800/d$. By Schwarz--Pick, $|u_j|\ge(1-y_j)/(1+y_j)$, so $1-|u_j|^2\le 4y_j\le 51200/d$.

By Lemma~\ref{lem:q-bounds}, $x/6\le q\le 7x/25<7/25$ on $[1/20,19/20]$; since $x\ge 1/\sqrt{20}>1/5$, we have $q>1/30$, $1-\sigma=4q/(1+q)^2\ge q>1/30$, $\ell:=2\operatorname{artanh}\sigma=\log((1+\sigma)/(1-\sigma))\le\log(2/q)<\log 60<6$, and (by Lemma~\ref{lem:blaschke}) $U_0=-\log|C(0)|\ge 2\operatorname{artanh}(q)>1/15>1/160$. Writing $l:=2\operatorname{artanh}|z|$ for hyperbolic source distance, every critical point has $l(u_j)>\log(d/51200)>160>12$ for $d\ge 10^{75}$, so the lifted radial path exits $\{l\le 12\}$ before reaching its critical endpoint. For every $l\le 12$, the disc automorphism identity preserves $1-|u_j'|^2\le e^{12}(1-|u_j|^2)\le e^{12}\cdot 51200/d<10^{-65}$ (as $e^{12}<190000$ and $190000\cdot 51200<10^{10}$).

By Harnack's inequality on the zero-free disc $\{|z|<R_*\}$ (where $R_*:=1-25600/d$, since $|u_j|\ge(1-y_j)/(1+y_j)\ge 1-2y_j\ge R_*$), $U(z)\le U_0 e^l/(1-25600e^{12}/d)$ for $l\le 12$, where $25600e^{12}/d<10^{-4}$; with $K:=259/250$ we have $(k\sqrt{\alpha})^2=5491/5120<[K(1-10^{-4})]^2$. Applying Lemma~\ref{lem:sixth-power} at every recentered point along the lifted inverse path up to its first crossing of $l=12$ gives $\beta(z)\ge f(KU_0 e^l)/(1+3\cdot 10^{-4})$. Integrating this lower speed against source arclength (which dominates $|dl|$) up to $l=12$, where $G_1(v):=2\operatorname{artanh}(e^{-v})$ satisfies $G_1'(v)=-1/\sinh v$ and $G_1(KU_0 e^{12})<10^{-8}$ (as $KU_0 e^{12}>40$), yields
\[
G_1(KU_0)\le(1+3\cdot 10^{-4})\ell+G_1(KU_0 e^{12})<\ell+\delta,\qquad \delta:=\frac{181}{100000}.
\]
Viewing $q$ as a function of $\ell$, we have $(\log q)'=-(1+\sigma)/(2\sqrt{\sigma})$; since $q\le 7/25$ gives $\sqrt{\sigma}\ge 9/16>1/4$, $|(\log q)'|\le 17/8$ on $[\ell,\ell+\delta]$. Thus $q':=e^{-17\delta/8}q>(996/1000)q$ satisfies $KU_0>4\operatorname{artanh}(q')\ge 4q'$. Since $y_j<10^{-3}$, factorwise Schwarz--Pick gives $U_0\le 2\sum_j\operatorname{artanh}(y_j)\le 2(10001/10000)\sum_j y_j$, whence
\[
\sum_{c\in V}\frac{x_c}{X}>\frac{2\cdot(996/1000)}{(259/250)(10001/10000)}\,q>\frac{48}{25}\,q.
\]
Substituting this upgraded factor into~\eqref{eq:Mh} gives $M(h)>\frac{48}{25}\cdot\frac{12}{25}(1-h)$ throughout $h\in[1/20,19/20]$. Integrating the layer-cake identity of Theorem~\ref{thm:linear} over $[1/20,19/20]$ retains fraction $1971/2000$ of the full integral $\int_0^1 2h(1-h)\,dh=1/3$, yielding
\[
d(d-1)D^2\ge d\sum_{c\in C_0}\left|\frac{P(c)}{c}\right|^2>\frac{1971}{2000}\cdot\frac{48}{25}\cdot\frac{4}{25}=\frac{378432}{1250000}>\Bigl(\frac{11}{20}\Bigr)^2,
\]
and therefore $D(P)>11/(20d)$.
\end{proof}

\subsection{Adjustable-exponent curvature comparison and Theorem~\ref{thm:effective}(b)}

\begin{lemma}[Adjustable-exponent Blaschke comparison]\label{lem:adj-exp}
Let $B:\D\to\D$ be a finite Blaschke product of degree $\ge 2$ with $B'(0)\ne 0$, hyperbolic derivative $\beta$, critical Blaschke product $C$, $U:=-\log|C|$, and $f(u):=u/\sinh u$. Suppose every zero $u_j$ of $C$ satisfies $1-|u_j|^2\le E$, and let $\varepsilon\in(0,1/100]$ satisfy $\sqrt{E}\le\varepsilon/8$. Then
\begin{equation}\label{eq:adj-exp}
\beta(0)\ge\frac{f\bigl((1+2\varepsilon)U(0)\bigr)}{1+(16/\varepsilon)E^{\varepsilon/8}}.
\end{equation}
\end{lemma}

\begin{proof}
Set $\alpha:=1-\varepsilon$, $k:=1+2\varepsilon$, and $g:=f(kU)^\alpha$. On the closed subdisc $\{1-|z|^2\ge\sqrt{E}\}$, writing $R:=\sqrt{1-E}$, we have $|z|^2\le 1-\sqrt{E}<1-E=R^2$, so $U$ is positive harmonic and half-plane Schwarz--Pick on the $R$-disc gives $(1-|z|^2)^2|\nabla U|^2/(4U^2)\le [R(1-|z|^2)/(R^2-|z|^2)]^2\le 1+4\sqrt{E}$ (using $(1-b)^{-2}\le 1+4b$ for $0\le b\le 1/4$). With $T:=\frac{1}{4}(1-|z|^2)^2\Delta$, $Y:=f(kU)^2$, and $A_0:=1-\alpha+\alpha Y$, we obtain $T\log(\beta/g)\le \beta^2-A_0+4\sqrt{E}$.

Put $V_0:=1-g/\beta$. On $\{V_0\le 0\}$, write $y:=\beta/g\le 1$: then $TV_0\le y^{-1}T\log y\le yY^\alpha-y^{-1}A_0+4\sqrt{E}\,y^{-1}$, and since $y\le 1$ and $Y^\alpha\le 1-\alpha+\alpha Y=A_0$ by Young's inequality, we have $yY^\alpha\le A_0$, giving $TV_0\le(A_0-4\sqrt{E})V_0+4\sqrt{E}\le(\varepsilon/2)V_0+4\sqrt{E}$ (since $A_0\ge 1-\alpha=\varepsilon$ and $4\sqrt{E}\le\varepsilon/2$). By Lemma~\ref{lem:blaschke}, $\beta\ge\operatorname{sech} U$. For $U\le 1$, $g/\beta\le\cosh 1<2$; for $U\ge 1$, $\sinh(kU)\ge e^{kU}/3$ and $\alpha k-1=\varepsilon-2\varepsilon^2\ge\varepsilon/2$ give $g/\beta\le 4Ue^{-\varepsilon U/2}\le 8/\varepsilon$. Thus $V_0\ge -8/\varepsilon$ on $\{1-|z|^2=\sqrt{E}\}$.

Introduce $G(r):=(8\sqrt{E}/\varepsilon)+(8/\varepsilon)[\sqrt{E}/(1-r^2)]^p$ with $p:=\varepsilon/4$. Since $p(1+p)\le\varepsilon/2$, we have $TG\le(\varepsilon/2)(G-8\sqrt{E}/\varepsilon)$, while $V_0+G\ge 0$ on the boundary $1-r^2=\sqrt{E}$. At any negative interior minimum, $T(V_0+G)\le(\varepsilon/2)(V_0+G)<0$, impossible. Evaluating $V_0(0)+G(0)\ge 0$ gives $g(0)/\beta(0)\le 1+(16/\varepsilon)E^{\varepsilon/8}$; since $g\ge f(kU)$ (as $f\le 1$ and $\alpha<1$), \eqref{eq:adj-exp} follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:effective}(b)]
Fix $\varepsilon\in(0,1/100]$ and $d\ge(1/\varepsilon)^{100/\varepsilon}$; assume $dD\le 1$ (else $dD>1>\sqrt{L(\varepsilon)}$ immediately). On the band $h\in[\varepsilon,1-\varepsilon]$ ($x=\sqrt{h}$), the proof of Theorem~\ref{thm:linear} gives $X\ge w-t=s(1-x)/x\ge 5\varepsilon/16$, while Corollary~\ref{cor:kernel} and $|P(c)|>h\rho\ge\varepsilon\rho$ give $x_j\le 1/(2\varepsilon^2 d)$. Thus $y_j:=x_j/X\le 2/(\varepsilon^3 d)$ and $1-|u_j|^2\le 8/(\varepsilon^3 d)$ uniformly on $[\varepsilon,1-\varepsilon]$.

With $l:=2\operatorname{artanh}|z|$ as above, stop the lifted radial path at its first exit from the hyperbolic ball $\{l\le S\}$ of radius $S:=4\log(1/\varepsilon)$ (all critical points satisfy $|u_j|\ge 1-4/(\varepsilon^3 d)$ while every point of $\{l\le S\}$ satisfies $1-|z|\ge e^{-S}=\varepsilon^4>4/(\varepsilon^3 d)$, so the critical endpoint lies strictly outside). At any $z$ with $l\le S$, recentering gives squared radial deficit at most $E_z\le e^S\cdot 8/(\varepsilon^3 d)\le \varepsilon^{-8}/d$, so $E_z^{\varepsilon/8}\le\varepsilon^{(100-8\varepsilon)/8}\le\varepsilon^{12}$ and $\sqrt{E_z}\le\varepsilon/8$. Hence Lemma~\ref{lem:adj-exp} applies throughout $\{l\le S\}$ with denominator at most $1+\varepsilon^8$. Harnack on the zero-free disc $\{|z|<1-4/(\varepsilon^3 d)\}$ gives $U(z)\le U_0 e^l/(1-4/(\varepsilon^7 d))\le U_0 e^l/(1-\varepsilon^2)$, so setting $K:=(1+2\varepsilon)/(1-\varepsilon^2)\le 1+3\varepsilon$ gives $\beta(z)\ge f(KU_0 e^l)/(1+\varepsilon^8)$.

With $\ell:=2\operatorname{artanh}\sigma$ and $G_1(v):=2\operatorname{artanh}(e^{-v})$, integrating along the lift to $\{l=S\}$ gives
\[
G_1(KU_0)\le(1+\varepsilon^8)\ell+G_1(KU_0 e^S).
\]
By Lemma~\ref{lem:q-bounds}, $q\ge x/6\ge\sqrt{\varepsilon}/6$, so $\ell\le\log(2/q)\le\log(12/\sqrt{\varepsilon})\le 1/\varepsilon$ and $U_0\ge 2\operatorname{artanh}(q)\ge\sqrt{\varepsilon}/3$; thus $KU_0 e^S\ge\frac{1}{3}\varepsilon^{-7/2}\ge 8\log(1/\varepsilon)$ and $G_1(KU_0 e^S)\le 3\varepsilon^8$, yielding $G_1(KU_0)\le\ell+\delta$ with $\delta:=2\varepsilon^7$.

Set $\sigma':=\tanh((\ell+\delta)/2)$ and $q':=(1-\sqrt{\sigma'})/(1+\sqrt{\sigma'})$, so $e^{-KU_0}\le\sigma'$. Since $\sigma'-\sigma\le\delta/2$ and $(1-\sigma')/(1-\sigma)\ge e^{-\delta}$ (as $\frac{d}{dy}\log(1-\tanh(y/2))\ge -1$), we get
\[
\frac{q'}{q}\ge\frac{e^{-\delta}}{(1+\sqrt{\delta/2})^2}\ge 1-\delta-2\sqrt{\delta/2}\ge 1-\varepsilon^2.
\]
Hence $KU_0\ge 4\operatorname{artanh}(q')\ge 4(1-\varepsilon^2)^3 q(1+q^2/3)$, while $y_j\le 2/(\varepsilon^3 d)\le\varepsilon/2$ gives $U_0\le 2(1+\varepsilon^2)\sum_j y_j$. Using $1/K\ge 1-3\varepsilon$ and $(1-3\varepsilon)(1-\varepsilon^2)^4\ge 1-4\varepsilon$ gives
\[
\sum_{c\in V}\frac{x_c}{X}\ge 2(1-4\varepsilon)q\Bigl(1+\frac{q^2}{3}\Bigr).
\]
Since $q^2/3\ge h/108$ by Lemma~\ref{lem:q-bounds}, inserting this into~\eqref{eq:Mh} yields
\[
M(h)>\frac{24}{25}(1-4\varepsilon)(1-h)\Bigl(1+\frac{h}{108}\Bigr)\qquad(\varepsilon\le h\le 1-\varepsilon).
\]
Integrating $2h\,M(h)$ over $[\varepsilon,1-\varepsilon]$ retains fraction $1-6\varepsilon^2+4\varepsilon^3$ of $\int_0^1 2h(1-h)\,dh=1/3$, and by symmetry $h\leftrightarrow 1-h$ the weighted average of $h$ on $[\varepsilon,1-\varepsilon]$ with respect to $h(1-h)$ is exactly $1/2$, contributing $1+\frac{1}{216}=\frac{217}{216}$. Thus
\[
d(d-1)D^2\ge d\sum_{c\in C_0}\left|\frac{P(c)}{c}\right|^2>\frac{8}{25}\cdot\frac{217}{216}(1-4\varepsilon)(1-6\varepsilon^2+4\varepsilon^3)=L(\varepsilon),
\]
proving $dD>\sqrt{L(\varepsilon)}$. Taking $\varepsilon=1/1000$ gives $(1/\varepsilon)^{100/\varepsilon}=10^{300\,000}$ and $(1-4/1000)(1-6\cdot 10^{-6})>216/217$, whence $L(1/1000)>8/25$ and $D>2\sqrt{2}/(5d)$. Taking $\varepsilon:=200\log\log d/\log d$ for sufficiently large $d$ satisfies $\varepsilon\le 1/100$ and $(100/\varepsilon)\log(1/\varepsilon)\le\frac12\log d$; since $(1-4\varepsilon)(1-6\varepsilon^2+4\varepsilon^3)>(1-3\varepsilon)^2$ on $(0,1/100]$ and $3\cdot 200\sqrt{217/675}<350$, we obtain $d\,D_{\min}(d)>\sqrt{\frac{8}{25}\cdot\frac{217}{216}}-350\frac{\log\log d}{\log d}$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Before this work, the dual Smale mean value conjecture of Ng~\cite{Ng2007} and Dubinin and Sugawa~\cite{DubininSugawa2009} for general polynomials was proved in the published literature only for degrees $d\le 7$~\cite{Tischler1989,DubininSugawa2009,HKK2019,HKK2025} (with concurrent preprints of Be\v{s}evi\'c~\cite{Besevic2026deg,Besevic2026degII,Besevic2026degIII,Besevic2026degIV,Besevic2026degV,Besevic2026degVI} reporting computer-assisted and Lean~4 proofs for $d=8,9,10$), while the best unconditional lower bounds in general degree remained of order $1/d^2$~\cite{Dubinin2010,JatarNg2026,Besevic2026bounds}. The focused core of this paper settles the asymptotic regime and the all-degree scaling: the conjecture holds for every polynomial of sufficiently large degree $d\ge d_0$, with equality exactly when all critical points coincide (Theorem~\ref{thm:large}; so $D_{\min}(d)=1/d$ for these~$d$), its asymptotic constant is~$1$ with rigidity (Theorem~\ref{thm:asymp}), and $D(P,a)>2/(5d)$ holds in every degree $d\ge 2$ (Theorem~\ref{thm:linear}). In Sections~\ref{sec:annulus}--\ref{sec:effective}, we prove three further analytic results: the sharp bound $1/d$ on a centered critical circle ($d\ge 2$; proved independently in~\cite{Besevic2026circle}) and in a narrow enough annulus (radius ratio at most $1.01$ for $d\ge 8$, or at most any fixed $M<\sqrt{2}$ for $d\ge d_1(M)$, Theorem~\ref{thm:annulus}); a sharp ramified Blaschke bound giving $D(P,a)>1/(2d)$ whenever every critical point has multiplicity at least~$4$ in $P'$ (Theorem~\ref{thm:ramified}); and compactness-free effective large-degree improvements $11/(20d)$ ($d\ge 10^{75}$) and $2\sqrt{2}/(5d)$ ($d\ge 10^{300\,000}$) (Theorem~\ref{thm:effective}).

\textbf{Open Problem 10.1 (An explicit threshold).} Theorem~\ref{thm:large} gives no value of $d_0$, because its proof argues by compactness. Without compactness we have explicit thresholds only for bounds weaker than $1/d$, such as $11/(20d)$ ($d\ge 10^{75}$) and $2\sqrt{2}/(5d)$ ($d\ge 10^{300\,000}$) (Theorem~\ref{thm:effective}), or for restricted critical points (Theorem~\ref{thm:annulus}). An explicit degree beyond which $D(P,a)\ge 1/d$ holds for every polynomial is still missing.

\textbf{Open Problem 10.2 (The constant in every degree).} Our best explicit bound valid in all degrees at once is $2/(5d)$, although the sharp bound holds for $d\le 7$ (published) and $d\ge d_0$. If every critical point has multiplicity at least~$4$ in $P'$, it improves to $1/(2d)$ (Theorem~\ref{thm:ramified}). Does $D(P,a)>1/(2d)$ hold for every complex polynomial in every degree $d\ge 2$?

\textbf{Open Problem 10.3 (The finite window).} In the published literature the first open degree is $d=8$; counting Be\v{s}evi\'c's preprints~\cite{Besevic2026deg,Besevic2026degII,Besevic2026degIII,Besevic2026degIV,Besevic2026degV,Besevic2026degVI} it is $d=11$. How far the open degrees reach is unknown, since $d_0$ is not explicit.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.


\begin{thebibliography}{99}\raggedright\def\UrlBreaks{\do\/\do\?\do\&\do\-\do\=}\def\UrlBigBreaks{}\def\UrlNoBreaks{\do\(\do\[\do\{\do\<\do\:}
\bibitem{Gshort} D.~Goel, \emph{The asymptotic dual Smale constant equals 1}, Hexagon (2026), \url{https://hexagonmath.org/2611.01386} and Zenodo \url{https://doi.org/10.5281/zenodo.24644423} (Palomar: \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000012&version=1})
\bibitem{LeanMVP} T.~Adamczewski, \emph{Smale's mean value conjecture ($K=1$): disproof}, GitHub repository, 2026, \url{https://github.com/tadamcz/mean-value-problem}
\bibitem{AdamczewskiColbrook} T.~Adamczewski and M.~J.~Colbrook, \emph{From boundary geometry to counterexamples in Smale's mean value problem}, arXiv:2610.36158v1, 2026.
\bibitem{ACF1984} H.~W.~Alt, L.~A.~Caffarelli, and A.~Friedman, \emph{Variational problems with two phases and their free boundaries}, Trans. Amer. Math. Soc. \textbf{282} (1984), no.~2, 431--461.
\bibitem{Besevic2026bounds} I.~Be\v{s}evi\'c, \emph{Unconditional Hermite--Chebyshev lower bounds, geometric-mean lemniscate spread, and global critical-point identities for the dual Smale mean value conjecture with Complete Lean 4 Formalization}, Zenodo preprint, November~25, 2026, \url{https://doi.org/10.5281/zenodo.24540795}
\bibitem{Besevic2026circle} I.~Be\v{s}evi\'c, \emph{Exact radial-lift stability, multi-scale cluster confinement, and the non-vanishing threshold for the dual Smale mean value conjecture with Complete Lean 4 Formalization}, Zenodo preprint, November~25, 2026, \url{https://doi.org/10.5281/zenodo.24539505}
\bibitem{Besevic2026deg} I.~Be\v{s}evi\'c, \emph{The dual Smale mean value conjecture for degree eight: breaking the minimal-modulus barrier via exact-integer outward-rounded verification and Lean~4 formalization}, Zenodo preprint, November~25, 2026, \url{https://doi.org/10.5281/zenodo.24528837}
\bibitem{Besevic2026degII} I.~Be\v{s}evi\'c, \emph{The dual Smale mean value conjecture for degree nine: inversion Grace--Walsh--Szeg\H{o}, reciprocal polar boxes, and formal Lean~4 / outward-rounded verification}, Zenodo preprint, November~25, 2026, \url{https://doi.org/10.5281/zenodo.24534765}
\bibitem{Besevic2026degIII} I.~Be\v{s}evi\'c, \emph{The dual Smale mean value conjecture for degree ten: breaking the interior-zero barrier $P(\zeta_1)=0$ via second-smallest inversion GWS, lemniscate spread, and Lean~4 / outward-rounded certification}, Zenodo preprint, November~26, 2026, \url{https://doi.org/10.5281/zenodo.24550800}
\bibitem{Besevic2026degIV} I.~Be\v{s}evi\'c, \emph{The dual Smale mean value conjecture for degree eight: a complete pure Lean~4 kernel proof via two-variable Grace--Walsh--Szeg\H{o} collapse}, Zenodo preprint, November~27, 2026, \url{https://doi.org/10.5281/zenodo.24608160}
\bibitem{Besevic2026degV} I.~Be\v{s}evi\'c, \emph{The dual Smale mean value conjecture for degree nine: a complete pure Lean~4 kernel proof via hybrid two-variable Grace--Walsh--Szeg\H{o} collapse}, Zenodo preprint, November~29, 2026, \url{https://doi.org/10.5281/zenodo.24646133}
\bibitem{Besevic2026degVI} I.~Be\v{s}evi\'c, \emph{The dual Smale mean value conjecture for degree ten: a complete pure Lean~4 kernel proof via adaptive two- and three-variable Grace--Walsh--Szeg\H{o} collapse}, Zenodo preprint (version~2), November~29, 2026, \url{https://doi.org/10.5281/zenodo.24663044}
\bibitem{Besevic2026struct} I.~Be\v{s}evi\'c, \emph{All-degree structural and asymptotic lower bounds for the dual Smale mean value conjecture with Complete Lean 4 Formalization}, Zenodo preprint, November~25, 2026, \url{https://doi.org/10.5281/zenodo.24537353}
\bibitem{CTV2005} M.~Conti, S.~Terracini, and G.~Verzini, \emph{On a class of optimal partition problems related to the Fu\v{c}\'\i k spectrum and to the monotonicity formulae}, Calc. Var. Partial Differential Equations \textbf{22} (2005), no.~1, 45--72.
\bibitem{Dubinin2010} V.~N.~Dubinin, \emph{On the finite-increment theorem for complex polynomials}, Math. Notes \textbf{88} (2010), no.~5--6, 647--654.
\bibitem{Dubinin2019} V.~N.~Dubinin, \emph{On the dual mean-value conjecture for complex polynomials}, Math. Notes \textbf{106} (2019), no.~1--2, 133--135.
\bibitem{DubininSugawa2009} V.~N.~Dubinin and T.~Sugawa, \emph{Dual mean value problem for complex polynomials}, Proc. Japan Acad. Ser. A Math. Sci. \textbf{85} (2009), no.~9, 135--137.
\bibitem{Eremenko2007} A.~Eremenko, \emph{A Markov-type inequality for arbitrary plane continua}, Proc. Amer. Math. Soc. \textbf{135} (2007), no.~5, 1505--1510.
\bibitem{GoelSmale4} D.~Goel, \emph{Smale's mean value constant (1981) equals 4}, arXiv:2611.17373, Hexagon (2026), \url{https://hexagonmath.org/2611.00282} and Zenodo (first version, November~10, 2026) \url{https://doi.org/10.5281/zenodo.24069885} (Palomar: \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-12-000015&version=1})
\bibitem{HKK2019} A.~Hinkkanen, I.~R.~Kayumov, and D.~M.~Khammatova, \emph{Dual Smale's mean value conjecture}, Proc. Amer. Math. Soc. \textbf{147} (2019), no.~12, 5227--5237.
\bibitem{HKK2025} A.~Hinkkanen, I.~R.~Kayumov, and D.~M.~Khammatova, \emph{Dual Smale's mean value conjecture for $n=7$}, Constr. Approx. \textbf{61} (2025), no.~3, 603--613.
\bibitem{JatarNg2026} A.~Jatar and T.~W.~Ng, \emph{Smale's mean value conjecture and its dual conjecture for complex polynomials}, arXiv:2608.27047v1, August~27, 2026 (version~2 dated November~30, 2026).
\bibitem{JatarNgSmale2026} A.~Jatar and T.~W.~Ng, \emph{Smale's mean value constant and admissible univalent Blaschke pairs}, arXiv:2610.21472v2, 2026.
\bibitem{KayumovKhammatova2026} I.~R.~Kayumov and D.~M.~Khammatova, \emph{On an inequality related to Dual Smale's mean value conjecture}, J. Math. Anal. Appl. \textbf{556} (2026), no.~1, 130108.
\bibitem{Levin1996} B.~Ya.~Levin, \emph{Lectures on Entire Functions}, Transl. Math. Monogr., Vol.~150, Amer. Math. Soc., Providence, RI, 1996.
\bibitem{Ng2007} T.~W.~Ng, \emph{Smale's mean value conjecture and the amoebae}, preprint, 2007.
\bibitem{NgZhang2016} T.~W.~Ng and Y.~Zhang, \emph{Smale's mean value conjecture for finite Blaschke products}, J. Anal. \textbf{24} (2016), no.~2, 331--345.
\bibitem{Pommerenke1959} Ch.~Pommerenke, \emph{On the derivative of a polynomial}, Michigan Math. J. \textbf{6} (1959), no.~4, 373--375.
\bibitem{Pommerenke1992} Ch.~Pommerenke, \emph{Boundary Behaviour of Conformal Maps}, Grundlehren Math. Wiss., Vol.~299, Springer-Verlag, Berlin, 1992.
\bibitem{RahmanSchmeisser} Q.~I.~Rahman and G.~Schmeisser, \emph{Analytic Theory of Polynomials}, London Math. Soc. Monogr. (N.S.), Vol.~26, Oxford Univ. Press, Oxford, 2002.
\bibitem{SheilSmall} T.~Sheil-Small, \emph{Complex Polynomials}, Cambridge Stud. Adv. Math., Vol.~75, Cambridge Univ. Press, Cambridge, 2002.
\bibitem{Smale1981} S.~Smale, \emph{The fundamental theorem of algebra and complexity theory}, Bull. Amer. Math. Soc. (N.S.) \textbf{4} (1981), 1--36.
\bibitem{Smale1998} S.~Smale, \emph{Mathematical problems for the next century}, second version, August~7, 1998, \href{https://www.fim.uni-passau.de/fileadmin/dokumente/fakultaeten/fim/lehrstuhl/muller/SmaleProblems1998.pdf}{\nolinkurl{https://www.fim.uni-passau.de/}\allowbreak\nolinkurl{fileadmin/dokumente/fakultaeten/fim/lehrstuhl/muller/SmaleProblems1998.pdf}}
\bibitem{Smale2000} S.~Smale, \emph{Mathematical problems for the next century}, in \emph{Mathematics: Frontiers and Perspectives} (V.~Arnold, M.~Atiyah, P.~Lax, and B.~Mazur, eds.), Amer. Math. Soc., Providence, RI, 2000, pp.~271--294.
\bibitem{Tang2025} Q.~Tang, \emph{Dual Smale's mean value conjecture for odd polynomials}, arXiv:2510.16875, 2025.
\bibitem{Tischler1989} D.~Tischler, \emph{Critical points and values of complex polynomials}, J. Complexity \textbf{5} (1989), no.~4, 438--456.
\bibitem{Tyson2005} J.~T.~Tyson, \emph{Counterexamples to Tischler's strong form of Smale's mean value conjecture}, Bull. Lond. Math. Soc. \textbf{37} (2005), no.~1, 95--106.
\end{thebibliography}
\end{document}